\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{microtype,xcolor,hyperref,enumitem,booktabs,array,esint,xurl}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,patterns,calc}
\definecolor{inkblue}{RGB}{37,78,112}
\definecolor{inkred}{RGB}{161,67,50}
\tikzset{flow/.style={draw=inkblue,rounded corners=2pt,align=center,inner sep=5pt,font=\small},link/.style={-{Latex[length=2mm]},thick,draw=inkblue}}
\hypersetup{hidelinks,pdftitle={The Mean-Field Limit of High-Dimensional Euclidean Matching},pdfauthor={Matteo D'Achille, Michael Goldman, Francesco Grotto, Francesco Mattesini, Dario Trevisan}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\T}{\mathbb T}
\newcommand{\one}{\mathbf 1}
\newcommand{\OT}{\operatorname{OT}}
\newcommand{\Dir}{\operatorname{Dir}}
\newcommand{\Pois}{\operatorname{Pois}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\gammaEuler}{\gamma_{\rm E}}

\title{The Mean-Field Limit of High-Dimensional Euclidean Matching}
\author{\begin{minipage}{0.96\textwidth}\centering
Matteo D'Achille\textsuperscript{1}\qquad
Michael Goldman\textsuperscript{2}\qquad
Francesco Grotto\textsuperscript{3}\\[0.25em]
Francesco Mattesini\textsuperscript{4}\qquad
Dario Trevisan\textsuperscript{3}\\[0.85em]
{\small\textsuperscript{1}Institut \'Elie Cartan de Lorraine, Universit\'e de Lorraine, France}\\[0.15em]
{\small\textsuperscript{2}Univ Paris Est Cr\'eteil, CNRS, Univ Gustave Eiffel, LAMA UMR 8050, F-94010 Cr\'eteil, France}\\[0.15em]
{\small\textsuperscript{3}Dipartimento di Matematica, Universit\`a di Pisa, Italy}\\[0.15em]
{\small\textsuperscript{4}School of Computation, Information and Technology, Technische Universit\"at M\"unchen,}\\[-0.1em]
{\small and Munich Center for Machine Learning, Germany}
\end{minipage}}
\date{\today}

\begin{document}
\maketitle

\begin{abstract}
We identify the high-dimensional cost of bipartite matching of two independent uniform samples with the mean-field assignment constant, taking sample size to infinity before dimension. For arbitrary norms on cubes and their induced flat tori, the normalized expected cost is exponentially close to the mean-field curve $\mathcal C(r)=\beta_{\rm bip}(1/r)$, $r=p/d$, below an explicit positive ratio threshold. For Euclidean flat tori, exponential comparison holds for every fixed $r=\alpha>0$, with constants depending on $\alpha$. We prove an expansion of $\mathcal C$ to every finite order at zero, with recursively computable coefficients; consequently the same expansion holds uniformly over norms when $1\le p=o(d)$. Its first terms are $1+(1-2\gammaEuler)r+\tfrac12[(1-2\gammaEuler)^2+\pi^2/3-1]r^2$. The proofs combine an exact semidiscrete representation of expected matching, cavity prices, concentration of cell volumes, and two different transport completions.
\end{abstract}



\clearpage
{\setcounter{tocdepth}{1}\tableofcontents}
\clearpage

\section{Introduction}\label{sec:intro}

\subsection{The problem}
Let $X_1,\ldots,X_n$ and $Y_1,\ldots,Y_n$ be independent uniform points in a $d$-dimensional domain, equipped with a distance $\dist$, and let $p\ge1$. The bipartite matching problem asks for
\begin{equation}\label{eq:intro-matching}
 M_{n,d,p}=\min_{\sigma\in S_n}\sum_{i=1}^n\dist(X_i,Y_{\sigma(i)})^p .
\end{equation}
For fixed $d\ge3$ typical matching distances are of order $n^{-1/d}$, so that $\E M_{n,d,p}$ is of order $n^{1-p/d}$. For a norm $N_d$ on $\R^d$ whose unit ball has volume $v_d$, the natural normalization is
\[
 (nv_d)^{p/d}\,\E\frac{M_{n,d,p}}{n}.
\]
A ball of $N_d$-radius $(nv_d)^{-1/d}$ contains on average one sample point. In the unit-intensity full-space Poisson model, the nearest-neighbour volume coordinate is exponential of mean one. Its normalized power cost has expectation $\Gamma(1+p/d)$, independent of the norm and bounded on bounded intervals of $p/d$. This paper determines the limit of the normalized cost when first $n\to\infty$ at fixed $d$ and then $d\to\infty$, in two regimes: $p=o(d)$, and $p=\alpha d$ with $\alpha>0$ fixed.

In both regimes the answer is given by a mean-field model. Write $u=v_d N_d(x-y)^d$ for the volume coordinate of a displacement. Then the cost is $\dist^p=v_d^{-p/d}u^{p/d}$ and, around a fixed point, the Lebesgue measure of $\{u\le t\}$ equals $t$. For a unit-intensity Poisson process of targets in full space, the volume-normalized costs $t=u^{p/d}=v_d^{p/d}N_d(x-y)^p$ seen from a source therefore form a Poisson process on $(0,\infty)$ with intensity
\begin{equation}\label{eq:intro-pseudodimension}
 q\,t^{q-1}\dd t,\qquad q=\frac dp ,
\end{equation}
whatever the norm (the raw power costs instead have intensity $v_dqt^{q-1}\dd t$). This is the incident-edge process of the random-link (mean-field) bipartite assignment problem in pseudo-dimension $q$. That model ignores the geometric correlations between edge costs, which are present in every dimension. It suggests that the limiting normalized cost should be $\beta_{\rm bip}(q)$, the limiting cost per matched pair in that model, with $q\to\infty$ when $p=o(d)$ and $q=1/\alpha$ when $p=\alpha d$. Our results show that the prediction is exponentially accurate for every fixed ratio on the Euclidean torus. For small ratios, uniformly over norms, the discrepancy is exponentially small in dimension. The asymptotic expansion in inverse pseudo-dimension is therefore also the asymptotic expansion of the normalized geometric cost.

\subsection{The results at a glance}
The normalization and the complete statements are given in Section~\ref{sec:setting}. In every row of Table~\ref{tab:regimes}, both sample-size accumulation values obey the asserted estimate; the dimension limit comes second.
\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.24\linewidth}>{\raggedright\arraybackslash}p{.22\linewidth}>{\raggedright\arraybackslash}p{.44\linewidth}@{}}
\toprule
Geometry & Ratio $r=p/d$ & Conclusion after $n\to\infty$ \\\midrule
Arbitrary norm, cube or torus & $1\le p\le d/2-1$, $d\ge d_0$ & in $\bigl[\mathcal C(r),\,\mathcal C(r)+8d^8e^{-(c_\chi/2)d+(\log192+c_\chi)p}\bigr]$ \\
Arbitrary norm, cube or torus & $1\le p\le a_*d$, $a_*<\alpha_{\rm net}$ & $\mathcal C(r)+O(e^{-cd})$, uniform in norm \\
Arbitrary norm, cube or torus & $1\le p=o(d)$ & $\sum_{j=0}^k c_jr^j+O_k(r^{k+1})$ for each fixed $k$ \\
Euclidean flat torus & $r=\alpha>0$ fixed & $\mathcal C(\alpha)+O_\alpha(e^{-c_\alpha d})$ \\\bottomrule
\end{tabular}
\caption{Regimes of the comparison. The first row is the explicit inequality of Theorem~\ref{thm:cube}; its error is exponentially small on the subrange of the second row,
 $\alpha_{\rm net}\simeq0.0237$. The lower bound $\mathcal C(r)$ holds in every row. The fixed-ratio constants need not be uniform in $\alpha$.}\label{tab:regimes}
\end{table}
For example, at $p=1$ the normalized cube and torus accumulation values have the expansion
\[
 1+c_1/d+c_2/d^2+c_3/d^3+O(d^{-4}),
\]
where $(c_1,c_2,c_3)\approx(-0.15443133,1.15685858,-0.85343544)$; see~\eqref{eq:coefficients-explicit}. At $p=d$ on the Euclidean torus the limiting constant is $\zeta(2)$.

\subsection{Background}
For $p=1$, an arbitrary norm on the unit cube and $d\ge3$, Talagrand~\cite{Talagrand1992} proved that, almost surely, the normalized matching cost is asymptotically at most $1+O(\log d/d)$, providing a starting point for the study of its sharp high-dimensional behaviour. Our result identifies the full finite-order expansion in $p/d$, uniformly over norms, and in particular the first-order term in the relative error.

The random-link model was introduced in statistical physics by M\'ezard and Parisi~\cite{MezardParisi1985,MezardParisi1986,MezardParisi1987}. In~\cite{MezardParisiEuclidean} they compared it with the Euclidean problem, computing the corrections due to geometric correlations perturbatively and arguing that they vanish as $d\to\infty$. Numerical comparisons by Boutet de Monvel, Houdayer and Martin~\cite{BoutetMonvelMartin1997,HoudayerBoutetMartin1998} found the mean-field prediction accurate already in moderate dimension. In particular, the formal large-pseudo-dimension expansion in~\cite[Section~2.2, equations~(1), (6), (7)]{HoudayerBoutetMartin1998} already predicts the first two nonconstant coefficients of our cavity curve. In their notation the bipartite coefficient is twice the nonbipartite coefficient; their rescaled nearest-neighbour length is $D_1(q)=\Gamma(1+1/q)\omega_q^{-1/q}$ for integer $q$. Multiplying their bipartite prediction by $\omega_q^{1/q}$ to use the present volume normalization gives, with $r=1/q$,
\[
 \Gamma(1+r)\left[1+(1-\gammaEuler)r+
 \left(\frac{\pi^2}{12}+\frac{\gammaEuler^2}{2}-\gammaEuler\right)r^2+O(r^3)\right].
\]
Expanding the Gamma factor yields $c_1=1-2\gammaEuler$ and $c_2=2\gammaEuler^2-2\gammaEuler+\zeta(2)$, precisely the coefficients below. Our result supplies a rigorous remainder at every prescribed finite order, a recursive evaluation of the higher coefficients, and an exponential comparison with geometry in the bipartite setting. Their numerical study of geometric corrections concerns mainly the nonbipartite model. Corrections in $1/d$ were studied further by Lucibello, Parisi and Sicuro~\cite{LucibelloParisiSicuro2017}. Caracciolo, Lucibello, Parisi and Sicuro~\cite{CaraccioloLucibelloParisiSicuro2014} proposed a field-theoretic description of the Euclidean bipartite problem in terms of density fluctuations, which captures the opposite, low-dimensional mechanism; see also~\cite{CaraccioloDAchilleSicuro2017}. D'Achille's thesis~\cite{DAchilleThesis2016} compares the Euclidean bipartite problem with the random assignment problem numerically and with the normalization used here.

On the mean-field side, Aldous~\cite{Aldous} proved that the random assignment problem with exponential costs has limiting cost $\zeta(2)$, which is the case $q=1$. W\"astlund~\cite{Wastlund} introduced a finite-penalty relaxation and an associated exploration game, which yields the limit for every pseudo-dimension $q\ge1$. Salez~\cite{Salez} proved uniqueness for the M\'ezard--Parisi cavity equation when $q>1$, and Larsson~\cite{Larsson} treated $0<q<1$. These results identify $\beta_{\rm bip}(q)$ but say nothing about geometric models.

For fixed $d\ge3$ and every $p\ge1$, Goldman and Trevisan~\cite{GoldmanTrevisan} proved that the normalized expected cost on the Euclidean cube converges as $n\to\infty$; see also~\cite{GoldmanTrevisanOT}. The dependence of the limit on $d$ was not known. Concentration and regularity results for the power-cost matching problem are obtained in~\cite{DAchilleMattesiniTrevisan2026,GoldmanKochTrevisan2026}.

\subsection{Ideas of the proofs}
The starting point is that the discrete one-to-one constraint can be transformed \emph{exactly in expectation} into continuous-source allocation to independent exponential target appetites (after the common-count Poissonization and mass normalization). These marks are independent; the geometric edge costs are not. With $C_e$ the cell of a planted target of appetite $e$, $\bar e_\lambda$ the mark at which the capped prices saturate and $L$ the cutoff volume, the shared quantitative mechanism is
\[
 \E|C_e|=e\wedge \bar e_\lambda,\qquad
 \Var(|C_e|)\le\chi^d L^3,\qquad
 \text{mean residual source density}\le e^{-\bar e_\lambda}+\chi^{d/2}L^{3/2}.
\]
The last estimate holds after clipping cells to their appetites. A similar bound controls the unserved target density. The remaining problem is to complete the allocation at small power cost. The two completions below solve that problem in different ways.
\emph{Reduction and duality.} Xu's identity~\cite{Xu} expresses the expected matching cost as the expected semidiscrete transport cost from the uniform measure to targets with independent Dirichlet weights. Normalized exponential variables give these weights, and Poissonization turns the targets into a marked Poisson process (Section~\ref{sec:poissonization}). The capped cavity equation supplies bounded target prices, whose expected dual value tends to $\mathcal C(r)$ as the cutoff increases. In volume coordinates the one-point law is exactly independent of the norm. This gives a lower bound at every fixed dimension, not merely an asymptotic lower bound.

\emph{Small-ratio comparison.} The prices define local cells. A cell of appetite $e$ has expected volume $e$ up to saturation, and the sharp Young inequality makes its variance exponentially small in dimension. A uniform estimate of the upper-cap atom allows the cutoff volume $L=d^4$ even when $r$ is as small as $1/d$. Retaining a core of each cell and restricting to the cube leaves a small signed residual whose expectation is zero on every Borel set, by reflection covariance. We pair this residual directly along a hierarchy of norm-adapted nets. Neither the concentration estimate nor the limiting pairing bound depends on the shape of the norm ball.

\emph{Expansion of the mean-field curve.} The cavity equation lives on the Poisson-weighted infinite tree (PWIT), the local limit of the random-link model. The natural message scale at $r=0$ is $X=1/2+rZ$. In these coordinates the cavity kernel is $(1+rs)_+^{1/r}$, with limit $e^s$. The reference law is that of $\log E$ for $E\sim\mathrm{Exp}(1)$. The linearization of the distributional update has rank one and eigenvalue $-1$ on its image. Averaging the update with the identity yields a contraction in a weighted total-variation norm, and finite-order differentiability of the kernel gives Taylor expansions of the fixed point and its cost. The exponentially accurate geometric comparison transfers every finite order to the matching problem.

\emph{General fixed ratios.} On the Euclidean torus we use cutoff $\lambda=(\Theta_\alpha d)^\alpha$ and two rescue maps, one serving exceptional targets and one serving exceptional sources. They are applied on balls of geometrically increasing radii. Poisson moments of order $2s>2\alpha$ control the residual masses, including the cost of the terminal completion across the whole torus. The rescued plan has the correct target marginal and a nearly uniform source density. A periodic flux with leading constant $Cp\sqrt d$ (Theorem~\ref{thm:flux}) corrects this density, and a single typed lift to the atomic targets avoids charging a factor of order $2^p$ to the entire matching.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
 \node[flow,text width=3.0cm] (xu) at (0,0) {Expected matching\\$\longleftrightarrow$ marked transport};
 \node[flow,text width=3.0cm] (cell) at (4.1,0) {Cavity prices\\calibrated cell volumes};
 \node[flow,text width=3cm] (var) at (8.2,0) {Integrated overlap\\small mass defect};
 \draw[link] (xu)--(cell);\draw[link] (cell)--(var);
 \node[flow,text width=3.3cm] (net) at (3.4,-1.7) {Direct net pairing\\arbitrary norms};
 \node[flow,text width=3.8cm] (res) at (8.2,-1.7) {Two rescues and flux\\Euclidean torus};
 \draw[link] (var.south) -- ++(0,-.25) -| (net.north);\draw[link] (var.south)--(res.north);
 \node[flow,text width=3.0cm] (tay) at (-.2,-1.7) {Cavity expansion\\at zero};
 \node[flow,text width=5.8cm] (all) at (2.1,-3.15) {All-orders geometric expansion};
 \draw[link] (tay.south) -- ++(0,-.2) -| (all.north west);\draw[link] (net.south)-- ++(0,-.2) -| (all.north east);
\end{tikzpicture}
\caption{Proof dependencies. Xu's expectation identity changes a matching constraint into random target appetites. Cell concentration is shared by the two completions; the independent analytic expansion transfers through the arbitrary-norm comparison.}\label{fig:dependency}
\end{figure}

\subsection{Reading guide}
Section~\ref{sec:setting} states the results and the mean-field inputs. Section~\ref{sec:poissonization} gives the Poisson representation and de-Poissonization. Section~\ref{sec:race} develops the variational description and cutoff estimates; Section~\ref{sec:pwit} establishes the cavity expansion and Section~\ref{sec:coeff} its coefficient recursion. Sections~\ref{sec:cube}--\ref{sec:cube-proof} prove the norm-uniform comparison, including the transfer of the expansion. Sections~\ref{sec:cells}--\ref{sec:proof-main} treat all fixed positive ratios on the Euclidean torus. Appendices~\ref{app:xu} and~\ref{app:flux} give proofs of Xu's identity and the periodic flux estimate, respectively.

For the arbitrary-norm comparison, read Sections~\ref{sec:setting}--\ref{sec:race} and~\ref{sec:cube}--\ref{sec:cube-proof}. For the analytic cavity expansion alone, read the mean-field inputs in Section~\ref{sec:imported} and Sections~\ref{sec:pwit}--\ref{sec:coeff}. For all fixed Euclidean ratios, read the common framework, the lower bound in Section~\ref{sec:normed-race}, and Sections~\ref{sec:cells}--\ref{sec:proof-main} with Appendix~\ref{app:flux}. Section~\ref{sec:induction} is the quantitative heart of that construction.

\section{Setting and main results}\label{sec:setting}

We define the normalized costs, recall the mean-field constant and the results from the literature that we use, state the main theorems, and fix the conventions used in the proofs.

\subsection{Matching costs}
Let $N_d$ be a norm on $\R^d$, $K_d=\{x:N_d(x)\le1\}$ its unit ball and $v_d=|K_d|$. Write $\|x\|_d=v_d^{1/d}N_d(x)$ for the volume-normalized norm, whose unit ball has volume one. On the unit torus $\T^d=\R^d/\mathbb Z^d$ the periodic distance is $d_{N_d,\T^d}(x,y)=\min_{z\in\mathbb Z^d}N_d(x-y+z)$. For $p\ge1$ and probability measures $\mu,\nu$ we write $W^p_{p}(\mu,\nu)$ for the optimal transport cost with cost $\dist^p$; this is the integrated cost, not its $p$-th root.

Let $X_1,\ldots,X_n$, $Y_1,\ldots,Y_n$ be independent and uniform on $[0,1]^d$, and let $\mu_n=n^{-1}\sum_i\delta_{X_i}$, $\nu_n=n^{-1}\sum_i\delta_{Y_i}$. We consider the normalized costs on the cube and on the torus,
\begin{equation}\label{eq:normalized-cost}
 \mathcal A_{n,d,p,N_d}=(nv_d)^{p/d}\,\E W^p_{p,N_d;[0,1]^d}(\mu_n,\nu_n),
 \qquad
 \mathcal A^{\rm per}_{n,d,p,N_d}=(nv_d)^{p/d}\,\E W^p_{p,N_d;\T^d}(\mu_n,\nu_n),
\end{equation}
where the first cost uses the distance $N_d(x-y)$ and the second the periodic distance $d_{N_d,\T^d}$. If $M_{n,p}^{N_d}$ denotes the minimal value of $\sum_iN_d(X_i-Y_{\sigma(i)})^p$, then $\mathcal A_{n,d,p,N_d}=\E M^{N_d}_{n,p}/(n^{1-p/d}v_d^{-p/d})$. Equivalently, $\mathcal A_{n,d,p,N_d}$ is $n^{-1}$ times the expected minimal sum of $\|x-y\|_d^p$ for $n$ uniform pairs in the cube $[0,n^{1/d}]^d$ of volume $n$; each of the two clouds then has unit intensity, and the normalized cost is a cost per matched pair. We also write (the superscripts $-$ and $+$ denote $\liminf$ and $\limsup$, respectively; dependence on $d,p,N_d$ is implicit)
\[
 \begin{aligned}
 B_{\rm cube}^-&=\liminf_{n\to\infty}\mathcal A_{n,d,p,N_d}, &
 B_{\rm cube}^+&=\limsup_{n\to\infty}\mathcal A_{n,d,p,N_d},\\
 B_{\rm tor}^-&=\liminf_{n\to\infty}\mathcal A^{\rm per}_{n,d,p,N_d}, &
 B_{\rm tor}^+&=\limsup_{n\to\infty}\mathcal A^{\rm per}_{n,d,p,N_d}.
 \end{aligned}
\]
Since $d_{N_d,\T^d}(x,y)\le N_d(x-y)$ for $x,y\in[0,1]^d$, we have $\mathcal A^{\rm per}_{n,d,p,N_d}\le\mathcal A_{n,d,p,N_d}$. For the Euclidean norm $v_d=\omega_d$.

\subsection{The mean-field constant and the results we use}\label{sec:imported}
Fix $q>0$. In the random bipartite assignment problem in pseudo-dimension $q$, the edges of the complete bipartite graph $K_{n,n}$ carry independent costs $\ell_e=(nU_e)^{1/q}$, where the $U_e$ are independent uniform random variables on $[0,1]$. This canonical bounded-law normalization has $n\PP(\ell_e\le t)\to t^q$, and the costs of the edges at a vertex converge to a Poisson process with intensity $qt^{q-1}\dd t$.

\begin{definition}\label{def:beta}
Let $M_n$ be the minimal cost of a perfect matching of $K_{n,n}$ in this model. We denote by $\beta_{\rm bip}(q)$ the deterministic limiting cost per matched pair, namely the limit in probability of $n^{-1}M_n$, and set
\[
 \mathcal C(\alpha)=\beta_{\rm bip}(1/\alpha),\qquad\alpha>0 .
\]
\end{definition}

The existence of this limit and its description through the cavity equation are due to Aldous for $q=1$~\cite{Aldous}, to W\"astlund for $q\ge1$~\cite[Theorem~1.1 and Section~1.4]{Wastlund}, together with Salez for uniqueness when $q>1$~\cite{Salez}, and to Larsson for $0<q<1$~\cite[Theorem~1.1]{Larsson}. We use the deterministic constant supplied by these convergence-in-probability results; no convergence of the mean-field expectations is needed for our comparison of geometric expectations.

For $\lambda>0$ put $A=\lambda/2$. A \emph{capped valuation} with cutoff $\lambda$ is a random variable $X$ with values in $[-A,A]$ such that $F(t)=\PP(X\ge t)$ and $G=-\log F$ satisfy
\begin{equation}\label{eq:capped-rde-intro}
 G(t)=\E(t+X)_+^q,\qquad -A\le t\le A .
\end{equation}
In particular $\PP(X=A)=e^{-G(A)}$. For independent copies $X,X'$ of a capped valuation put $E_{q,\lambda}=\frac q{q+1}\E(X+X')_+^{q+1}$. In the random-link model this is the limiting cost per pair of the edges used by an optimal $\lambda$-relaxed matching, in which a vertex may stay unmatched at price $\lambda/2$~\cite{Wastlund,Larsson}.

\begin{theorem}[Mean-field inputs]\label{thm:imported}
Let $q>0$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item If $q>1$, there is a unique law of a real random variable $X_q$ such that $F_q(t)=\PP(X_q\ge t)$ satisfies $-\log F_q(t)=\E(t+X_q)^q_+$ for all $t\in\R$. It has moments of all orders, and $\beta_{\rm bip}(q)=-q\int_\R F_q\log F_q\dd t$.
\item For every $\lambda>0$ there is a unique capped valuation $X=X_{q,\lambda}$ in the sense of~\eqref{eq:capped-rde-intro}.
\item The limit in Definition~\ref{def:beta} exists, is finite, and
\[
 \limsup_{\lambda\to\infty}E_{q,\lambda}=\beta_{\rm bip}(q),
\]
where $E_{q,\lambda}$ is computed with $X_{q,\lambda}$.
\end{enumerate}
\end{theorem}
The source conventions are as follows. W\"astlund's Propositions 2.8 and 2.10~\cite{Wastlund} give valuation uniqueness and uniqueness of the capped distributional fixed point for $q\ge1$. His Theorem 3.2 and equation (28) compute the participating-edge limit on $K_n$, and Proposition 3.4 and Section 3.4 pass to perfect matching. The bipartite extension is explicitly discussed in Sections 1.4 and 4 (via the modification of Proposition 2.2); the number of potential edges is $n^2$ on $K_{n,n}$ instead of $n(n-1)/2$ on $K_n$. Thus the participating-edge coefficient per pair is twice the nonbipartite per-vertex coefficient in equation (28). Larsson~\cite[Section~3.5, pp.~381--382, equations~(3.5)--(3.7) and the bipartite paragraph]{Larsson} records this normalization and the cutoff-to-perfect-matching comparison for $0<q<1$; his Theorem~1.1 uses the bipartite constant. The capped exploration-game valuation is almost surely unique by Larsson~\cite[Proposition~3.1, p.~378]{Larsson}. To pass from game valuations to distributional uniqueness, iterate the tree recursion with independent boundary messages drawn from any fixed-point law on the cap interval. At every depth the root message lies between the two extremal bounded boundary valuations (the recursion reverses order); these converge to the same valuation by Proposition~3.1. Thus every such fixed-point law has the same root distribution. For $q>1$, Salez~\cite[Theorem~1 and Propositions~1--2]{Salez} supplies the unique uncapped law, tail estimates and cutoff convergence of the entropy integral; his half-width parameter $a$ is our $A=\lambda/2$. For $q=1$, the logistic calculation in Section~\ref{sec:logistic} gives the benchmark. We do not use an uncapped entropy convergence theorem for $q<1$: only the participating-edge cutoff limit in item (c) is imported there.

\subsection{Main results}
Put
\[
 \chi=\frac4{3\sqrt3},\qquad c_\chi=\log\frac1\chi=\log\frac{3\sqrt3}4\approx0.2616,\qquad
 \alpha_{\rm net}=\frac{c_\chi/2}{\log192+c_\chi}\approx0.0237 .
\]
The constant $\chi^d$ is the sharp Young bound for the integrated overlap, normalized by the cube of the ball volume, not for individual pairs of balls (Lemma~\ref{lem:norm-young}). It governs the concentration of cell volumes in all our constructions.

\begin{theorem}[Uniform comparison for normed cubes and tori]\label{thm:cube}
There is a numerical $d_0$ such that, for every $d\ge d_0$, every norm $N_d$ and $1\le p\le d/2-1$, writing $r=p/d$,
\begin{equation}\label{eq:cube-zero}
 0\le B_{D}^{\pm}-\mathcal C(r)
 \le 8d^8\exp\bigl[-(c_\chi/2)d+(\log192+c_\chi)p\bigr],
 \quad D\in\{\mathrm{cube},\mathrm{tor}\}.
\end{equation}
In particular the error is $O(e^{-c d})$ uniformly for $1\le p\le a_*d$ for each fixed $0<a_*<\alpha_{\rm net}$, where $c>0$ may depend on $a_*$. For every fixed $0<\alpha<\alpha_{\rm net}$ and $p=\alpha d$, the two iterated accumulation values on both the cube and the torus converge to $\mathcal C(\alpha)$ as $d\to\infty$.
\end{theorem}

\begin{theorem}[Expansion of the mean-field constant]\label{thm:PWIT}
The function $\mathcal C$ has a one-sided Taylor expansion to every finite order at zero (the neighborhoods used for different derivative orders may shrink). More precisely, there are real coefficients $(c_j)_{j\ge0}$ such that for each integer $k\ge0$ there are $r_k>0$ and $C_k<\infty$ with
\begin{equation}\label{eq:pwit-expansion}
 \left|\mathcal C(r)-\sum_{j=0}^{k}c_j r^j\right|\le C_k r^{k+1},\qquad 0<r\le r_k.
\end{equation}
The coefficients are given by the recursion of Section~\ref{sec:coeff}. In particular, with $m=1-2\gammaEuler$,
\begin{equation}\label{eq:coefficients-explicit}
 \begin{aligned}
 c_0&=1,\quad c_1=m,\qquad c_2=\frac12\left(m^2+\frac{\pi^2}{3}-1\right),\\
 c_3&=\frac16\left(m^3+3m\left(\frac{\pi^2}{3}-1\right)+2-4\zeta(3)\right)
       -\frac12\left(\frac{\pi^2}{6}-1\right)^2.
 \end{aligned}
\end{equation}
The recursion gives $c_4\approx0.8839199313291036$. No convergence of the infinite series is claimed.
\end{theorem}

\begin{corollary}[All-orders geometric expansion]\label{thm:zeroalpha}
For each integer $k\ge0$ there exist $r_k>0$, $d_k$ and $C_k<\infty$, independent of the norm, such that for all $d\ge d_k$ and $1\le p\le r_kd$,
\begin{equation}\label{eq:main-vanishing}
 \left|B-\sum_{j=0}^{k}c_j(p/d)^j\right|\le C_k(p/d)^{k+1},
\end{equation}
where $B$ is any of the fixed-dimensional $n$-liminf or $n$-limsup values of the normalized expected cost on the cube or on the induced flat torus. Thus the expansion holds for every sequence $1\le p_d=o(d)$, uniformly over the choice of norms.
\end{corollary}

\begin{theorem}[Exponential comparison at every fixed Euclidean ratio]\label{thm:main}
For each fixed $\alpha>0$ there exist $c_\alpha,C_\alpha>0$ and $d_0(\alpha)$ such that for $d\ge d_0(\alpha)$, $p=\alpha d$ and the Euclidean flat torus,
\begin{equation}\label{eq:main-positive}
 0\le B_{\rm tor}^{\pm}-\mathcal C(\alpha)\le C_\alpha e^{-c_\alpha d}.
\end{equation}
Here $B_{\rm tor}^{\pm}$ are the two sample-size accumulation values of $(n\omega_d)^\alpha\E W_p^p(\mu_n,\nu_n)$. In particular both iterated limits equal $\mathcal C(\alpha)$, with $\mathcal C(1)=\pi^2/6$. The constants may depend strongly on $\alpha$.
\end{theorem}

In Theorems~\ref{thm:cube}--\ref{thm:main} the statements concern the $\liminf$ and the $\limsup$ as $n\to\infty$ at fixed $d$ and fixed norm, followed by the limit $d\to\infty$. In the arbitrary-norm results, the constants and error terms that survive the limit $n\to\infty$ are independent of the norm; the rates in $n$ may depend on it. The threshold $\alpha_{\rm net}$ in Theorem~\ref{thm:cube} is where the explicit bound of the elementary net construction stops being exponentially small: it is a sufficient condition, not a phase transition. The net estimate deteriorates when $p$ is comparable with $d$: its bound carries the factor $(192e^{c_\chi})^p$, produced by the multiscale pairing and the residual variance in the proof of Section~\ref{sec:norm-proof}, which overwhelms $e^{-(c_\chi/2)d}$ once $p/d\ge\alpha_{\rm net}$. Theorem~\ref{thm:main} therefore uses a different completion, based on high Poisson moments and a periodic current.

\subsection{Conventions}\label{sec:conventions}
We use $r=p/d$ for the varying ratio (and $\alpha$ for its fixed value), $q=1/r$, $v_d$ for the original norm-ball volume, and $L$ for a cutoff volume. The half-penalty of a cutoff $\lambda$ is $A=\lambda/2$ in the mean-field sections; the geometric sections write $\lambda/2$, because $A$ there denotes a Borel set. In Sections~\ref{sec:pwit}--\ref{sec:coeff} the letter $a=r$ denotes the analytic parameter. The variable $E_i$ is an exponential target appetite, $E_{q,\lambda}$ is the covered-edge cost, and $C^{\rm trial}_{q,\lambda}$ includes both penalties. In the completion sections $\mu_0,\zeta_0$ denote exceptional source and target measures, not message laws. The symbols $c_0,c_1$ in~\eqref{eq:params} are scale exponents, not the Taylor coefficients in~\eqref{eq:coefficients-explicit}.
\emph{Order of limits.} Throughout, the sample size $n$, or the torus volume $V$ in the Poissonized problem, is sent to infinity first, at fixed dimension, fixed norm and fixed values of all other parameters. Only afterwards do we let $d\to\infty$. Expressions such as ``for all sufficiently large $d$'' refer to this order.

\emph{Annealed and pathwise statements.} Moment bounds, transport costs and $L^p$ norms of random fields are annealed: they are expectations over the Poisson configuration, and an $L^p$ norm of a random field $u$ on a torus of volume $V$ means the norm in $L^p(\PP\otimes\dd x/V)$. Marginal identities and capacity constraints of the constructed plans hold for every configuration in the event where they are asserted. We write $P_\alpha(d)$ for a quantity bounded by a polynomial in $d$ whose coefficients depend only on the fixed parameters of the construction; it may change from line to line, but never depends on a stage index or on $V$.

\emph{Marked configurations and labels.} On a torus $\Omega_T=(\R/T\mathbb Z)^d$ of volume $V=T^d$ the target configuration is a finite marked point measure $\eta=\sum_i\delta_{(Y_i,E_i)}$ on $\Omega_T\times(0,\infty)$. These configurations form a standard Borel space, equipped with the evaluation $\sigma$-field. Under the Poisson law with intensity $\dd y\,e^{-e}\dd e$, almost surely the sites are distinct and finitely many. All maps below are defined on this full-measure set, and all insertion comparisons are for intensity-almost every insertion at a distinct site. Ties are resolved by a fixed Borel rule; in the normed construction independent tie marks preserve reflection covariance. In the Euclidean construction, for $p>1$ and distinct sites the reduced-cost differences have nonzero gradient away from cut loci, so equality sets have Lebesgue measure zero. Arbitrary Borel conventions on exceptional configurations do not affect any expectation or Palm integral. Each site carries its \emph{physical label} $(Y_i,E_i)$. When a site is added to the configuration, the existing labels are unchanged and a new one is created. Comparisons between a configuration and the configuration with one added site are made on the union of the labels. A lexicographic Borel enumeration is used only to write sums. The objects we construct (cells, weights, rescue measures, densities) are built from finite minima of continuous costs, integrals of nonnegative Borel kernels and continuous truncations. They are therefore jointly measurable in the configuration and the space variable. Translation-covariant fields are defined from the configuration seen from the observation point, so they are stationary. For a functional $\Phi$ of $\eta$, we write $D_{z,e}\Phi=\Phi(\eta+\delta_{(z,e)})-\Phi(\eta)$ for the effect of inserting a site at $z$ with mark $e$. Integrals over the inserted mark are always taken with respect to $e^{-e}\dd e$.

\section{Exact Poissonization}\label{sec:poissonization}

The proofs of the geometric theorems work with a Poissonized form of the
matching problem: the $n$ sources are replaced by a multiple of Lebesgue
measure on a torus of volume $V$, and the $n$ targets by the sites of a
unit Poisson process carrying independent exponential masses. By an
identity of Xu~\cite{Xu}, the Poissonized cost is an exact Poisson
average of the fixed-$n$ matching costs; this is the identity
\eqref{eq:poissonization}. Since the fixed-$n$ costs are nonincreasing
in $n$ (Lemma~\ref{lem:monotone}), asymptotics of the Poissonized cost
transfer to deterministic sample sizes (Lemma~\ref{lem:depoisson}).

\subsection{Xu's identity}

Let $(\mathsf X,\mu)$ be a probability space, let $m\ge1$,
and let $c_1,\dots,c_m\in L^1(\mu)$ be real-valued. For $w$ in the
simplex $\Delta_{m-1}=\{w\in[0,1]^m:\sum_jw_j=1\}$ put
\begin{equation}\label{eq:xu-Tc}
 \mathcal T_c(\mu,w):=
 \inf\Bigl\{\int_{\mathsf X}\sum_{j=1}^m c_j\,a_j\dd\mu:\
 a_j:\mathsf X\to[0,1],\
 \sum_{j=1}^m a_j=1\ \mu\text{-a.e.},\
 \int a_j\dd\mu=w_j\Bigr\},
\end{equation}
the infimum being over measurable allocations $(a_j)$. The constant
allocation $a_j\equiv w_j$ is admissible, and every
admissible allocation has cost bounded in absolute value by
$\int\max_j|c_j|\dd\mu$; hence
$|\mathcal T_c(\mu,w)|\le\int\max_j|c_j|\dd\mu<\infty$. A convex
combination of admissible allocations for $w$ and $w'$ is admissible
for the same convex combination of $w$ and $w'$, so
$\mathcal T_c(\mu,\cdot)$ is convex on $\Delta_{m-1}$. Being finite and
convex, it is continuous on the relative interior $\Delta_{m-1}^\circ$
of the simplex, which carries the full mass of the Dirichlet law.

For finite measures $\mu$, $\nu$ of equal total mass on measurable
spaces $\mathsf X$, $\mathsf Y$ and a measurable cost
$c:\mathsf X\times\mathsf Y\to\R$, we write
$\OT_c(\mu,\nu)=\inf_\pi\int c\dd\pi$, the infimum being over all
couplings $\pi$ of $\mu$ and $\nu$. When $c_j=c(\cdot,y_j)$ for points
$y_1,\dots,y_m\in\mathsf Y$, with $c(\cdot,y_j)\in L^1(\mu)$ so that all the integrals
below are defined, and with measurable target singletons, the allocation value is the semidiscrete
Kantorovich cost:
\begin{equation}\label{eq:xu-Tc-OT}
 \mathcal T_c(\mu,w)=\OT_c\Bigl(\mu,\sum_{j=1}^m w_j\delta_{y_j}\Bigr).
\end{equation}
Indeed, if the $y_j$ are distinct, a coupling $\pi$ is concentrated on
$\mathsf X\times\{y_1,\dots,y_m\}$, and the measures
$\pi_j=\pi(\cdot\times\{y_j\})$ satisfy $\sum_j\pi_j=\mu$; hence
$\pi_j=a_j\mu$ for an admissible allocation $(a_j)$, and
$\int c\dd\pi=\int\sum_jc_ja_j\dd\mu$. Conversely, every admissible
allocation defines the coupling $\sum_j(a_j\mu)\otimes\delta_{y_j}$.
If $y_j=y_k$ for some $j\ne k$, then $c_j=c_k$; replacing $(a_j,a_k)$
by $a_j+a_k$, or splitting an allocation in the proportion
$w_j:w_k$, shows that $\mathcal T_c(\mu,w)$ is unchanged when the two
targets are merged into one of mass $w_j+w_k$ (if $w_j=w_k=0$ both carry no mass and may be discarded).

\begin{theorem}\label{thm:xu}
Let $(\mathsf X,\mu)$ be a probability space, $m\ge1$ and
$c_1,\dots,c_m\in L^1(\mu)$. Let $X_1,\dots,X_m$ be i.i.d.\ with law
$\mu$ and, independently, let $W\sim\Dir(1,\dots,1)$. Then
\begin{equation}\label{eq:xu}
 \E\min_{\sigma\in S_m}\sum_{i=1}^m c_{\sigma(i)}(X_i)
 =m\,\E\,\mathcal T_c(\mu,W).
\end{equation}
The functions $c_j$ may take both signs and are arbitrary elements of
$L^1(\mu)$, possibly discontinuous, equal to one another, or unrelated
to any distance; $\mu$ may have atoms.
\end{theorem}

The identity is due to Xu~\cite[Theorem~2 and Section~2.1]{Xu}. Since
it enters every part of the argument, a self-contained proof is given in
Appendix~\ref{app:xu}. The form in which we use it is the following
Gamma--Dirichlet reformulation with a common Poisson number of sources
and targets.

\begin{corollary}\label{cor:poisson}
Let $(\mathsf X,\mu)$ be a probability space and
$c:\mathsf X\times\mathsf X\to\R$ a measurable cost.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $m\ge1$ and let $y_1,\dots,y_m\in\mathsf X$ have measurable singletons and satisfy
 $c(\cdot,y_j)\in L^1(\mu)$. Let $X_1,\dots,X_m$ be i.i.d.\ with law
 $\mu$, let $E_1,\dots,E_m$ be i.i.d.\ $\mathrm{Exp}(1)$, independent
 of the $X_i$, and put $S=\sum_{j=1}^mE_j$. Then
 \begin{equation}\label{eq:xu-gamma-fixed}
 \E\min_{\sigma\in S_m}\sum_{i=1}^m c(X_i,y_{\sigma(i)})
 =\E\,\OT_c\Bigl(S\mu,\sum_{j=1}^mE_j\delta_{y_j}\Bigr).
 \end{equation}
\item Assume that $\mathsf X$ is a compact metric space, $\mu$ is a Borel probability measure on $\mathsf X$, and $c$ is continuous. Let $V>0$, let
 $X_1,X_2,\dots$ and $Y_1,Y_2,\dots$ be i.i.d.\ with law $\mu$,
 $E_1,E_2,\dots$ i.i.d.\ $\mathrm{Exp}(1)$ and $N\sim\Pois(V)$, all
 independent, and put $S=\sum_{j=1}^NE_j$. Then
 \begin{equation}\label{eq:xu-gamma-poisson}
 \E\min_{\sigma\in S_N}\sum_{i=1}^N c(X_i,Y_{\sigma(i)})
 =\E\,\OT_c\Bigl(S\mu,\sum_{j=1}^NE_j\delta_{Y_j}\Bigr),
 \end{equation}
 both sides being finite, with the convention that both costs vanish
 when $N=0$.
\end{enumerate}
\end{corollary}

The proof is given in Appendix~\ref{app:xu}.

\subsection{The Poissonized cost}

On $\Omega_T=(\R/T\mathbb Z)^d$, of volume $V=T^d$, let
$\{(Y_i,E_i)\}_{i\le N_V}$ be the sites and marks of a Poisson process
on $\Omega_T\times(0,\infty)$ with intensity $\dd y\,e^{-e}\dd e$.
Thus $N_V\sim\Pois(V)$ and, given $N_V$, the sites are i.i.d.\ uniform
and the marks i.i.d.\ $\mathrm{Exp}(1)$. Put $S=\sum_iE_i$ and
$\theta=S/V$. For $\alpha>0$ and $p=\alpha d$ we use the cost and the
Poissonized cost
\begin{equation}\label{eq:poissonized-cost}
 c_{d,\alpha}(x,y)=(\omega_d\dist(x,y)^d)^\alpha
 =\omega_d^\alpha\dist(x,y)^p,
 \qquad
 \mathcal P_{d,\alpha}(V)
 =\frac1V\E\,\OT_{c_{d,\alpha}}\Bigl(\theta\dd x,\sum_iE_i\delta_{Y_i}\Bigr),
\end{equation}
where $\dist$ is the periodized Euclidean distance on $\Omega_T$. Let
$b_m=\E W_p^p(\mu_m,\nu_m)$ be the expected matching cost of $m$
uniform sources and $m$ uniform targets on the unit torus, so that
$mb_m=\E\min_{\sigma\in S_m}\sum_{i=1}^m\dist(X_i,Y_{\sigma(i)})^p$ by
the Birkhoff--von Neumann theorem.

We apply Corollary~\ref{cor:poisson}(ii) with $\mathsf X=\Omega_T$,
$\mu=\dd x/V$ and $c=c_{d,\alpha}$, which is continuous on a compact
space; note that $S\mu=\theta\dd x$. The mechanism is as follows.
Conditionally on $N_V=m\ge1$ and on the sites, write $E_i=SW_i$; then
$S\sim\mathrm{Gamma}(m,1)$ is independent of
$W\sim\Dir(1,\dots,1)$, and $\E[S\mid N_V=m]=m$. By homogeneity in
the common total mass,
\[
 \OT_{c_{d,\alpha}}\Bigl(\theta\dd x,\sum_iE_i\delta_{Y_i}\Bigr)
 =S\,\OT_{c_{d,\alpha}}\Bigl(\frac{\dd x}V,\sum_iW_i\delta_{Y_i}\Bigr),
\]
and Theorem~\ref{thm:xu} (applied at fixed sites and then averaged over them, as in Corollary~\ref{cor:poisson}(ii)) identifies $m$ times the conditional mean of
the last transport cost with the expected cost of matching $m$
independent uniform sources on $\Omega_T$ to the sites. Finally, the
dilation $x\mapsto Tx$ from the unit torus onto $\Omega_T$ multiplies
$\dist$ by $T$, hence the cost $c_{d,\alpha}$ by
$\omega_d^\alpha T^p=\omega_d^\alpha V^\alpha$. Given $N_V=m$, the
expected matching cost on $\Omega_T$ is therefore
$\omega_d^\alpha V^\alpha mb_m$, and
\begin{equation}\label{eq:poissonization}
 \mathcal P_{d,\alpha}(V)=\omega_d^\alpha V^{\alpha-1}\E[N_Vb_{N_V}].
\end{equation}
The derivation uses only the dilation and the homogeneity of the cost.
Hence~\eqref{eq:poissonization} holds with the same proof, and with
$v_d$ in place of $\omega_d$, when $\dist$ is the periodized distance of
any norm $N_d$ and the cost is $(v_d\dist(x,y)^d)^\alpha$; it also holds
on the cube $[0,T]^d$ in place of $\Omega_T$, with $b_m$ the
corresponding matching cost on $[0,1]^d$.

\subsection{Monotonicity in the sample size and de-Poissonization}

The two lemmas of this subsection are known in the setting of uniform
samples and power costs: monotonicity in the sample size is proved
in~\cite[Section~6]{GoldmanTrevisan} by averaging over subsamples and
using the convexity of the transport cost, and a general
de-Poissonization result is~\cite[Proposition~6.1]{GoldmanTrevisan}.
We include short proofs in the generality used here: arbitrary costs
for the monotonicity, and a single Poisson number common to sources and
targets, which is the form produced by Xu's identity.

\begin{lemma}\label{lem:monotone}
Let $\mu$ and $\nu$ be probability measures on measurable spaces
$\mathsf X$ and $\mathsf Y$, and let
$c:\mathsf X\times\mathsf Y\to[0,\infty)$ be measurable. Let
$X_1,X_2,\dots$ be i.i.d.\ with law $\mu$ and, independently,
$Y_1,Y_2,\dots$ i.i.d.\ with law $\nu$, and put
\[
 b_n=\E\,\frac1n\min_{\sigma\in S_n}\sum_{i=1}^n c(X_i,Y_{\sigma(i)})
 \in[0,\infty].
\]
Then $b_{n+1}\le b_n$ for every $n\ge1$.
\end{lemma}

\begin{proof}
We compare the $(n+1)$-matching with an average of $n$-matchings
obtained by deleting one source and one target. Fix a nonnegative
$(n+1)\times(n+1)$ matrix $C=(c_{ij})$. For $a,b\in\{1,\dots,n+1\}$
let $C^{\widehat a,\widehat b}$ be the matrix with row $a$ and column
$b$ deleted, and let $P^{a,b}$ be the incidence matrix of an optimal
assignment for $C^{\widehat a,\widehat b}$, extended by zeros on row
$a$ and column $b$. In
$\overline P=(n+1)^{-2}\sum_{a,b}P^{a,b}$ every row and every column
sums to $n/(n+1)$, since a given row (or column) is matched exactly
once whenever it survives the deletion. Hence
$\frac{n+1}n\overline P$ is doubly stochastic. By the
Birkhoff--von Neumann theorem it is a convex combination of permutation
matrices, and since the cost is linear,
\begin{equation}\label{eq:delete-average}
 \min_{\sigma\in S_{n+1}}\sum_{i=1}^{n+1}c_{i\sigma(i)}
 \le\frac{n+1}n\cdot\frac1{(n+1)^2}\sum_{a,b=1}^{n+1}
 \min_{\tau}\sum_{i\ne a}c_{i\tau(i)},
\end{equation}
where $\tau$ ranges over bijections from
$\{1,\dots,n+1\}\setminus\{a\}$ onto $\{1,\dots,n+1\}\setminus\{b\}$.
Apply~\eqref{eq:delete-average} to $c_{ij}=c(X_i,Y_j)$. For fixed
$(a,b)$, the remaining sources and targets are $n$ i.i.d.\ sources and
$n$ independent i.i.d.\ targets, so each summand on the right has
expectation $nb_n$. Taking expectations and dividing by $n+1$ gives
$b_{n+1}\le b_n$.
\end{proof}

\begin{lemma}\label{lem:depoisson}
Let $\kappa>0$, $\alpha>0$ and $C_0<\infty$, and let $(b_m)_{m\ge1}$
be a nonincreasing sequence with $0\le b_m\le C_0$ for all $m\ge1$.
For $V>0$ let $N_V\sim\Pois(V)$ and put
\[
 \mathcal P(V)=\kappa V^{\alpha-1}\E[N_Vb_{N_V}],
\]
where $N_Vb_{N_V}=0$ on $\{N_V=0\}$. Then, for every $t\in(0,1)$,
\begin{equation}\label{eq:depoisson}
 \begin{aligned}
 \limsup_{n\to\infty}\kappa n^\alpha b_n
 &\le(1-t)^{-\alpha}\limsup_{V\to\infty}\mathcal P(V),\\
 \liminf_{n\to\infty}\kappa n^\alpha b_n
 &\ge(1+t)^{-\alpha}\liminf_{V\to\infty}\mathcal P(V).
 \end{aligned}
\end{equation}
Consequently
$\limsup_n\kappa n^\alpha b_n\le\limsup_{V\to\infty}\mathcal P(V)$ and
$\liminf_n\kappa n^\alpha b_n\ge\liminf_{V\to\infty}\mathcal P(V)$,
in $[0,\infty]$.
\end{lemma}

\begin{proof}
This is a variant of~\cite[Proposition~6.1]{GoldmanTrevisan}, in which
the two samples have independent Poisson sizes; the proof is the same
Poisson-tail sandwich. We use the Poisson tail bound: for every $s\in(0,1)$ there is
$c_s>0$ with
$\PP(|N_V-V|\ge sV)\le2e^{-c_sV}$ for all $V>0$; for instance
$c_s=\min\{(1+s)\log(1+s)-s,\,s^2/2\}$. We also use
$\E[N_V\one_{\{N_V\ge k+1\}}]=V\,\PP(N_V\ge k)$ for $k\ge0$.

For the upper bound fix $n$ and take $V=(1-t)n$. Since $b_m\ge b_n$
for $m\le n$ and $b_m\ge0$ for all $m$,
\[
 \E[N_Vb_{N_V}]\ge b_n\E[N_V\one_{\{N_V\le n\}}]
 =b_nV\bigl(1-\PP(N_V\ge n)\bigr)
 \ge b_nV(1-2e^{-c_tV}),
\]
because $n=V/(1-t)\ge(1+t)V$. Multiplying by $\kappa V^{\alpha-1}$
gives
$\kappa n^\alpha b_n\le(1-t)^{-\alpha}(1-2e^{-c_tV})^{-1}\mathcal P(V)$
with $V=(1-t)n$, and the first inequality in~\eqref{eq:depoisson}
follows.

For the lower bound take $V=(1+t)n$. Since $b_m\le b_n$ for $m\ge n$
and $b_m\le C_0$ for all $m$,
\[
 \E[N_Vb_{N_V}]\le b_nV+C_0\,n\,\PP(N_V<n)
 \le b_nV+2C_0Ve^{-c_{s}V},\qquad s=\frac t{1+t},
\]
because $n=(1-s)V$. Hence
$\mathcal P(V)\le(1+t)^\alpha\kappa n^\alpha b_n
+2\kappa C_0V^\alpha e^{-c_sV}$, and the second inequality
in~\eqref{eq:depoisson} follows.

Letting $t\downarrow0$ gives the last assertion.
\end{proof}

We apply Lemma~\ref{lem:depoisson} with $\kappa=\omega_d^\alpha$ and
the sequence $b_m$ of~\eqref{eq:poissonization}. It is nonincreasing by
Lemma~\ref{lem:monotone} and satisfies $0\le b_m\le(\sqrt d/2)^p$,
the $p$th power of the diameter of the unit torus. Since
$(n\omega_d)^\alpha b_n$ is the normalized cost~\eqref{eq:normalized-cost}
for the Euclidean norm, we obtain, at every fixed $d$,
\begin{equation}\label{eq:depoisson-torus}
 \limsup_{n\to\infty}(n\omega_d)^\alpha b_n
 \le\limsup_{V\to\infty}\mathcal P_{d,\alpha}(V),\qquad
 \liminf_{n\to\infty}(n\omega_d)^\alpha b_n
 \ge\liminf_{V\to\infty}\mathcal P_{d,\alpha}(V).
\end{equation}
The same holds for any norm and for the cube, with $v_d$ in place of
$\omega_d$ and the corresponding diameter in place of $\sqrt d/2$.

\section{The mean-field variational problem}\label{sec:race}

The marked Poisson race identifies the mean-field constant with a balanced allocation problem. The capped version produces feasible dual prices and local allocations for the geometric problem. We establish the fixed-ratio and uniform small-ratio cutoff estimates needed below.

\subsection{The Poisson race}

Fix $0<r<1$ and let $\{(U_i,E_i)\}_{i\ge1}$ be the atoms of a Poisson
point process on $(0,\infty)^2$ with intensity $\dd u\,e^{-e}\dd e$.
A selector $\iota$ chooses one atom $(U_\iota,E_\iota)$, measurably and
possibly with auxiliary randomization. We call it balanced if the
selected mark has the size-biased exponential law
\begin{equation}\label{eq:balancedmark}
 \PP(E_\iota\in\dd e)=e\,e^{-e}\dd e,
 \qquad\text{that is,}\quad E_\iota\sim\mathrm{Gamma}(2,1).
\end{equation}
For a measurable price $h:(0,\infty)\to\R$ for which $\E[E\,|h(E)|]<\infty$ and the first expectation
below is finite, put
\begin{equation}\label{eq:racefunctional}
 \Psi_r(h)=\E\inf_i\{U_i^r-h(E_i)\}+\E[E\,h(E)],
 \qquad E\sim\mathrm{Exp}(1).
\end{equation}
The expression is unchanged if a constant is added to $h$. The
integrability holds for bounded prices and for the logarithmic and
cavity prices used below.

\begin{theorem}\label{thm:race}
Let $0<r<1$ and $q=1/r>1$, and let $X_q$ be the uncapped cavity
valuation, the unique solution provided by
Theorem~\ref{thm:imported}(a), with $F_q(t)=\PP(X_q\ge t)$. Then
\begin{equation}\label{eq:race-minmax}
 \mathcal C(r)=-q\int_\R F_q\log F_q\dd t
 =\sup_h\Psi_r(h)
 =\inf_{\iota\ \mathrm{balanced}}\E U_\iota^r.
\end{equation}
The supremum is attained by the cavity quantile price
$h_q=G_q^{-1}$, where $G_q=-\log F_q$, and the infimum by the selector
$\iota_q$ choosing the least reduced cost $U_i^r-h_q(E_i)$. Moreover,
\begin{equation}\label{eq:cavbracket}
 1+(1-2\gammaEuler)r\le\mathcal C(r)\le\Gamma(1+r)\Gamma(2+r),
\end{equation}
The bounds hold for every $r>0$ by the capped argument below.

The logarithmic endpoint is the balanced optimization
\begin{equation}\label{eq:lograce}
 \inf_{\iota\ \mathrm{balanced}}\E\log U_\iota=1-2\gammaEuler,
\end{equation}
where the infimum is over balanced selectors with integrable
logarithmic cost; it is attained by the ratio race
$\iota_0=\arg\min_iU_i/E_i$.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:imported}(a), $G_q(t)=\E(X_q+t)_+^q$ and
$\mathcal C(r)=\beta_{\rm bip}(q)=-q\int F_q\log F_q$. Since $F_q>0$ on $\R$, $X_q$ is unbounded above, so $G_q(t)=\E(t+X_q)_+^q$ is continuous and
strictly increasing from $0$ at $-\infty$ to $\infty$, and $h_q=G_q^{-1}:(0,\infty)\to\R$ is well defined.
The monotone
inverse $h_q=G_q^{-1}$ pushes an $\mathrm{Exp}(1)$ mark to the law of
$X_q$. In the Poisson race let
\[
 \phi_q=\inf_i\bigl(U_i^r-h_q(E_i)\bigr),\qquad
 \iota_q=\arg\min_i\bigl(U_i^r-h_q(E_i)\bigr).
\]
The number of atoms with $U_i^r-h_q(E_i)\le t$ is Poisson with mean
$\E(t+h_q(E))_+^q$, so the void probabilities give
\[
 \PP(\phi_q>t)=\exp\bigl[-\E(t+h_q(E))_+^q\bigr]=e^{-G_q(t)}=F_q(t).
\]
Thus $\phi_q$ has the law of $X_q$, and
$\Psi_r(h_q)=\E X_q+\E[E\,h_q(E)]$. Both terms are finite, since $X_q$
has finite moments by Theorem~\ref{thm:imported}(a) and
$\E[E|h_q(E)|]\le(\E E^2)^{1/2}(\E X_q^2)^{1/2}$.

Mecke's formula identifies the law of the selected mark. A candidate
$(u,e)$ wins precisely if no other atom has reduced cost smaller than
$u^r-h_q(e)$. Therefore, using
$\int_0^\infty F_q(u^r-s)\dd u=\E(X_q+s)_+^q=G_q(s)$,
\[
 \PP(E_{\iota_q}\in\dd e)
 =e^{-e}\int_0^\infty F_q\bigl(u^r-h_q(e)\bigr)\dd u\,\dd e
 =e^{-e}G_q(h_q(e))\dd e=e\,e^{-e}\dd e .
\]
Hence $\iota_q$ is balanced. Since
$\phi_q=U_{\iota_q}^r-h_q(E_{\iota_q})$ and
$\E h_q(E_{\iota_q})=\E[E\,h_q(E)]$, we have
\begin{equation}\label{eq:racecost}
 \Psi_r(h_q)=\E U_{\iota_q}^r.
\end{equation}
We now compute this cost. For a candidate of physical cost $t=u^r$,
which has intensity $qt^{q-1}\dd t$, and an independent candidate price
$X'_q$ with the law of $X_q$, Campbell's formula gives
\[
 \E U_{\iota_q}^r
 =\int_0^\infty qt^q\,\E F_q(t-X'_q)\dd t
 =\frac q{q+1}\E(X_q+X'_q)_+^{q+1}
 =-q\int_\R F_q(t)\log F_q(t)\dd t
 =\mathcal C(r).
\]
The third equality follows by Fubini from
$G_q(t)=\E(X_q+t)_+^q$. On the other hand, for every balanced selector
$\iota$ and every admissible $h$,
\[
 \Psi_r(h)\le\E\bigl[U_\iota^r-h(E_\iota)\bigr]+\E[E\,h(E)]
 =\E U_\iota^r,
\]
because $\E h(E_\iota)=\E[E\,h(E)]$. Taking $\iota=\iota_q$ and
using~\eqref{eq:racecost} proves~\eqref{eq:race-minmax} together with
the attainment statements.

For the lower bound in~\eqref{eq:cavbracket} take $h(e)=r\log e$. The
inequality $u^r\ge1+r\log u$ gives pointwise
\[
 \inf_i\{U_i^r-r\log E_i\}\ge1+r\log\Bigl(\inf_i\frac{U_i}{E_i}\Bigr).
\]
The map $(u,e)\mapsto(u/e,e)$ sends the intensity to
$e\,e^{-e}\dd t\,\dd e$, so the smallest ratio
$T=\inf_iU_i/E_i$ is $\mathrm{Exp}(1)$ and $\E\log T=-\gammaEuler$. The
other dual term is $\E[E\,r\log E]=r\Gamma'(2)=r(1-\gammaEuler)$.
Consequently $\Psi_r(r\log e)\ge1+(1-2\gammaEuler)r$.

For the upper bound take the ratio winner
$\iota_0=\arg\min_iU_i/E_i$. The same factorization of the intensity
gives
\[
 T=U_{\iota_0}/E_{\iota_0}\sim\mathrm{Exp}(1),\qquad
 E_{\iota_0}\sim\mathrm{Gamma}(2,1),\qquad T\perp E_{\iota_0}.
\]
In particular $\iota_0$ is balanced, and~\eqref{eq:race-minmax} gives
$\mathcal C(r)\le\E(TE_{\iota_0})^r=\Gamma(1+r)\Gamma(2+r)$.
Finally, for every balanced $\iota$ with integrable logarithmic cost,
\[
 \E\log U_\iota=\E\log(U_\iota/E_\iota)+\E\log E_\iota
 \ge\E\log T+\psi(2)=1-2\gammaEuler,
\]
with equality at $\iota_0$. This proves~\eqref{eq:lograce}.
\end{proof}

The ratio selector is optimal for the limiting logarithmic objective, but not for positive powers in general. Section~\ref{sec:coeff} quantifies its first discrepancy from the optimized value.

\subsection{The capped cavity law}\label{sec:capped}

Fix $q>0$ and a cutoff $\lambda>0$, and put $A=\lambda/2$ and $r=1/q$. By
Theorem~\ref{thm:imported}(b) there is a unique law of a random variable
$X$ with values in $[-A,A]$, the capped valuation, whose survival
function $F(t)=\PP(X\ge t)$ and $G=-\log F$ satisfy
For all $q>0$ use the locally integrable kernel
\[
 k_q(u)=\begin{cases}q u^{q-1},&u>0,\\0,&u\le0.\end{cases}
\]
In particular no negative power of zero is taken when $q<1$; the integrals below are Lebesgue integrals with an integrable singularity at the lower endpoint.
\begin{equation}\label{eq:capped-rde}
 F(t)=\exp[-G(t)],\qquad
 G(t)=\E(t+X)_+^q=\int_{-A}^A k_q(t+x)F(x)\dd x,
 \qquad -A\le t\le A.
\end{equation}
The function $G$ is nondecreasing on $[-A,A]$, continuous by dominated convergence, and $G(-A)=0$. It is
strictly increasing, since $F(A)=e^{-G(A)}>0$ means that $X$ has an
atom at $A$. Put
\[
 \bar e_\lambda=G(A),\qquad\text{so that}\quad
 \PP(X=A)=e^{-\bar e_\lambda},
\]
and define the price map $h_\lambda(e)=G^{-1}(e)$ for $0\le e<\bar e_\lambda$
and $h_\lambda(e)=A$ for $e\ge\bar e_\lambda$. For $E\sim\mathrm{Exp}(1)$ we
have $\PP(h_\lambda(E)\ge t)=\PP(E\ge G(t))=F(t)$ for $t\in(-A,A]$, so $h_\lambda(E)$
has the law of $X$, including the atom at $A$. Finally put
\[
 J=\int_{-A}^AF(t)G(t)\dd t,\qquad
 E_{q,\lambda}=\frac q{q+1}\E(X+X')_+^{q+1},\qquad
 C^{\rm trial}_{q,\lambda}=\E X+\E[E\,h_\lambda(E)],
\]
where $X'$ is an independent copy of $X$. When the dependence on the
parameters matters we write $J=J_{q,\lambda}$.

Two elementary identities relate these quantities. First, writing
$\frac1{q+1}(X+X')_+^{q+1}=\int_{-A}^{A}(s+X')_+^q\one_{\{s\le X\}}\dd s$,
which holds because $-A\le X\le A$, and taking expectations, we get
\begin{equation}\label{eq:edge-cost}
 E_{q,\lambda}=q\int_{-A}^AF(s)\,\E(s+X')_+^q\dd s
 =q\int_{-A}^AF(s)G(s)\dd s=qJ .
\end{equation}
This is the area formula for the edge cost of the relaxed matching
problem; cf.~\cite[Sections~2--3]{Wastlund}.
Second, $h_\lambda$ is nondecreasing and continuous on $[0,\infty)$,
with $h_\lambda(0)=-A$, and constant on $[\bar e_\lambda,\infty)$.
Integrating by parts against $(e-1)e^{-e}\dd e=\dd(-e\,e^{-e})$ and
substituting $e=G(t)$ on $[0,\bar e_\lambda]$,
\begin{equation}\label{eq:mark-ibp}
 \E[(E-1)h_\lambda(E)]=\int_{[0,\infty)}e\,e^{-e}\dd h_\lambda(e)
 =\int_{-A}^AG(t)e^{-G(t)}\dd t=J,
 \qquad\text{hence}\quad C^{\rm trial}_{q,\lambda}=2\E X+J .
\end{equation}

The capped law is the solution of a capped version of the Poisson race
of Section~\ref{sec:race}. Let $\{(U_i,E_i)\}$ be a Poisson process on
$(0,\infty)^2$ with intensity $\dd u\,e^{-e}\dd e$. For a measurable
price $h:(0,\infty)\to(-\infty,A]$ with $\E[E|h(E)|]<\infty$ put
\begin{equation}\label{eq:capped-functional}
 \Psi^\lambda(h)=\E\min\Bigl\{A,\inf_i\bigl(U_i^r-h(E_i)\bigr)\Bigr\}
 +\E[E\,h(E)].
\end{equation}
Since $h\le A$, the minimum lies in $[-A,A]$, so $\Psi^\lambda(h)$ is
well defined and finite. The first term is the expected cost of a
source which pays the reduced cost of the best target, or $A$ if no
target has reduced cost below $A$.

\begin{proposition}[Cavity price calibration]\label{prop:capped-race}
Let $q>0$, $\lambda>0$ and $r=1/q$. Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item $C^{\rm trial}_{q,\lambda}=\Psi^\lambda(h_\lambda)
 =\max\{\Psi^\lambda(h):h\le A\text{ admissible}\}$;
\item $C^{\rm trial}_{q,\lambda}=E_{q,\lambda}+\lambda e^{-\bar e_\lambda}
 =qJ+\lambda e^{-\bar e_\lambda}$;
\item $\lambda\mapsto C^{\rm trial}_{q,\lambda}$ is nondecreasing on
 $(0,\infty)$, and $0\le C^{\rm trial}_{q,\lambda}\le\Gamma(1+r)\Gamma(2+r)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Write $\varphi_h=\min\{A,\inf_i(U_i^r-h(E_i))\}$. Since $h\le A$, only
atoms with $U_i^r<2A$ can have reduced cost below $A$, and there are
finitely many of them; ties have probability zero.

\emph{The law of $\varphi_{h_\lambda}$.} For $t\le A$, the number of
atoms with $U_i^r-h_\lambda(E_i)<t$ is Poisson with mean
$\iint\one_{\{u^r<t+h_\lambda(e)\}}\dd u\,e^{-e}\dd e
=\E(t+h_\lambda(E))_+^q=\E(t+X)_+^q=G(t)$. Hence
$\PP(\varphi_{h_\lambda}\ge t)=e^{-G(t)}=F(t)$ for $-A\le t\le A$. For $t<-A$ the mean is zero, since $U_i^r-h_\lambda(E_i)>-A$, so $\varphi_{h_\lambda}\ge-A$; also $\varphi_{h_\lambda}\le A$, so $\varphi_{h_\lambda}$ has the law of $X$.
Therefore $\Psi^\lambda(h_\lambda)=\E X+\E[Eh_\lambda(E)]=C^{\rm trial}_{q,\lambda}$.

\emph{A capped selector.} Let $\iota$ be the atom minimizing
$U_i^r-h_\lambda(E_i)$ if this minimum is smaller than $A$, and let
$\iota=\varnothing$ (``unmatched'') otherwise. By Mecke's formula, a
candidate $(u,e)$ is selected precisely if $u^r-h_\lambda(e)<A$ and no
other atom has reduced cost at most $u^r-h_\lambda(e)$, so
\[
 \PP(\iota\neq\varnothing,\ E_\iota\in\dd e)
 =e^{-e}\dd e\int_0^\infty F\bigl(u^r-h_\lambda(e)\bigr)
 \one_{\{u^r-h_\lambda(e)<A\}}\dd u .
\]
With $u=t^q$ and $x=t-h_\lambda(e)$ the integral equals
$q\int_{-h_\lambda(e)}^{A}(x+h_\lambda(e))^{q-1}F(x)\dd x=G(h_\lambda(e))$ (including the endpoint changes only one radial value of measure zero)
by~\eqref{eq:capped-rde}, since $h_\lambda(e)\in[-A,A]$. As
$G(h_\lambda(e))=e\wedge\bar e_\lambda$,
\begin{equation}\label{eq:capped-selected}
 \PP(\iota\neq\varnothing,\ E_\iota\in\dd e)=(e\wedge\bar e_\lambda)\,e^{-e}\dd e,
 \qquad
 \PP(\iota=\varnothing)=\PP(\varphi_{h_\lambda}=A)=e^{-\bar e_\lambda}.
\end{equation}

\emph{Weak duality.} Let $h\le A$ be admissible. Pointwise,
$\varphi_h\le(U_\iota^r-h(E_\iota))\one_{\{\iota\ne\varnothing\}}
+A\one_{\{\iota=\varnothing\}}$. The variable $h(E_\iota)\one_{\{\iota\ne\varnothing\}}$ is integrable, since by~\eqref{eq:capped-selected} its absolute expectation is at most $\E[E|h(E)|]$. Taking expectations and
using~\eqref{eq:capped-selected},
\[
 \Psi^\lambda(h)\le\E\bigl[U_\iota^r\one_{\{\iota\ne\varnothing\}}\bigr]
 +A\,e^{-\bar e_\lambda}
 +\int_0^\infty h(e)\bigl(e-e\wedge\bar e_\lambda\bigr)e^{-e}\dd e .
\]
Since $h\le A$ and $\int_0^\infty(e-\bar e_\lambda)_+e^{-e}\dd e
=e^{-\bar e_\lambda}$, the right side is at most
\begin{equation}\label{eq:capped-R}
 R_\lambda=\E\bigl[U_\iota^r\one_{\{\iota\ne\varnothing\}}\bigr]
 +2A\,e^{-\bar e_\lambda}.
\end{equation}
For $h=h_\lambda$ both inequalities are equalities: the first by the
definition of $\iota$, the second because $h_\lambda=A$ on
$[\bar e_\lambda,\infty)$. Hence $\Psi^\lambda(h)\le R_\lambda
=\Psi^\lambda(h_\lambda)$ for every admissible $h\le A$, which proves~(i).

\emph{The matched cost.} By Mecke's formula and the substitution
$t=u^r$, with $X'=h_\lambda(E')$ for an independent
$E'\sim\mathrm{Exp}(1)$,
\begin{equation}\label{eq:capped-matched}
 \E\bigl[U_\iota^r\one_{\{\iota\ne\varnothing\}}\bigr]
 =\E\int_0^\infty qt^q\,F(t-X')\one_{\{t<A+X'\}}\dd t
 =\E\int_0^\infty qt^q\,\one_{\{t\le X+X'\}}\dd t=E_{q,\lambda},
\end{equation}
where in the second equality $X$ is independent of $X'$ and we used
that $t\le X+X'$ implies $t\le A+X'$; the event $\{t=A+X'\}$ has zero
Lebesgue measure in $t$. Together with~\eqref{eq:capped-R}
and~\eqref{eq:edge-cost} this gives~(ii).

\emph{Monotonicity and the bound.} If $\lambda<\lambda'$, every price
$h\le\lambda/2$ is admissible for $\lambda'$, and
$\Psi^{\lambda'}(h)\ge\Psi^\lambda(h)$ because
$\min\{\lambda'/2,x\}\ge\min\{\lambda/2,x\}$. By~(i),
$C^{\rm trial}_{q,\lambda'}\ge C^{\rm trial}_{q,\lambda}$. For the
upper bound, let $h\le A$ be admissible and let
$\iota_0=\arg\min_iU_i/E_i$ be the ratio winner. The map $(u,e)\mapsto(u/e,e)$ sends the intensity to $e\,e^{-e}\dd t\,\dd e$, so $T=U_{\iota_0}/E_{\iota_0}\sim\mathrm{Exp}(1)$
is independent of $E_{\iota_0}\sim\mathrm{Gamma}(2,1)$, whatever $r>0$. Then $\varphi_h\le U_{\iota_0}^r-h(E_{\iota_0})$, and
$\E h(E_{\iota_0})=\E[E\,h(E)]$, so
\[
 \Psi^\lambda(h)\le\E U_{\iota_0}^r=\E(TE_{\iota_0})^r
 =\Gamma(1+r)\Gamma(2+r).
\]
Taking $h=h_\lambda$ gives the upper bound in~(iii). Finally
$C^{\rm trial}_{q,\lambda}\ge0$ by~(ii).
\end{proof}

By~(ii) and~\eqref{eq:mark-ibp}, the two expressions of the trial value
also give the identity $\E X=A\,e^{-\bar e_\lambda}+\frac{q-1}2J$. The quantity $C^{\rm trial}_{q,\lambda}$ includes the cost of the unmatched vertices at price $\lambda/2$ per vertex; the term $E_{q,\lambda}$ includes only participating edges.

\subsection{Saturation and the trial limit}

\begin{lemma}\label{lem:saturation}
Let $q>0$, $r=1/q$, and put $c_q=\min\{e^{-1}2^{-q},2^{-2q-1}\}$ and
$\lambda_0(q)=12\,\Gamma(1+r)\Gamma(2+r)/q$. Then
$\bar e_\lambda\ge c_q\lambda^q$ for every $\lambda\ge\lambda_0(q)$.
\end{lemma}

\begin{proof}
If $F(0)\ge e^{-1}$, then
$\bar e_\lambda=\E(A+X)_+^q\ge A^qF(0)\ge e^{-1}A^q
=e^{-1}2^{-q}\lambda^q$.

Otherwise $G(0)>1$, and the monotonicity of $G$ gives
$F(t)\le F(t)G(t)$ for $t\ge0$. Hence $\E X_+=\int_0^AF(t)\dd t\le J$.
By~\eqref{eq:mark-ibp} and Proposition~\ref{prop:capped-race}(iii),
$\E X=(C^{\rm trial}_{q,\lambda}-J)/2\ge-J/2$, so
$\E X_-=\E X_+-\E X\le\frac32J$. By Proposition~\ref{prop:capped-race}(ii)--(iii),
$qJ\le C^{\rm trial}_{q,\lambda}\le\Gamma(1+r)\Gamma(2+r)$. By Markov's
inequality,
\[
 \PP(X<-A/2)\le\frac{2\E X_-}A\le\frac{3\Gamma(1+r)\Gamma(2+r)}{qA}
 \le\frac12
\]
as soon as $A\ge6\Gamma(1+r)\Gamma(2+r)/q$, that is,
$\lambda\ge\lambda_0(q)$. Then
\[
 \bar e_\lambda=\E(A+X)_+^q\ge(A/2)^q\,\PP(X\ge-A/2)
 \ge2^{-q-1}A^q=2^{-2q-1}\lambda^q .
\]
In both cases $\bar e_\lambda\ge c_q\lambda^q$.
\end{proof}

In particular, for the cutoff $\lambda=L^\alpha$ with $L=\Theta_\alpha d$
used from Section~\ref{sec:cells} on, $\lambda^q=L$, and once
$\lambda\ge\lambda_0(q)$ the quantities $e^{-\bar e_\lambda}$ and
$\lambda e^{-\bar e_\lambda}$ are bounded by
$(1+L+\lambda)e^{-c_q\Theta_\alpha d}$, hence exponentially small in $d$.

\begin{lemma}[Uniform saturation as the ratio tends to zero]\label{lem:uniform-saturation}
There is a numerical $d_0$ such that for all $d\ge d_0$ and $1/d\le r\le1$,
with $q=1/r$, $L=d^4$ and $\lambda=L^r$, the capped valuation satisfies
\begin{equation}\label{eq:uniform-saturation}
 \E X\ge\tfrac12-Cr,\qquad \bar e_\lambda\ge L^{1/3},\qquad
 \rho_\lambda:=e^{-\bar e_\lambda}\le e^{-d^{4/3}},
\end{equation}
where $C$ is numerical.
\end{lemma}
\begin{proof}
In the variational principle of Proposition~\ref{prop:capped-race}, take the constant price $h(e)=\lambda/2$. The smallest unmarked volume $T_*=\inf_iU_i$ has the exponential law of mean one. The value of this price is $\E\min\{\lambda,T_*^r\}$, so, using $T_*^r\le1+T_*$ for $r\le1$,
\[
 C^{\rm trial}_{q,\lambda}\ge\Gamma(1+r)-\E(T_*^r-L^r)_+
 \ge\Gamma(1+r)-(L+2)e^{-L}.
\]
The identities~\eqref{eq:edge-cost}, \eqref{eq:mark-ibp} and Proposition~\ref{prop:capped-race} give
$C^{\rm trial}_{q,\lambda}=2\E X+J=qJ+\lambda\rho_\lambda$ and
$0\le J\le r\Gamma(1+r)\Gamma(2+r)$. The Gamma functions are bounded on the relevant compact intervals, and $\Gamma(1+r)\ge1-Cr$. Since $(d^4+2)e^{-d^4}\le1/d\le r$ for large $d$, we obtain $\E X\ge1/2-Cr$.

By convexity of $u\mapsto u_+^q$ for $q\ge1$,
\[
 \bar e_\lambda=\E(\lambda/2+X)_+^q
 \ge\left(\frac{L^r+1}{2}-Cr\right)_+^{1/r}.
\]
The arithmetic--geometric mean inequality gives $(L^r+1)/2\ge L^{r/2}$, while
$L^{r/2}-L^{r/3}=L^{r/3}(L^{r/6}-1)\ge (r/6)\log L$.
For $\log L\ge6C$ the parenthesis is at least $L^{r/3}$. This proves all three bounds. Unlike Lemma~\ref{lem:saturation}, this estimate does not deteriorate as $q\to\infty$.
\end{proof}

\begin{proposition}\label{prop:trial-limit}
For every $q>0$,
\begin{equation}\label{eq:trial-limit}
 \lim_{\lambda\to\infty}C^{\rm trial}_{q,\lambda}
 =\lim_{\lambda\to\infty}E_{q,\lambda}
 =\beta_{\rm bip}(q).
\end{equation}
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:capped-race}(iii), $C^{\rm trial}_{q,\lambda}$
is nondecreasing and bounded, so it has a finite limit $\ell$. By
Lemma~\ref{lem:saturation},
$\lambda e^{-\bar e_\lambda}\le\lambda e^{-c_q\lambda^q}\to0$, so by
Proposition~\ref{prop:capped-race}(ii) also $E_{q,\lambda}\to\ell$. By
Theorem~\ref{thm:imported}(c),
$\limsup_{\lambda\to\infty}E_{q,\lambda}=\beta_{\rm bip}(q)$; hence
$\ell=\beta_{\rm bip}(q)$.
\end{proof}

\begin{remark}\label{rem:bracket-all}
Proposition~\ref{prop:capped-race}(iii) and
Proposition~\ref{prop:trial-limit} give
$\mathcal C(\alpha)\le\Gamma(1+\alpha)\Gamma(2+\alpha)$ for every
$\alpha>0$. The lower bound in~\eqref{eq:cavbracket} also extends to
every $\alpha>0$. Take $h_A(e)=\min\{A,\alpha\log e\}$ in~(i), with $r=\alpha$. Since
$h_A\le\alpha\log e$ and $u^\alpha\ge1+\alpha\log u$,
\[
 \min\Bigl\{A,\inf_i\bigl(U_i^\alpha-h_A(E_i)\bigr)\Bigr\}
 \ge\min\{A,1+\alpha\log T\},\qquad T=\inf_i\frac{U_i}{E_i}\sim\mathrm{Exp}(1).
\]
Monotone convergence (note that $1+\alpha\log T$ is integrable) and dominated
convergence for $\E[E\,h_A(E)]\to\alpha(1-\gammaEuler)$ give
$\liminf_{A\to\infty}\Psi^{2A}(h_A)\ge1+(1-2\gammaEuler)\alpha$. Hence
$1+(1-2\gammaEuler)\alpha\le\mathcal C(\alpha)\le\Gamma(1+\alpha)\Gamma(2+\alpha)$
for all $\alpha>0$, without using Theorem~\ref{thm:imported}(a).
\end{remark}

\subsection{The logistic case}\label{sec:logistic}

For $q=1$ the capped law is explicit; it is a version, with a finite
cutoff, of the classical logistic solution~\cite{Aldous}.
With $A=\lambda/2$ let
$c_A\in(1,2)$ solve $c_A=1+e^{-Ac_A}$ and put
\[
 F_A(t)=\frac{c_A}{1+e^{c_At}},\quad -A\le t\le A,\qquad
 F_A(A)=e^{-Ac_A},\quad\bar e_\lambda=Ac_A.
\]
Indeed $F_A'(t)=-F_A(t)F_A(-t)$ and $F_A(-A)=1$, which is the
equation~\eqref{eq:capped-rde} for $q=1$, where
$G(t)=\int_{-t}^AF(x)\dd x$. By Proposition~\ref{prop:capped-race}(ii) the trial value is
\[
 C^{\rm trial}_{1,\lambda}
 =\int_{-A}^AF_A(t)\bigl(-\log F_A(t)\bigr)\dd t+2AF_A(A),
 \qquad
 \lim_{\lambda\to\infty}C^{\rm trial}_{1,\lambda}=\frac{\pi^2}6.
\]
The limit follows from $c_A\to1$, dominated convergence (for $A\ge1$ the integrand is bounded by
$2e^{-|t|}(2|t|+1)$, and $2AF_A(A)\le2Ae^{-A}\to0$), and the substitution
$s=(1+e^t)^{-1}$, which gives
$\int_\R(1+e^t)^{-1}\log(1+e^t)\dd t=\int_0^1\frac{-\log s}{1-s}\dd s
=\frac{\pi^2}6$. This agrees with
Proposition~\ref{prop:trial-limit} and the value
$\beta_{\rm bip}(1)=\pi^2/6$~\cite{Aldous}.

\section{The all-orders PWIT expansion}\label{sec:pwit}

This section proves the expansion in Theorem~\ref{thm:PWIT}, a statement about the mean-field curve only; its geometric consequence, Corollary~\ref{thm:zeroalpha}, is deduced from Theorem~\ref{thm:cube} in Section~\ref{sec:norm-proof}. As $r\downarrow0$ the cavity messages concentrate at $1/2$, so we rescale them around this value. The rescaled update extends to a map of class $C^K$ on signed measures of mass one (Lemma~\ref{lem:Ck}). Its linearization at $r=0$ is minus a rank-one projection, and averaging the update with the identity turns it into a contraction; implicit differentiation then expands the fixed point, and hence $\mathcal C$, to each finite order.

\subsection{Rescaling the cavity equation}

In Sections~\ref{sec:pwit}--\ref{sec:coeff} only, write $a=p/d$ for the small parameter. The reference law $\mu_0$ here is a probability on the message line, not a spatial residual measure; $\delta$ is a weight parameter. On the Poisson-weighted infinite tree (PWIT) the edge costs are \(\xi_i=U_i^a\), with \(\{U_i\}\) a rate-one Poisson process on \((0,\infty)\). Its message satisfies \[
 X_a\ \stackrel{d}=\ \min_i\{U_i^a-X_{a,i}\}.
\] The centering by $1/2$ reflects the two messages at the ends of an edge: as $a\downarrow0$, the edge scale tends to one. The formal first-order recursion is the logarithmic race $Z=\min_i(\log U_i-Z_i)$. At zero its update sends the exponential moment $M=\E e^Z$ to $1/M$; this alternating scale mode explains the eigenvalue $-1$ below. Introduce \(Z_a=(X_a-1/2)/a\) and let \(\mu_a\) be its law. The Poisson void formula becomes \begin{equation}
 \mathbb P(Z_a>t)=\exp[-H_a(t)],\qquad
 H_a(t)=\int_{\mathbb R}K_a(t+z)\,\mu_a(dz),
 \quad K_a(s)=(1+as)_+^{1/a}.
\label{eq:rescaled-rde}
\end{equation} At \(a=0\), let \(K_0(s)=e^s\). Then \(H_0(t)=e^t\) for \(\mu_0=\mathcal L(\log E)\), \(E\sim\mathrm{Exp}(1)\). Its density is \[
 f_0(t)=e^{t-e^t}.
\] Using Theorem~\ref{thm:imported}(a) and the PWIT energy formula \(\beta_{\rm bip}(q)=-q\int F_q\log F_q\), and \(X_a=1/2+aZ_a\), we have the exact identity \begin{equation}
\mathcal C(a)=\int_{\mathbb R}H_a(t)e^{-H_a(t)}\,dt.\label{eq:rescaled-energy}
\end{equation} This identity is the starting point for the coefficient calculus.

\subsection{The weighted cavity operator and a finite-order kernel lemma}

Fix \(0<\delta<1/4\), set \(z_+=\max\{z,0\}\), and define \[
 w_\delta(z)=\exp(\delta|z|+z_+),\qquad
 \|\eta\|_\delta=\int_\mathbb Rw_\delta(z)|\eta|(dz).
\] Let \(\mathcal B_\delta\) be the Banach space of signed measures of finite weighted total variation and \(\mathcal B_\delta^0\) its zero-mass subspace. The law \(\mu_0(dt)=f_0(t)dt\) with \(f_0(t)=e^{t-e^t}\) belongs to \(\mathcal B_\delta\). For signed \(\mu\in\mu_0+\mathcal B_\delta^0\) sufficiently close to \(\mu_0\), define \begin{equation}
 H_{a,\mu}(t)=\int K_a(t+z)\,\mu(dz),\qquad
 \mathscr T_a(\mu)(dt)=e^{-H_{a,\mu}(t)}H'_{a,\mu}(t)dt.
\label{eq:cavity-operator}
\end{equation} This extends the probability-valued PWIT recursion to an \emph{affine open neighborhood of signed, mass-one measures}. The signed extension need not be positive; its total mass is one. On positive probabilities it is the true recursive law.

\begin{lemma}[One-sided weighted-variation regularity]\label{lem:Ck}
Fix an integer \(K\ge1\). There exist \(a_K,\varepsilon_K>0\) such that \((a,\mu)\mapsto\mathscr T_a(\mu)\) is jointly \(C^K\) from the relative half-neighborhood \[
 [0,a_K]\times\{\mu_0+\eta:\eta\in\mathcal B_\delta^0,
                  \|\eta\|_\delta<\varepsilon_K\}
\] into \(\mu_0+\mathcal B_\delta^0\), where parameter derivatives at \(a=0\) are right derivatives. All derivatives are continuous in their multilinear operator norms with values in weighted total variation. The parameter interval may depend on \(K\).

\end{lemma}
\begin{proof} The key is a uniform elementary derivative bound for the \emph{moving cutoff}.

\emph{Auxiliary kernel estimate.} For any fixed \(K\), after decreasing \(a_K>0\) there are \(C_K,M_K<\infty\) such that for \(0\le a\le a_K\), \(s\in\mathbb R\), \(0\le j\le K\), and \(\ell=0,1\), \begin{equation}
 \boxed{\big|\partial_a^j\partial_s^\ell K_a(s)\big|
       \le C_Ke^s(1+|s|)^{M_K},}
\label{eq:kernel-bound}
\end{equation} with \(K_0(s)=e^s\). The derivatives on the left are ordinary interior derivatives for \(a>0\) and one-sided derivatives at \(a=0\), continuous also at \(1+as=0\).

Here are the details. Write \(y=1+as\) and \(F(a,s)=\log K_a(s)=a^{-1}\log y\) on \(y>0\). In the \emph{safe region} \(as\ge-1/2\), the integral identity \begin{equation}
 F(a,s)=\int_0^s\frac{du}{1+au},\quad
 \partial_a^j F(a,s)=(-1)^jj!\int_0^s\frac{u^j}{(1+au)^{j+1}}du,
 \quad \partial_a^j\partial_sF(a,s)=\frac{(-1)^jj!s^j}{(1+as)^{j+1}}
\label{eq:kernel-safe}
\end{equation} holds, with oriented integration if \(s<0\). Along the integration interval, \(1+au\ge1/2\) if \(s<0\), while \(1+au\ge1\) if \(s\ge0\). All displayed derivatives are therefore bounded by fixed polynomials in \((1+|s|)\). Since \(F(a,s)\le s\), repeated product differentiation of \(K_a=e^F\), and of \(\partial_sK_a=K_a/(1+as)\), gives \eqref{eq:kernel-bound} there.

In the \emph{moving-boundary strip} \(-1<as<-1/2\), we have \(0<y<1/2\) and \(|s|\le a^{-1}\). The ratio is \begin{equation}
 \frac{K_a(s)}{e^s}=\exp\!\left[-\frac{J(y)}a\right],
 \quad J(y)=y-1-\log y\ge\frac1{10}+\frac1{10}|\log y|,
 \qquad 0<y\le\frac12.
\label{eq:kernel-barrier}
\end{equation} (The elementary inequality follows by differentiation; it is sharp enough but not optimal.) From \(\partial_a y=s\), \(\partial_s y=a\), and \(F=\log y/a\), induction with the product rule shows that for each fixed \((j,\ell)\) the ratio \(\partial_a^j\partial_s^\ell K_a/K_a\) is a finite sum of terms bounded in absolute value by \[
 C_{K} a^{-M}y^{-M}(1+|\log y|)^M
\] for some integer \(M=M_K\). Therefore \eqref{eq:kernel-barrier} yields \begin{equation}
 \frac{|\partial_a^j\partial_s^\ell K_a(s)|}{e^s}
 \le C_K a^{-M}e^{-1/(10a)}y^{1/(10a)-M}(1+|\log y|)^M.
\label{eq:kernel-strip}
\end{equation} Choose \(a_K\) so small that \(1/(10a_K)-M\ge1\) and \(1/a_K>K+3\). Since \(\sup_{0<y\le1/2}y(1+|\log y|)^M<\infty\) and \(\sup_{0<a\le a_K}a^{-M}e^{-1/(10a)}<\infty\), the right side of \eqref{eq:kernel-strip} is uniformly bounded. It actually tends to zero as \(a\downarrow0\). For \(1+as\le0\), the zero extension has vanishing derivatives through the prescribed finite order, because \(1/a>K+3\). This proves \eqref{eq:kernel-bound} and continuity across the cutoff. Pointwise convergence of derivatives as \(a\downarrow0\) follows in the safe region for every fixed \(s\); the common polynomial majorant gives weighted dominated convergence after integration against \(\mu\).

To pass from the kernel to the operator, note that the chosen measure weight supplies arbitrary polynomial moments under the exponential tilt: \[
 \int e^z(1+|z|)^M|\eta|(dz)\le C_{M,\delta}\|\eta\|_\delta.
\] Consequently all parameter and measure derivatives of \(H_{a,\mu}\), with up to one \(t\)-derivative, are bounded in absolute value by \(C_K e^t(1+|t|)^{M_K'}\), uniformly for \(\mu\) in a fixed small neighborhood of \(\mu_0\).

These bounds alone are insufficient on the \emph{positive \(t\) tail}; we also need \(H\) itself to grow. Put \(\kappa=\mu_0([0,1])>0\). For \(t\ge0\), monotonicity and \(\partial_s\log K_a(s)\le1\) for \(s\ge0\) imply \[
 K_a(t+z)\le K_a(t)e^{z_+},\qquad z\in\mathbb R.
\] Thus for \(\mu=\mu_0+\eta\), \(\|\eta\|_\delta<\kappa/2\), \begin{equation}
 H_{a,\mu}(t)\ge(\kappa-\|\eta\|_\delta)K_a(t)
 \ge\frac\kappa2(1+a_Kt)^{1/a_K},\qquad t\ge0.
\label{eq:H-lower}
\end{equation} The last step uses monotonicity of \(a\mapsto(1+at)^{1/a}\) for \(t\ge0\). The ensuing factor \(e^{-H}\) defeats every \(e^{(1+\delta)t}(1+t)^M\) because \(1/a_K>1\). For \(t\le0\), the uniform bounds \(H=O(e^t(1+|t|)^M)\) and \(H'=O(e^t(1+|t|)^M)\) give integrability with the weight \(e^{-\delta t}\), since \(\delta<1\).

\paragraph{Operator-norm continuity.}
We record the step needed to pass from pointwise kernel estimates to genuine
Fr\'echet smoothness. For fixed $T,M<\infty$ the weight gives
\begin{equation}\label{eq:weight-tail}
\sup_{|t|\le T}\sup_{|z|>R}
\frac{e^{t+z}(1+|t+z|)^M}{w_\delta(z)}\longrightarrow0
\qquad(R\to\infty).
\end{equation}
Indeed, for $z>R$ the quotient is at most
$C_{T,M}e^{-\delta z}(1+z)^M$, whereas for $z<-R$ it is at most
$C_{T,M}e^{(1+\delta)z}(1+|z|)^M$.
Take $|t|\le T$ and split any integral against a signed measure
$\eta$ with $\|\eta\|_\delta\le1$ into $|z|\le R$ and its complement.
On the compact set all the mixed kernel derivatives of orders at most
$K$, including one $t$-derivative, are continuous jointly in $(a,t,z)$:
at $a=0$ this follows from \eqref{eq:kernel-safe}, and at a moving
zero from \eqref{eq:kernel-strip}. The compact part hence converges
in the operator norm $\mathcal B_\delta\to C([-T,T])$ as the
parameters vary. The complement is uniformly small by
\eqref{eq:weight-tail} and the majorant \eqref{eq:kernel-bound}.
The same argument in each measure variable gives operator-norm
continuity for all multilinear measure derivatives.

It remains to pass from compact $t$ to the weighted target norm.
On $t\ge T$, the lower bound \eqref{eq:H-lower} makes the factor
$e^{-H_{a,\mu}(t)}$ dominate every fixed product of derivatives of
$H_{a,\mu}$, uniformly for $a\le a_K$ and for $\mu$ in the chosen
neighborhood. The resulting bound is integrable against
$e^{(1+\delta)t}dt$ and has a tail tending to zero as $T\to\infty$.
For $t\le-T$, the common derivative bounds give
$C e^t(1+|t|)^M$, integrable against $e^{-\delta t}dt$
when $\delta<1$, with uniformly vanishing tail.
The bounds are uniform over unit-norm signed perturbations, so these
are estimates in the operator norm of multilinear maps, not merely
pointwise dominated convergence. Each candidate derivative is a finite sum of products of linear kernel functionals applied to the base measure or tangent directions, multiplied by $e^{-H}$. Each density term contains one $H'$ factor or a derivative of it. To verify that the continuous multilinear candidates are Fr\'echet derivatives, integrate the first candidate derivative along a line segment in the convex product domain. The pointwise fundamental theorem of calculus and the uniform integrable envelopes justify this identity in the weighted $L^1$ norm. Continuity in operator norm then gives a remainder $o(\|(\Delta a,\Delta\mu)\|)$; apply the same argument to each derivative candidate inductively. At zero take right segments. This proves joint one-sided $C^K$ Fr\'echet regularity into the weighted-variation space.

Finally \(H_{a,\mu}(-\infty)=0\) and \(H_{a,\mu}(+\infty)=+\infty\) for every \(\mu\) in this affine neighborhood, by the same bounds. Hence \(\int_{\mathbb R}e^{-H}H'dt=1\). The image is therefore a \emph{signed mass-one} measure. If \(\mu\) is a positive probability, then \(H'\ge0\), so the image is also a positive probability. \end{proof}

This proof establishes a one-sided \(C^K\) \emph{jet} for each prescribed \(K\), and supplies neither a common positive analyticity radius nor factorial derivative estimates.

\subsection{The rank-one derivative and the probability-preserving contraction}
\begin{proof}[Proof of the expansion in Theorem~\ref{thm:PWIT}]

For any signed measure \(\mu\) of total mass one near \(\mu_0\), at \(a=0\), \[
 H_{0,\mu}(t)=e^t M(\mu),\quad M(\mu)=\int e^z\mu(dz),
\quad \mathscr T_0(\mu)=\mathcal L(\log E-\log M(\mu)).
\] Let \(v(dt)=f_0'(t)dt=(1-e^t)f_0(t)dt\), and \(m(\eta)=\int e^z\eta(dz)\). Differentiation gives the bounded rank-one operator \begin{equation}
 D\mathscr T_0(\mu_0)\eta=m(\eta)v,\qquad m(v)=-1.\label{eq:rank-one-derivative}
\end{equation} Indeed $\int e^t f_0\,dt=1$ and integration by parts gives $m(v)=-1$. Since $v(\R)=0$, the bounded operator $P\eta=-m(\eta)v$ maps the zero-mass space to itself, satisfies $P^2=P$, and \begin{equation}
 D\mathscr T_0(\mu_0)=-P,\qquad
 (I-D\mathscr T_0(\mu_0))^{-1}=(I+P)^{-1}=I-\tfrac12P.
\label{eq:rank-one-inverse}
\end{equation}

Consider \(\mathscr S_a(\mu)=\frac12(\mu+\mathscr T_a(\mu))\). A probability is fixed by \(\mathscr S_a\) exactly when it is fixed by \(\mathscr T_a\), and \(\mathscr S_a\) preserves positivity. Equip \(\mathcal B_\delta^0\) with the equivalent norm \[
 \|\eta\|_*:=\|P\eta\|_\delta+\|(I-P)\eta\|_\delta.
\] Then \[
 D\mathscr S_0(\mu_0)=\tfrac12(I-P),\qquad
 \|D\mathscr S_0(\mu_0)\|_*\le\tfrac12.
\] By Lemma~\ref{lem:Ck}, for \(a\ge0\) sufficiently small and \(\mu\) in a small fixed neighborhood of \(\mu_0\), the derivative of \(\mathscr S_a\) has norm at most \(3/4\). Also \(\|\mathscr S_a(\mu_0)-\mu_0\|_*\le Ca\). Thus the closed ball of radius \(Ra\) about \(\mu_0\), with \(R\ge4C\), is \(\mathscr S_a\)-invariant and strictly contracting. Start with the positive probability \(\mu_0\) and iterate \(\mathscr S_a\): the sequence converges in weighted variation to a positive probability \(\mu_a\) satisfying \(\mu_a=\mathscr T_a(\mu_a)\).

For each fixed \(K\), the operator is jointly \(C^K\) on a \emph{fixed} small product neighborhood by Lemma~\ref{lem:Ck}; after choosing a sufficiently small parameter interval, all iterates remain inside it and \(\|D_\mu\mathscr S_a\|_*\le3/4\). Thus \(I-D_\mu\mathscr S_a\) is uniformly invertible by a Neumann series. Subtracting the fixed-point equations at $a$ and $b$ and using the contraction and the bounded parameter derivative first gives $\|\mu_b-\mu_a\|_*\le C|b-a|$. The first-order Fr\'echet expansion of $\mathscr S$ at $(a,\mu_a)$ now gives
\[
 (I-D_\mu\mathscr S_a(\mu_a))(\mu_b-\mu_a)
 = (b-a)\partial_a\mathscr S_a(\mu_a)+o(|b-a|).
\]
Applying the uniformly bounded inverse and passing to the difference quotient (from the right at zero) proves \[
 \mu_a'=(I-D_\mu\mathscr S_a(\mu_a))^{-1}
                 \partial_a\mathscr S_a(\mu_a).
\] Inversion is smooth on the open set of bounded invertible operators. Differentiating this established first-derivative identity, each higher derivative is uniquely determined by the same bounded inverse applied to a finite sum involving previously constructed derivatives and the mixed derivatives of \(\mathscr S\). Induction gives a \(C^K\) branch on the right, with continuous right derivatives at zero in \(\mathcal B_\delta\), and Taylor's theorem has an \(O_K(a^{K+1})\) remainder after applying the argument with \(K+1\). The interval can shrink with \(K\); no analyticity is asserted. The uniqueness theorem of Salez~\cite[Theorem~1]{Salez} for the uncapped equation at \(q>1\) identifies this positive fixed point with the physical mean-field law. Finally, the energy integral \eqref{eq:rescaled-energy} admits the same differentiation and right-Taylor argument, using the positive-tail bounds of Lemma~\ref{lem:Ck} and the negative-tail exponential estimates. This proves~\eqref{eq:pwit-expansion}; the coefficients are evaluated next. \end{proof}

\section{Recursive calculation of the coefficients}\label{sec:coeff}

The proof in Section~\ref{sec:pwit} shows that the coefficients of the measure expansion are determined order by order by the inverse rank-one derivative~\eqref{eq:rank-one-inverse}. Here we turn that observation into a finite algorithm: expand the kernel in powers of $a$, compute the measure coefficients by a triangular recursion, and read off the value coefficients $c_j$. Every integral reduces to derivatives of the Gamma function. The cubic coefficient contains the response of the optimizer, which is why it differs from the cubic term of the multiplicative race~\eqref{eq:cubic-regret}.

Define polynomials
 \(P_j(s)\) by the formal expansion \begin{equation}
 K_a(s)\sim e^s\sum_{j\ge0}a^jP_j(s),\qquad
 P_0=1,\qquad
 P_j(s)=\frac1j\sum_{\ell=1}^j
 \ell\,\frac{(-1)^\ell}{\ell+1}s^{\ell+1}P_{j-\ell}(s).
\label{eq:kernel-polynomials}
\end{equation} The first terms are \[
 P_1=-\tfrac12s^2,\quad
 P_2=\tfrac13s^3+\tfrac18s^4,\quad
 P_3=-\tfrac14s^4-\tfrac16s^5-\tfrac1{48}s^6.
\]

Let \(\mu_a=\mu_0+\sum_{j\ge1}a^j\mu_j\) denote its \emph{asymptotic} (not necessarily convergent) measure expansion. For \(j\ge1\), define \(R_j\) as the coefficient of \(a^j\) in \[
 \mathscr T_a\left(\mu_0+\sum_{i=1}^{j-1}a^i\mu_i\right).
\] Every \(R_j\) is a signed measure of total mass zero. Using the rank-one inverse \eqref{eq:rank-one-inverse}, the unique coefficient is \begin{equation}
\boxed{\mu_j=R_j+\frac12\left(\int e^zR_j(dz)\right)\,f_0'(z)dz.}\label{eq:measure-recursion}
\end{equation} This is a triangular recursion: only \(\mu_0,\ldots,\mu_{j-1}\) are needed to find \(\mu_j\).

One may compute the coefficients more efficiently in scalar polynomial form. Put \(y=e^t\), expand \[
 H_a(t)=y\left(1+\sum_{j\ge1}a^jh_j(t)\right),\qquad
 e^{-H_a(t)}=e^{-y}\left(1+\sum_{j\ge1}a^jQ_j(t,y)\right).
\] Then every \(h_j\) is a polynomial in \(t\), and every \(Q_j\) a polynomial in \((t,y)\). The density coefficient is \begin{equation}
 \mu_j(dt)=e^{-y}\left[yQ_j-\partial_tQ_j-y\partial_yQ_j\right]dt.
\label{eq:density-recursion}
\end{equation} To make this recursion explicit, given the preceding density coefficients set
\[
 b_j(t)=\sum_{i=1}^{j}\int e^zP_i(t+z)\,\mu_{j-i}(dz),
 \qquad h_j(t)=b_j(t)+m_j,\qquad m_j=\int e^z\mu_j(dz).
\]
Form $Q_j^*(t,y)$ as the coefficient of $a^j$ in
$\exp[-y(\sum_{i=1}^{j-1}a^ih_i(t)+a^jb_j(t))]$. Then
$Q_j=Q_j^*-ym_j$. Integrating the signed density coefficient by parts gives
\[
 m_j=\int_0^\infty e^{-y}Q_j(\log y,y)\,dy
     =\int_0^\infty e^{-y}Q_j^*(\log y,y)\,dy-m_j,
\]
so $m_j$ is one half of the first integral on the right. This also follows directly from the rank-one inverse. Starting with $\mu_0(dt)=e^{t-e^t}dt$, the recursion determines $h_j,Q_j$ and $\mu_j$ by finite polynomial operations. Every integral reduces to \begin{equation}
 \int_0^\infty e^{-y}y^r(\log y)^kdy
 =\left.\frac{d^k}{ds^k}\Gamma(s)\right|_{s=r+1}.
\label{eq:gamma-moments}
\end{equation} The value coefficient is simply the coefficient of \(a^j\) in \begin{equation}
 c_j=[a^j]\int_{\mathbb R}H_a(t)e^{-H_a(t)}dt.
\label{eq:value-recursion}
\end{equation} These formulas give an explicit coefficient algorithm, including the factor $1/2$ from the inverse rank-one derivative. The expansion proved above justifies the formal coefficient extraction as an asymptotic algorithm.

\subsection{The first coefficients and the cubic correction}
The constant term in~\eqref{eq:rescaled-energy} is $\int_0^\infty e^{-y}dy=1$. The first polynomial is
\[
 b_1(t)=-\tfrac12\bigl(t^2+2\psi(2)t+\Gamma''(2)\bigr),\qquad
 m_1=-\tfrac12\int_0^\infty e^{-y}y b_1(\log y)\,dy,
\]
where $\psi=\Gamma'/\Gamma$. Substitution gives $m_1=\psi(2)^2+\psi_1(2)/2$, with $\psi_1=\psi'$, and $h_1(t)=b_1(t)+m_1$. In particular $h_1(t)=-t^2/2-\psi(2)t+\psi(2)^2/2$. Expanding $H_a e^{-H_a}$ to first order in~\eqref{eq:rescaled-energy} and setting $y=e^t$ yields
\[
 c_1=\int_0^\infty e^{-y}(1-y)h_1(\log y)\dd y
     =\int_0^\infty e^{-y}\bigl(\log y+\psi(2)\bigr)\dd y
     =1-2\gammaEuler,
\]
where the second equality integrates the derivative of $ye^{-y}$ by parts. For the next orders one may use the polynomial recursion
\begin{equation}\label{eq:Q-first}
 \begin{aligned}
 Q_1&=-yh_1,\qquad Q_2=-yh_2+\tfrac12 y^2h_1^2,\\
 Q_3&=-yh_3+y^2h_1h_2-\tfrac16y^3h_1^3,\\
 c_j&=\int_0^\infty e^{-y}\left[Q_j(\log y,y)+\sum_{i=1}^j h_i(\log y)Q_{j-i}(\log y,y)\right]dy,
 \qquad Q_0=1.
 \end{aligned}
\end{equation}
For an algebraic evaluation, write $g=\gammaEuler$, $z_j=\zeta(j)$ for $j\ge2$ and $M_{n,k}=\Gamma^{(k)}(n+1)$ for integers $n,k\ge0$. The Gamma moment recursion used in~\eqref{eq:gamma-moments} is
\[
 M_{n,0}=n!,\quad
 M_{n,k}=\sum_{\ell=1}^k\binom{k-1}{\ell-1}b_{n,\ell}M_{n,k-\ell},
 \quad
 b_{n,1}=\sum_{i=1}^{n}i^{-1}-g,
\]
where $b_{n,\ell}=(-1)^\ell(\ell-1)!(z_\ell-\sum_{i=1}^n i^{-\ell})$ for $\ell\ge2$. This follows by repeated differentiation of $\Gamma'=\Gamma\psi$ and the polygamma values at integers. Substituting these moments into the successive $b_j,h_j,Q_j$ of the preceding recursion and~\eqref{eq:Q-first} gives
\[
 c_1=1-2g,\qquad c_2=2g^2-2g+z_2,\qquad
 c_3=-\frac{8g^3-12g^2+12gz_2+3z_2^2-12z_2+4z_3+3}{6}.
\]
These are exactly~\eqref{eq:coefficients-explicit}. In particular, the cost $\Gamma(1+a)\Gamma(2+a)$ of the multiplicative race satisfies
\begin{equation}\label{eq:cubic-regret}
 \Gamma(1+a)\Gamma(2+a)-\mathcal C(a)=\tfrac12(\zeta(2)-1)^2a^3+O(a^4).
\end{equation}
The first values from the same recursion are
\[
 \begin{aligned}
 c_0&=1,& c_1&=-0.1544313298030657\ldots,\\
 c_2&=1.1568585846605981\ldots,& c_3&=-0.8534354409249712\ldots,\\
 c_4&=0.8839199313291036\ldots .
 \end{aligned}
\]
Thus the cost of the logarithmic selector agrees with the optimal value to second order, but not to third. The rescaled optimal price has first correction, modulo a constant, $\tfrac12(\log e)^2+\psi(2)\log e$: indeed its value at mark $e$ is determined by $H_a(t)=e$ and expanding at $t=\log e$ gives $t=\log e-a h_1(\log e)+O_e(a^2)$. In the original price $h(e)=1/2+at$, this correction is of order $a^2$. The Taylor estimates, rather than a convergence assertion about the formal recursion, justify every prescribed finite number of coefficients.

\section{Ordinary cubes and arbitrary norms}\label{sec:cube}

We prove the dimension-uniform comparison of Theorem~\ref{thm:cube} by a single capped allocation. First, the volume-coordinate description gives a lower bound on both domains and concentrates each cell around its capped appetite. Then radial clipping and restriction to the cube leave an exactly centred signed residual. Direct multiscale pairing of this residual on a hierarchy of norm nets gives the upper bound. The cutoff estimate of Lemma~\ref{lem:uniform-saturation} makes the argument uniform down to $p/d=1/d$.

\subsection{Setting}\label{sec:cube-setting}

Fix $d$, $p\ge1$, $r=p/d$ and a norm $N_d$ with unit ball $K_d$ and
$v_d=|K_d|$. The normalized norm $\|x\|_d=v_d^{1/d}N_d(x)$ has a unit
ball of volume one. We write
$B_\rho(x)=\{y:\|y-x\|_d\le\rho\}$, so that $|B_\rho(x)|=\rho^d$; all
radii below are measured in $\|\cdot\|_d$. The cost is
\[
 c_p(x,y)=\|x-y\|_d^p=\bigl(v_dN_d(x-y)^d\bigr)^r .
\]
Let $Q_T=[0,T]^d$ and $V=T^d$. Dilating $[0,1]^d$ by $T=n^{1/d}$ turns
\eqref{eq:normalized-cost} into
$\mathcal A_{n,d,p,N_d}=n^{-1}\E\min_\sigma\sum_ic_p(X_i,Y_{\sigma(i)})$
with independent uniform points of $Q_{n^{1/d}}$.

The shape of the norm enters only through the widths
$w_i=\sup_{\|u\|_d\le1}|u_i|$ and $w_N=\max_iw_i$. If $x\in Q_T$ and
$B_\rho(x)\not\subset Q_T$, then some coordinate $x_i$ lies within
$w_i\rho$ of $\{0,T\}$; moreover $Q_T+B_\rho\subset\prod_i[-w_i\rho,T+w_i\rho]$.
Hence the inner and outer boundary layers satisfy
\begin{equation}\label{eq:norm-layers}
 \bigl|\{x\in Q_T:B_\rho(x)\not\subset Q_T\}\bigr|
 +\bigl|(Q_T+B_\rho)\setminus Q_T\bigr|
 =O_{d,N_d,\rho}(T^{d-1}) .
\end{equation}
These constants depend on $N_d$, but they disappear when $T\to\infty$
at fixed $d$ and $N_d$, which is the order of limits of
Section~\ref{sec:conventions}.

\paragraph{Marked Poisson process and Palm measures.}
Let $\Pi$ be a unit-intensity Poisson process on $\R^d$; each nucleus
$z\in\Pi$ carries a mark $E_z\sim\mathrm{Exp}(1)$ and a tie mark
$U_z$ uniform on $[0,1]$, all independent. Every allocation below assigns
a point $x$ to a nucleus minimizing a score, and equal scores are
resolved in favour of the smaller tie mark. This matters for nonsmooth
norms such as $\ell^\infty$, for which the set of points equidistant from
two nuclei may have positive volume. Translations and the reflection
$x\mapsto-x$ preserve the law of $\Pi$ and carry the marks along, so all
allocations below are translation- and reflection-covariant. For
$z\in\R^d$ and $e>0$ we write $\PP^{z,e}$, $\E^{z,e}$ for the law of
$\Pi$ with an added nucleus at $z$ of mark $e$ (and an independent tie
mark), and $\E^z=\int_0^\infty\E^{z,e}\,\mathrm e^{-e}\dd e$. The Mecke
formula~\cite{LastPenrose2018} reads
\begin{equation}\label{eq:norm-mecke}
 \E\sum_{z\in\Pi}g(z,\Pi)=\int_{\R^d}\E^z g(z,\Pi)\dd z
\end{equation}
for measurable $g\ge0$, where on the right $\Pi$ contains the added
nucleus. For a Borel set $C$ of finite volume, a point $z$ and
$0\le v\le|C|$, the radial clipping of $C$ to volume $v$ (around $z$) is
$C\cap B_\rho(z)$, where $\rho$ is the least radius with
$|C\cap B_\rho(z)|\ge v$; since spheres of $\|\cdot\|_d$ are
Lebesgue-null, its volume equals $v$.

\paragraph{Poissonization on the cube.}
The nuclei in $Q_T$ are the targets. Let $N_V=\#(\Pi\cap Q_T)$,
$S=\sum_{z\in\Pi\cap Q_T}E_z$ and $\theta=S/V$. Define
\begin{equation}\label{eq:norm-cube-poisson-cost}
 \mathcal P^{\rm cube}(V)=\frac1V\,\E\OT_{c_p}\Bigl(\theta\one_{Q_T}\dd x,
   \sum_{z\in\Pi\cap Q_T}E_z\delta_z\Bigr),
\end{equation}
with $\OT=0$ when $S=0$. Nuclei outside $Q_T$ are used only to define
auxiliary allocations; they are never targets.

\begin{lemma}\label{lem:norm-cube-poisson}
For every $d$, $p\ge1$ and norm $N_d$,
\[
 \liminf_{n\to\infty}\mathcal A_{n,d,p,N_d}
 \ge\liminf_{V\to\infty}\mathcal P^{\rm cube}(V),
 \qquad
 \limsup_{n\to\infty}\mathcal A_{n,d,p,N_d}
 \le\limsup_{V\to\infty}\mathcal P^{\rm cube}(V).
\]
\end{lemma}

\begin{proof}
Apply the normed-cube version of the exact identity~\eqref{eq:poissonization} to the targets in $Q_T$:
\[
 \mathcal P^{\rm cube}(V)=v_d^r V^{r-1}\E[N_V b_{N_V}],
 \qquad b_m=\E W_{p,N_d;[0,1]^d}^p(\mu_m,\nu_m).
\]
The identity applies by Xu's theorem~\cite[Theorem~2]{Xu} (Theorem~\ref{thm:xu}), since the norm-power cost is continuous on the compact cube. The sequence $b_m$ is nonincreasing by Lemma~\ref{lem:monotone} and is bounded by the $p$-th power of the diameter of the unit cube in $N_d$. Lemma~\ref{lem:depoisson} with $\kappa=v_d^r$ gives the two asserted inequalities.
\end{proof}

\paragraph{Capped prices.}
Let $q=1/r$ and $\lambda>0$. Let $X_\lambda\in[-\lambda/2,\lambda/2]$ be the
capped valuation of Theorem~\ref{thm:imported}\,(b) at pseudo-dimension $q$,
with survival function $F_\lambda(t)=\PP(X_\lambda\ge t)$ and
$G_\lambda=-\log F_\lambda$. By \eqref{eq:capped-rde},
\begin{equation}\label{eq:norm-rde}
 G_\lambda(t)=\E(t+X_\lambda)_+^q,\qquad |t|\le\lambda/2 .
\end{equation}
The function $G_\lambda$ is continuous and increasing, with
$G_\lambda(-\lambda/2)=0$. Put
\[
 \bar e_\lambda=G_\lambda(\lambda/2),\qquad
 \rho_\lambda=\mathrm e^{-\bar e_\lambda}=\PP(X_\lambda=\lambda/2),\qquad
 h_\lambda(e)=G_\lambda^{-1}(e\wedge\bar e_\lambda),
\]
so that $h_\lambda(E)$ has the law of $X_\lambda$ when $E\sim\mathrm{Exp}(1)$,
and let $C^{\rm trial}_{q,\lambda}=\E X_\lambda+\E[E\,h_\lambda(E)]$ be the
trial value of Section~\ref{sec:capped}. By
Proposition~\ref{prop:trial-limit},
$C^{\rm trial}_{q,\lambda}\to\beta_{\rm bip}(q)=\mathcal C(r)$ as
$\lambda\to\infty$.

The capped allocation gives each nucleus the price $h_z=h_\lambda(E_z)$ and
uses the potential
\[
 \phi_\lambda(x)=\min\Bigl\{\frac\lambda2,\ \inf_{z\in\Pi}\bigl(c_p(x,z)-h_z\bigr)\Bigr\}.
\]
The cell $C_z$ of $z$ is the set of $x$ with $c_p(x,z)-h_z<\lambda/2$ at
which $z$ minimizes $c_p(x,\cdot)-h_\cdot$. Put
\[
 R=\lambda^{1/p},\qquad L=R^d=\lambda^{1/r}.
\]
Since $h_z\le\lambda/2$, the condition $c_p(x,z)-h_z<\lambda/2$ forces
$\|x-z\|_d<R$. Thus $C_z\subset B_R(z)$, only finitely many nuclei compete
at each point, the cells are disjoint, $\phi_\lambda(x)=c_p(x,z)-h_z$ on
$C_z$, and $\phi_\lambda=\lambda/2$ outside $\bigcup_zC_z$.

\subsection{Volume-coordinate race and the lower bound}\label{sec:normed-race}

\begin{proposition}\label{prop:norm-race}
Let $N_d$ be any norm.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For all $x$ and $t>0$, $|\{y:c_p(x,y)<t\}|=t^{1/r}$. Consequently,
for every $x$, the points $(\|x-z\|_d^d,E_z)$, $z\in\Pi$, form a Poisson
process on $(0,\infty)^2$ with intensity $\dd u\,\mathrm e^{-e}\dd e$,
which is the race of Section~\ref{sec:race}.
\item For every $\lambda>0$ and every $x$, $\phi_\lambda(x)$ has the law of
$X_\lambda$. In particular $\PP(\phi_\lambda(x)=\lambda/2)=\rho_\lambda$.
\item For every $\lambda>0$ and $e>0$,
$\E^{0,e}|C_0|=e\wedge\bar e_\lambda$.
\end{enumerate}
\end{proposition}

\begin{proof}
The set in (i) is the ball $B_{t^{1/p}}(x)$, of volume $t^{d/p}=t^{1/r}$;
the second assertion follows from the mapping theorem for Poisson
processes. For (ii), let $t\le\lambda/2$. The event
$\{\phi_\lambda(x)\ge t\}$ is the event that no nucleus satisfies
$c_p(x,z)<t+h_\lambda(E_z)$. By (i) and since $h_\lambda(E)$ has the law of
$X_\lambda$, its Poisson void probability is
\[
 \PP(\phi_\lambda(x)\ge t)
 =\exp\Bigl(-\int_0^\infty\bigl(t+h_\lambda(e)\bigr)_+^{q}\,\mathrm e^{-e}\dd e\Bigr)
 =\exp\bigl(-\E(t+X_\lambda)_+^q\bigr)=F_\lambda(t)
\]
by \eqref{eq:norm-rde}. Both variables lie in $[-\lambda/2,\lambda/2]$, so
their laws coincide; at $t=\lambda/2$ this gives the atom $\rho_\lambda$.

For (iii), let $h=h_\lambda(e)$. Under $\PP^{0,e}$ the other nuclei form a
copy of $\Pi$, and $x\in C_0$ exactly when $c_p(x,0)-h<\lambda/2$ and the
infimum over the other nuclei exceeds $c_p(x,0)-h$; equality has
probability zero because $F_\lambda$ is continuous on
$[-\lambda/2,\lambda/2)$. Extending the eligibility integral to its upper endpoint adds only the single radial value $u^r-h=\lambda/2$, of zero Lebesgue measure, despite the cap atom. By (ii), with $F_\lambda(t)=0$ for
$t>\lambda/2$, and in the volume coordinate $u=\|x\|_d^d$,
\[
 \E^{0,e}|C_0|=\int_0^\infty F_\lambda(u^r-h)\dd u
 =\E\int_0^\infty\one_{\{u^r\le X_\lambda+h\}}\dd u
 =\E(h+X_\lambda)_+^q=G_\lambda(h).
\]
This is the fixed-point relation $G_\lambda(t)=\int_0^\infty F_\lambda(u^r-t)\dd u$,
that is, \eqref{eq:capped-rde} in volume coordinates. Since
$G_\lambda(h_\lambda(e))=e\wedge\bar e_\lambda$, (iii) follows.
\end{proof}

\begin{proposition}\label{prop:norm-cube-lower}
Let $d\ge1$, let $N_d$ be any norm and let $p\ge1$, $r=p/d$. Then
\begin{equation}\label{eq:norm-cube-lower}
 \liminf_{n\to\infty}\mathcal A_{n,d,p,N_d}\ge
 B_{\rm tor}^-\ge\mathcal C(r).
\end{equation}
\end{proposition}

\begin{proof}
It suffices to prove the torus bound, because the periodic distance does not exceed the ordinary distance. On the torus $\Omega_T=(\R/T\mathbb Z)^d$ of volume $V=T^d$, write $c_p$ for the $p$-th power of the quotient distance induced by the volume-normalized norm. Let $\{(Y_i,E_i)\}$ be the marked Poisson process on $\Omega_T$, $S=\sum_i E_i$ and $\theta=S/V$. For a fixed $\lambda>0$, set $h_i=h_\lambda(E_i)$ and
\[
 \phi(x)=\min\{\lambda/2,\min_i(c_p(x,Y_i)-h_i)\},
\]
where the minimum over an empty process is $+\infty$. Weak duality gives
\begin{equation}\label{eq:common-lower-dual}
 \OT_{c_p}\Bigl(\theta\dd x,\sum_iE_i\delta_{Y_i}\Bigr)
 \ge\Psi_V:=\theta\int_{\Omega_T}\phi(x)\dd x+\sum_iE_i h_i.
\end{equation}
At fixed $d,N_d,\lambda$, for all sufficiently large $T$ every nonzero vector of $T\mathbb Z^d$ has normalized norm greater than $2R$, $R=\lambda^{1/p}$. The projection of the radius-$R$ norm ball to the torus is then injective, its image is the quotient-metric ball, and it has the same volume. All the balls used in the one-point void formula are contained in such a ball. Consequently the law of $\phi(x)$ is exactly the capped law of Proposition~\ref{prop:norm-race}(ii), at every $x$. Campbell--Mecke gives $\E\sum_i E_i h_i=V\E[E h_\lambda(E)]$. Moreover $|\phi|\le\lambda/2$ and $\E|\theta-1|\le\sqrt{2/V}$, so replacing $\theta$ by $1$ in the expectation of the normalized source term costs at most $(\lambda/2)\sqrt{2/V}$. Thus
\begin{equation}\label{eq:common-dual-mean}
 \lim_{V\to\infty}\frac1V\E\Psi_V=\E X_\lambda+\E[E h_\lambda(E)]
 =C^{\rm trial}_{1/r,\lambda}.
\end{equation}
The normed-torus version of~\eqref{eq:poissonization} and Lemma~\ref{lem:depoisson} now give $B_{\rm tor}^-\ge C^{\rm trial}_{1/r,\lambda}$. Let $\lambda\to\infty$ at fixed $d,p,N_d$ and apply Proposition~\ref{prop:trial-limit}.
\end{proof}

The limiting lower bound is independent of the norm; the norm only determines how large the torus must be for the cutoff balls to be nonwrapping.

\subsection{Concentration of cells}\label{sec:norm-concentration}

\begin{figure}[htbp]\centering
\begin{tikzpicture}[scale=.95]
 \draw[dashed,gray] (0,0) circle (1.55);
 \fill[inkblue!12] (-.8,.4) circle (1.55);\fill[inkblue!12] (.9,.1) circle (1.55);
 \begin{scope}\clip (-.8,.4) circle (1.55);\fill[inkblue!55] (.9,.1) circle (1.55);\end{scope}
 \draw[inkblue] (-.8,.4) circle (1.55);\draw[inkblue] (.9,.1) circle (1.55);
 \fill[inkred] (0,0) circle (2pt) node[below]{$0$};
 \fill (-.8,.4) circle (2pt) node[above left]{$x$};\fill (.9,.1) circle (2pt) node[right]{$y$};
 \node at (4.5,.75) {$\Cov(I_x,I_y)\le |B_R(x)\cap B_R(y)|$};
 \node[align=center,text width=5.2cm,font=\small] at (4.5,-.4) {Integrate over both probes;\\the sharp Young inequality\\controls the resulting convolution.};
\end{tikzpicture}
\caption{Schematic competitor regions for two eligible probes in the planted cell. Shared forbidden competitors lie in the shaded overlap. It is the \emph{integrated} overlap, not every individual overlap, that is exponentially small.}\label{fig:overlap}
\end{figure}

The following estimates use only that the competing sets are translates
of a set of given volume; they hold for arbitrarily eccentric norms.

\begin{lemma}\label{lem:norm-young}
For measurable sets $A,D\subset\R^d$ with $|A|=a$ and $|D|=b$ finite,
\begin{equation}\label{eq:norm-young}
 \int_A\int_A|(x+D)\cap(y+D)|\dd x\dd y
 =\|\one_A*\one_D\|_{L^2}^2
 \le\chi^d a^{3/2}b^{3/2},
 \qquad\chi=\frac4{3\sqrt3}<1 .
\end{equation}
\end{lemma}

\begin{proof}
Writing the overlap as $\int\one_D(z-x)\one_D(z-y)\dd z$, Fubini gives the
equality. The sharp Young inequality of Beckner and Brascamp--Lieb
\cite{BecknerYoung,BrascampLiebYoung} with exponents $(4/3,4/3,2)$ reads
$\|f*g\|_2\le A_{4/3}^{2d}\|f\|_{4/3}\|g\|_{4/3}$, where
$A_s=s^{1/(2s)}(s')^{-1/(2s')}$ and $A_{4/3}^4=4/(3\sqrt3)=\chi$. We apply
it to the two indicators, whose $L^{4/3}$ norms are $a^{3/4}$ and $b^{3/4}$.
\end{proof}

\begin{proposition}[Concentration of capped cell volumes]\label{prop:norm-capped-variance}
For every norm $N_d$, every $d\ge1$, $\lambda>0$ and $e>0$, the cell of a
nucleus planted at the origin in the capped allocation satisfies
\begin{equation}\label{eq:norm-capped-variance}
 \Var^{0,e}(|C_0|)\le\varsigma_d:=\chi^dL^3,\qquad L=\lambda^{1/r}.
\end{equation}
\end{proposition}

\begin{proof}
Let $h=h_\lambda(e)$. For a fixed probe, equality with the planted reduced cost has zero intensity in the competing marked process, since radial volumes are diffuse. Thus the forbidden-set intensities and the conditional mean do not depend on the planted tie mark. Under $\PP^{0,e}$ the cell $C_0$ lies in $B_R(0)$. Call
a probe $x$ eligible if $c_p(x,0)-h<\lambda/2$; other probes have zero
indicator. For eligible $x$ let $\mathsf F_x$ be the set of marked points
$(w,e',u)$ that beat the planted nucleus at $x$. Then $x\in C_0$ exactly
when no other nucleus lies in $\mathsf F_x$. Since $h_\lambda(e')\le\lambda/2$,
every $(w,e',u)\in\mathsf F_x$ satisfies $c_p(x,w)<\lambda$, that is,
$w\in B_R(x)$. Let $a_x,a_y$ be the intensities of $\mathsf F_x,\mathsf F_y$
and $I(x,y)$ that of $\mathsf F_x\cap\mathsf F_y$. The Poisson covariance is
\[
 \mathrm e^{-a_x-a_y}\bigl(\mathrm e^{I(x,y)}-1\bigr)
 =\mathrm e^{-(a_x+a_y-I(x,y))}\bigl(1-\mathrm e^{-I(x,y)}\bigr)
 \le I(x,y)\le|B_R(x)\cap B_R(y)| .
\]
Integrating over $B_R(0)\times B_R(0)$ and applying
Lemma~\ref{lem:norm-young} with $A=D=B_R(0)$, both of volume $L$, gives
\eqref{eq:norm-capped-variance}.
\end{proof}

\begin{lemma}\label{lem:norm-cell-locality}
Consider the capped allocation, with $R=\lambda^{1/p}$.
For every nucleus $z$, including nuclei added under a Palm measure, the
cell of $z$ lies in $B_R(z)$, and its indicator is a measurable function of
the marks of $z$ and of the marked nuclei in $B_{2R}(z)$. Consequently the
radial clipping of the cell to a volume determined by its own volume and the
mark of $z$ is determined by the same data, and it is translation- and
reflection-covariant.
\end{lemma}

\begin{proof}
If $z$ wins at $x$ then $c_p(x,z)-h_z<\lambda/2$, so
$c_p(x,z)<\lambda$ and $\|x-z\|_d<R$. A nucleus $w$ can beat $z$ at such an
$x$ only if $c_p(x,w)-h_w<\lambda/2$, which again gives $\|x-w\|_d<R$ and
therefore $\|w-z\|_d<2R$. The cell
determines its volume and hence the clipping radius. Norm balls are
symmetric and the tie marks travel with the nuclei, so translations and
the reflection act covariantly on all these objects.
\end{proof}

\subsection{Restricted allocations on the cube}\label{sec:norm-restricted}

The next lemma removes the boundary bias of a stationary allocation
restricted to $Q_T$, and controls the global factor $\theta$ by a single
total-variation estimate.

\begin{lemma}[Centred residuals at the cube boundary]\label{lem:norm-restricted}
Let $R>0$ and $L=R^d$. Suppose a translation- and reflection-covariant rule
assigns to each nucleus $z\in\Pi$ a Borel set $\widetilde C_z\subset B_R(z)$,
measurable with respect to the marks of $z$ and the marked nuclei in
$B_{2R}(z)$, such that the sets $\widetilde C_z$ are pairwise disjoint and
$|\widetilde C_z|\le E_z$. Define
\[
 \sigma_1=\one_{Q_T\setminus\bigcup_{z\in\Pi\cap Q_T}\widetilde C_z}\dd x,
 \qquad
 \tau_1=\sum_{z\in\Pi\cap Q_T}\bigl(E_z-|\widetilde C_z\cap Q_T|\bigr)\delta_z,
 \qquad
 \eta_1=\sigma_1-\tau_1 .
\]
Then, for every Borel set $A\subset Q_T$,
\begin{equation}\label{eq:norm-restricted-meanvar}
 \E\eta_1(A)=0,\qquad
 \Var\eta_1(A)\le8^d(1+L)|A|\quad(d\ge5).
\end{equation}
Put $D_z=\widetilde C_z\cap Q_T$ for $z\in\Pi\cap Q_T$. For $\theta\ge0$ set
\[
 \sigma_\theta=\Bigl(\theta\one_{Q_T}-\min\{\theta,1\}\one_{\bigcup_zD_z}\Bigr)\dd x,
 \qquad
 \tau_\theta=\sum_{z\in\Pi\cap Q_T}\bigl(E_z-\min\{\theta,1\}|D_z|\bigr)\delta_z,
 \qquad
 \eta_\theta=\sigma_\theta-\tau_\theta ;
\]
for $\theta=1$ these are the measures defined above. With $\theta=S/V$, the
measures $\sigma_\theta,\tau_\theta$ are nonnegative and have equal total
mass, and
\begin{equation}\label{eq:norm-gamma-tv}
 \|\sigma_\theta-\sigma_1\|_{\rm TV}+\|\tau_\theta-\tau_1\|_{\rm TV}
 \le V|\theta-1|,
 \qquad
 \E\|\eta_\theta-\eta_1\|_{\rm TV}\le\sqrt{2V}.
\end{equation}
\end{lemma}

\begin{proof}
We first prove exact centring. Let $k(u)=\PP^0(u\in\widetilde C_0)$, where
$\PP^0$ includes the planted mark. By \eqref{eq:norm-mecke} and
stationarity, the mean measure of the retained pairs
$\{(x,z):x\in\widetilde C_z\}$ is $k(x-z)\dd x\dd z$. Reflection covariance
gives $k(u)=k(-u)$, for every norm. Since the sets are disjoint, for
$x\in Q_T$,
\[
 \frac{\E\sigma_1(\dd x)}{\dd x}=1-\int_{Q_T}k(x-z)\dd z,
 \qquad
 \frac{\E\tau_1(\dd x)}{\dd x}=1-\int_{Q_T}k(y-x)\dd y .
\]
By evenness the two densities agree, so $\E\eta_1(A)=0$ for every Borel
$A\subset Q_T$, including sets meeting $\partial Q_T$. This is a statement
about means; pathwise, $\eta_1(Q_T)=V-S$.

We now bound the variance. Write
\[
 f(x)=\one_{\{x\notin\bigcup_{z\in\Pi\cap Q_T}\widetilde C_z\}},\quad
 \xi_z=E_z-|\widetilde C_z\cap Q_T|,\quad
 \mathcal X_A=\int_Af(x)\dd x,\quad
 \mathcal Y_A=\sum_{z\in\Pi\cap A}\xi_z ,
\]
so that $\eta_1(A)=\mathcal X_A-\mathcal Y_A$. Under $\E^z$ and $\E^{z,w}$ the
quantities $f$ and $\xi$ are recomputed in the configuration with the added
nuclei. Since $0\le f\le1$ and $0\le\xi_z\le E_z$, both $\mathcal X_A$ and
$\mathcal Y_A$ are square integrable, and the Mecke formula of first and
second order gives
\begin{align}
 \Var(\mathcal X_A)
 &=\int_{A\times A}\Cov\bigl(f(x),f(y)\bigr)\dd x\dd y,
 \label{eq:norm-restricted-ff}\\
 \Var(\mathcal Y_A)
 &=\int_A\E^z[\xi_z^2]\dd z
 +\int_{A\times A}\bigl(\E^{z,w}[\xi_z\xi_w]-\E^z[\xi_z]\E^w[\xi_w]\bigr)\dd z\dd w,
 \label{eq:norm-restricted-tt}\\
 \Cov(\mathcal X_A,\mathcal Y_A)
 &=\int_{A\times A}\bigl(\E^z[f(x)\xi_z]-\E f(x)\,\E^z[\xi_z]\bigr)\dd x\dd z .
 \label{eq:norm-restricted-ft}
\end{align}
A nucleus whose set covers $x$ lies in $B_R(x)$, and its set is determined
by the nuclei in its own $2R$-ball; hence $f(x)$ is measurable with respect
to the marked nuclei in $B_{3R}(x)$, while $\xi_z$ depends only on the marks
of $z$ and the nuclei in $B_{2R}(z)$. If $\|z-w\|_d>4R$, these neighbourhoods
are disjoint, neither insertion affects the other variable, and the
integrand in \eqref{eq:norm-restricted-tt} vanishes. For $\|x-z\|_d>5R$ the
same holds in \eqref{eq:norm-restricted-ft}, and for $\|x-y\|_d>6R$ the
variables $f(x)$ and $f(y)$ are independent. At closer separations,
$|\Cov(f(x),f(y))|\le1$, and the integrands in the last two displays are at
most $2$ in absolute value, since the added marks are independent
$\mathrm{Exp}(1)$ variables; on the diagonal $\E^z\xi_z^2\le2$. Since
$|B_\rho|=\rho^d$ and $R^d=L$,
\[
 \Var(\mathcal X_A)\le6^dL|A|,\qquad
 \Var(\mathcal Y_A)\le(2+2\cdot4^dL)|A|,\qquad
 |\Cov(\mathcal X_A,\mathcal Y_A)|\le2\cdot5^dL|A| .
\]
Hence $\Var\eta_1(A)\le(6^dL+2+2\cdot4^dL+4\cdot5^dL)|A|\le8^d(1+L)|A|$ for
$d\ge5$. No regularity of $\partial A$ is used: the restriction to $Q_T$
only multiplies the integrands by deterministic indicators.

It remains to treat the factor $\theta$. The sets $D_z$ are disjoint subsets
of $Q_T$ with $|D_z|\le E_z$, so $\sigma_\theta\ge(\theta-\min\{\theta,1\})\one_{Q_T}\dd x\ge0$
and $\tau_\theta\ge0$, and both measures have total mass
$\theta V-\min\{\theta,1\}\sum_z|D_z|$ because $\theta V=S$. If $\theta\ge1$,
then $\sigma_\theta-\sigma_1=(\theta-1)\one_{Q_T}\dd x$ and $\tau_\theta=\tau_1$.
If $\theta<1$, then $\sigma_1-\sigma_\theta=(1-\theta)\one_{Q_T\setminus\bigcup_zD_z}\dd x$
and $\tau_\theta-\tau_1=(1-\theta)\sum_z|D_z|\delta_z$, of total variation
$(1-\theta)\bigl(|Q_T\setminus\bigcup_zD_z|+\sum_z|D_z|\bigr)=(1-\theta)V$.
This proves the first bound in \eqref{eq:norm-gamma-tv}. Finally $\E S=V$
and $\Var S=2V$, so $\E|\theta-1|\le\sqrt{2/V}$.
\end{proof}

\subsection{Norm-net completion}\label{sec:norm-net}

The balancing principle is simple: at scale $s_0$, the mass to be paired locally is at most $m$ per unit volume; a centred imbalance at that scale has mean absolute size per unit volume of order $\sqrt\Upsilon s_0^{-d/2}$. Balancing these gives
\[
 s_0\asymp(\Upsilon/m^2)^{1/d},\qquad s_0^pm\asymp\Upsilon^{p/d}m^{1-2p/d}.
\]
At larger scales the cost series has ratio $2^{p-d/2}$. This explains the restriction $p<d/2$ and the exponent of $m$ in the bound.
\begin{figure}[htbp]\centering
\begin{tikzpicture}[scale=1]
 \draw[thick] (0,0) rectangle (4,3);\draw[dashed] (2,0)--(2,3);\draw[dashed] (0,1.5)--(4,1.5);
 \foreach \x/\y in {.5/.5,1.5/.7,2.4/2.5,3.2/1.1}{\fill[inkred] (\x,\y) circle(3pt);}
 \foreach \x/\y in {1.1/1.1,3.5/.5,2.7/2,1.1/2.5}{\fill[inkblue] (\x,\y) circle(3pt);}
 \draw[link] (.5,.5)--(1.1,1.1);\draw[link] (3.2,1.1)--(3.5,.5);\draw[link] (2.4,2.5)--(2.7,2);
 \draw[-{Latex},thick,dashed,inkred] (1.5,.7)--(1.1,2.5);
 \node[align=left,text width=5.4cm,font=\small] at (7.5,1.5) {\textcolor{inkred}{Source residual} and \textcolor{inkblue}{target residual}. First pair within each fine cell. Then pair the remaining opposite signs in the parent cell, directly at their original locations.};
\end{tikzpicture}
\caption{Direct multiscale pairing, illustrated using square cells instead of general norm-net cells. Solid arrows pair within a fine cell; the dashed arrow pairs between children at the next scale. No mass travels along a chain of net centres.}\label{fig:net}
\end{figure}

The residual measures of Lemma~\ref{lem:norm-restricted} are transported by a
hierarchy adapted to the norm. Coordinate dyadic cubes cannot be used with
norm-independent constants, since the $\|\cdot\|_d$-diameter of a coordinate
cube of unit volume is unbounded over norms; maximal nets of $\|\cdot\|_d$
have the required packing properties for every norm.

\begin{lemma}[Multiscale direct pairing]\label{lem:norm-net-completion}
Let $d\ge3$, let $\|\cdot\|_d$ be a norm whose unit ball has volume one, let
$1\le p<d/2$, $r=p/d$, and $s>0$, $s_j=2^js$. For every $T$ large enough,
depending on $d$, the norm and $s$, the cube $Q_T$ admits nested finite Borel
partitions $\mathcal Q_0,\ldots,\mathcal Q_{j_{\max}}$ such that
\begin{enumerate}[label=\textup{(\alph*)}]
\item every $Q\in\mathcal Q_j$ has $\|\cdot\|_d$-diameter at most $4s_j$;
\item if $s_j\le T/(dw_N)$, then $\#\mathcal Q_j\le3^dV/s_j^d$;
\item the number of the remaining levels and the number of their cells are
bounded in terms of $d$ and the norm; $\mathcal Q_{j_{\max}}=\{Q_T\}$ and
$s_{j_{\max}}=O_{d,N_d}(T)$.
\end{enumerate}
Let $\sigma,\tau$ be random nonnegative measures on $Q_T$ with equal total
mass, and $\eta=\sigma-\tau$. Suppose a random signed measure $\eta^0$
satisfies
\begin{equation}\label{eq:norm-net-hyp}
 \E\eta^0(A)=0,\qquad\Var\eta^0(A)\le\Upsilon|A|
 \qquad\text{for every Borel }A\subset Q_T,
\end{equation}
and
\[
 \E\sigma(Q_T)\le(m+o_T(1))V,\qquad
 \E\|\eta-\eta^0\|_{\rm TV}=O(\sqrt V),
\]
where $\Upsilon\ge1$ and $0<m\le1$ do not depend on $T$. Then, for
$s=3(\Upsilon/m^2)^{1/d}$,
\begin{equation}\label{eq:norm-net-result}
 \limsup_{T\to\infty}\frac1V\E\OT_{c_p}(\sigma,\tau)
 \le\Bigl(12^p+\frac{24^p}{2(1-2^{p-d/2})}\Bigr)\Upsilon^{r}m^{1-2r}.
\end{equation}
In particular, if $p\le d/2-1$, the right side is at most
$2\cdot24^p\Upsilon^rm^{1-2r}$. No constant on the right depends on the norm.
\end{lemma}

\begin{proof}
Let $Z_0\subset Q_T$ be a maximal $s$-separated set, and inductively let
$Z_j\subset Z_{j-1}$ be maximal $s_j$-separated within $Z_{j-1}$. By
maximality every point of $Q_T$ lies within $s$ of $Z_0$, and every
$z\in Z_{j-1}$ has a parent in $Z_j$ at distance at most $s_j$. Let
$\mathcal Q_0$ be the partition of $Q_T$ into closest-point cells of $Z_0$,
with a Borel tie-break, and let the cells of $\mathcal Q_j$ be the unions of
the cells of $\mathcal Q_0$ sharing the same ancestor in $Z_j$. A point of a
level-$j$ cell lies within $s+\sum_{i=1}^js_i<2s_j$ of that ancestor, which
proves (a).

The balls of radius $s_j/2$ centred at the points of $Z_j$ are disjoint and
lie in $Q_T+B_{s_j/2}\subset\prod_i[-w_is_j/2,T+w_is_j/2]$. Hence
\[
 \#Z_j\,(s_j/2)^d\le V\prod_i\Bigl(1+\frac{w_is_j}T\Bigr).
\]
If $s_j\le T/(dw_N)$, the product is at most $(1+1/d)^d\le\mathrm e$, so
$\#Z_j\le\mathrm e\,2^dV/s_j^d\le3^dV/s_j^d$ because $d\ge3$; this is (b). At
the first level with $s_j>T/(dw_N)$, we have
$\#Z_j\le\#Z_{j-1}\le3^d(2dw_N)^d$, independently of $T$, and nestedness
bounds all later counts by the same constant. Once $s_j$ exceeds the
$\|\cdot\|_d$-diameter of $Q_T$, which is $O_{d,N_d}(T)$, the set $Z_j$ is a
single point; this gives (c) with $O_{d,N_d}(1)$ remaining levels.

We pair the positive and negative parts of $\eta$ at their original
locations: first within the cells of $\mathcal Q_0$, then, at each level $j+1$, the mass
left unpaired in the children of each cell of $\mathcal Q_{j+1}$. Mass is never
moved through intermediate centres. The unpaired mass in a cell $Q$ after
its own stage is $|\eta(Q)|$, so the amount paired at level $j+1$ is at most
$\frac12\sum_{Q\in\mathcal Q_j}|\eta(Q)|$, and by (a) each paired unit
travels at most $4s_{j+1}$. With $M=\sigma(Q_T)=\tau(Q_T)$, this gives
the standard multiscale bound over nested partitions
(see~\cite[Proposition~1]{WeedBach2019}, and~\cite{BoissardLeGouic2014,FournierGuillin2015}
for earlier versions)
\begin{equation}\label{eq:norm-net-direct}
 \OT_{c_p}(\sigma,\tau)\le(4s)^pM
 +\frac12\sum_{j=0}^{j_{\max}-1}(4s_{j+1})^p\sum_{Q\in\mathcal Q_j}|\eta(Q)| .
\end{equation}
For each partition,
$\sum_Q|\eta(Q)|\le\sum_Q|\eta^0(Q)|+\|\eta-\eta^0\|_{\rm TV}$. Since
$\sum_{j<j_{\max}}s_{j+1}^p\le2s_{j_{\max}}^p=O_{d,N,p}(T^p)$, the
total-variation errors contribute $O_{d,N,p}(T^p\sqrt V)/V=O(V^{r-1/2})$
per unit volume, which vanishes because $r<1/2$.

On the levels of (b), $\E|\eta^0(Q)|\le(\Upsilon|Q|)^{1/2}$ and the
Cauchy--Schwarz inequality give
\[
 \E\sum_{Q\in\mathcal Q_j}|\eta^0(Q)|\le\bigl(\#\mathcal Q_j\,\Upsilon V\bigr)^{1/2}
 \le V\sqrt\Upsilon\,3^{d/2}s_j^{-d/2}.
\]
The remaining levels have $O_{d,N_d}(1)$ cells and $s_{j+1}=O_{d,N_d}(T)$, so
they contribute $O_{d,N,p}(T^p\sqrt{\Upsilon V})/V=O(V^{r-1/2})$ per unit
volume. Summing the geometric series over $j\ge0$,
\[
 \limsup_{T\to\infty}\frac1V\E\OT_{c_p}(\sigma,\tau)
 \le(4s)^pm+\frac{8^p}{2(1-2^{p-d/2})}\sqrt\Upsilon\,3^{d/2}s^{p-d/2}.
\]
With $s=3(\Upsilon/m^2)^{1/d}$ the first term equals $12^p\Upsilon^rm^{1-2r}$
and the second equals $24^p\Upsilon^rm^{1-2r}/(2(1-2^{p-d/2}))$, which proves
\eqref{eq:norm-net-result}. If $p\le d/2-1$, then $2^{p-d/2}\le1/2$ and the
bracket in \eqref{eq:norm-net-result} is at most $2\cdot24^p$.
\end{proof}

\section{Upper bounds on the cube}\label{sec:cube-proof}

We now combine the allocations of Section~\ref{sec:cube} with the completion
lemma. Proposition~\ref{prop:norm-cube-general} reduces the upper bound to
three quantities of a stationary allocation of $\R^d$: the mean cost at a
point, the probability that a point is not allocated, and the mean excess
of a cell over the mark of its nucleus. The nuclei outside $Q_T$ only shape
the cells.

\subsection{Local allocations}\label{sec:norm-general}

An allocation rule assigns to each marked configuration and each
$x\in\R^d$ a nucleus $J(x)$, or $J(x)=\varnothing$, measurably in the
configuration and in $x$. Its cells are $C_z=\{x:J(x)=z\}$. Under
$\E^0=\int_0^\infty\E^{0,e}\,\mathrm e^{-e}\dd e$ we write $C_0$ for the
cell of the planted nucleus and $E_0$ for its mark.

\begin{proposition}[Completion of local allocations]\label{prop:norm-cube-general}
Let $d\ge5$, $1\le p\le d/2-1$, $r=p/d$, $R>0$, $L=R^d$, and let $N_d$ be a
norm. Let $J$ be a translation- and reflection-covariant allocation rule
such that $\|x-J(x)\|_d\le R$ whenever $J(x)\ne\varnothing$, and such that
for every nucleus $z$, including nuclei added under a Palm measure, the
cell $C_z$ is determined by the marks of $z$ and the marked nuclei in
$B_{2R}(z)$. Put
\[
 g(x)=c_p(x,J(x))\one_{\{J(x)\ne\varnothing\}},\qquad
 \kappa=\E g(0),\qquad
 m=\PP\bigl(J(0)=\varnothing\bigr)+\E^0\bigl(|C_0|-E_0\bigr)_+ .
\]
Then, with $\Upsilon=8^d(1+L)$,
\begin{equation}\label{eq:norm-cube-general}
 \limsup_{n\to\infty}\mathcal A_{n,d,p,N_d}
 \le\kappa+2\cdot24^p\Upsilon^rm^{1-2r}.
\end{equation}
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:norm-cube-poisson} it suffices to bound
$\limsup_V\mathcal P^{\rm cube}(V)$. We keep the part of each cell inside
the cube up to the mark of its nucleus, bound its cost by $g$, and complete
the residual with Lemma~\ref{lem:norm-net-completion}.

Let $\widetilde C_z$ be the radial clipping of $C_z$ around $z$ to volume
$\min\{|C_z|,E_z\}$. Use radius zero at zero retained volume (discard any null singleton), and radius $R$ at full retained volume. Since $C_z\subset B_R(z)$ and the clipping radius is
determined by $C_z$ and $E_z$, the sets $\widetilde C_z$ are pairwise
disjoint subsets of $B_R(z)$ with $|\widetilde C_z|\le E_z$, determined by
the marks of $z$ and the marked nuclei in $B_{2R}(z)$. Norm balls are
symmetric, so they inherit the covariance of $J$. Thus
Lemma~\ref{lem:norm-restricted} applies; let $D_z$, $\sigma_\theta$,
$\tau_\theta$, $\eta_\theta$ be as there, with $\theta=S/V$. The plan
$\pi_{\rm keep}=\min\{\theta,1\}\sum_{z\in\Pi\cap Q_T}\one_{D_z}(x)\dd x\,\delta_z$
has marginals $\theta\one_{Q_T}\dd x-\sigma_\theta$ and
$\sum_zE_z\delta_z-\tau_\theta$. Gluing it with an optimal coupling of
$\sigma_\theta$ and $\tau_\theta$ gives
\begin{equation}\label{eq:norm-glue}
 \OT_{c_p}\Bigl(\theta\one_{Q_T}\dd x,\sum_{z\in\Pi\cap Q_T}E_z\delta_z\Bigr)
 \le\int c_p\dd\pi_{\rm keep}+\OT_{c_p}(\sigma_\theta,\tau_\theta).
\end{equation}
Every $x\in D_z$ satisfies $J(x)=z$, and the sets $D_z$ are disjoint
subsets of $Q_T$, so $\int c_p\dd\pi_{\rm keep}\le\int_{Q_T}g(x)\dd x$. By
stationarity the latter integral has expectation $\kappa V$. In particular, the expected cost of the retained (clipped and restricted) plan is at most $\kappa V$; equality is only asserted for the cost of the original untrimmed allocation over the source cube.

We now bound the residual mass. A point of $Q_T\setminus\bigcup_zD_z$
either is not allocated, or is allocated to a nucleus outside $Q_T$, or
lies in $C_z\setminus\widetilde C_z$ for some $z\in\Pi\cap Q_T$, a set of
volume $(|C_z|-E_z)_+$. Hence
\[
 \sigma_1(Q_T)\le\bigl|\{x\in Q_T:J(x)=\varnothing\}\bigr|
 +\bigl|\{x\in Q_T:J(x)\notin Q_T\cup\{\varnothing\}\}\bigr|
 +\sum_{z\in\Pi\cap Q_T}\bigl(|C_z|-E_z\bigr)_+ .
\]
The first term has expectation $V\PP(J(0)=\varnothing)$ by stationarity.
Since $\|x-J(x)\|_d\le R$, the second set lies in the inner layer of
\eqref{eq:norm-layers}. By \eqref{eq:norm-mecke} and stationarity the third
term has expectation $V\E^0(|C_0|-E_0)_+$. By \eqref{eq:norm-gamma-tv},
$\sigma_\theta(Q_T)\le\sigma_1(Q_T)+V|\theta-1|$, and $\E|\theta-1|\le\sqrt{2/V}$.
Therefore
\[
 \E\sigma_\theta(Q_T)\le\bigl(m+O_{d,N_d,R}(T^{-1}+V^{-1/2})\bigr)V .
\]
Moreover $\sigma_\theta(Q_T)\le\theta V=S$, so $\E\sigma_\theta(Q_T)\le V$.

By Lemma~\ref{lem:norm-restricted}, $\eta^0=\eta_1$ satisfies
\eqref{eq:norm-net-hyp} with $\Upsilon\ge1$, and
$\E\|\eta_\theta-\eta_1\|_{\rm TV}\le\sqrt{2V}$. For every
$m'\in(0,1]$ with $m'\ge\min\{m,1\}$, the two mass bounds give
$\E\sigma_\theta(Q_T)\le(m'+o_T(1))V$, and
Lemma~\ref{lem:norm-net-completion}, with $p\le d/2-1$, gives
\[
 \limsup_{T\to\infty}\frac1V\E\OT_{c_p}(\sigma_\theta,\tau_\theta)
 \le2\cdot24^p\Upsilon^rm'^{1-2r}.
\]
Letting $m'\downarrow\min\{m,1\}$ and using $1-2r>0$, the right side
becomes at most $2\cdot24^p\Upsilon^rm^{1-2r}$. Taking expectations in
\eqref{eq:norm-glue} and dividing by $V$ gives \eqref{eq:norm-cube-general}.
\end{proof}

\subsection{Capped prices}\label{sec:norm-capped}

\begin{proposition}\label{prop:norm-cube-capped}
Let $d\ge5$, $1\le p\le d/2-1$, $r=p/d$, $q=1/r$ and $\lambda>0$. Let $L$,
$\rho_\lambda$ and $\varsigma_d=\chi^dL^3$ be as in Section~\ref{sec:cube-setting}
and Proposition~\ref{prop:norm-capped-variance}, and
$m=\rho_\lambda+\sqrt{\varsigma_d}$. For every norm $N_d$,
\begin{equation}\label{eq:norm-cube-capped-bound}
 \limsup_{n\to\infty}\mathcal A_{n,d,p,N_d}
 \le E_{q,\lambda}+2\cdot24^p\bigl[8^d(1+L)\bigr]^{r}m^{1-2r}.
\end{equation}
\end{proposition}

\begin{proof}
Let $J(x)$ be the nucleus whose capped cell $C_z$ contains $x$, and
$J(x)=\varnothing$ if $\phi_\lambda(x)=\lambda/2$. As noted in
Section~\ref{sec:cube-setting}, $\|x-J(x)\|_d<R=\lambda^{1/p}$, and $R^d=L$.
By Lemma~\ref{lem:norm-cell-locality}, $J$ satisfies the hypotheses of
Proposition~\ref{prop:norm-cube-general}. We compute the three quantities.

By Proposition~\ref{prop:norm-race}\,(ii),
$\PP(J(0)=\varnothing)=\PP(\phi_\lambda(0)=\lambda/2)=\rho_\lambda$.

By Proposition~\ref{prop:norm-race}\,(iii), $\E^{0,e}|C_0|=e\wedge\bar e_\lambda\le e$.
Hence, by the Cauchy--Schwarz inequality and
Proposition~\ref{prop:norm-capped-variance},
$\E^{0,e}(|C_0|-e)_+\le\E^{0,e}\bigl||C_0|-\E^{0,e}|C_0|\bigr|\le\sqrt{\varsigma_d}$
for every $e>0$, and $\E^0(|C_0|-E_0)_+\le\sqrt{\varsigma_d}$.

By Proposition~\ref{prop:norm-race}\,(i), the points $(U_z,E_z)=(\|z\|_d^d,E_z)$,
$z\in\Pi$, form the Poisson process of Section~\ref{sec:capped}, and
$c_p(0,z)=U_z^r$. Thus $J(0)$ is the atom minimizing $U_z^r-h_\lambda(E_z)$
when this minimum is smaller than $\lambda/2$, and $J(0)=\varnothing$
otherwise; since ties have probability zero, this is the capped selector
$\iota$ of the proof of Proposition~\ref{prop:capped-race}. By
\eqref{eq:capped-matched}, the expected \emph{untrimmed} allocation cost is $\E g(0)=\E[U_\iota^r\one_{\{\iota\ne\varnothing\}}]=E_{q,\lambda}$. Clipping and scaling the core plan only decrease this cost.

Proposition~\ref{prop:norm-cube-general}, together with the monotonicity
of $m\mapsto m^{1-2r}$, gives \eqref{eq:norm-cube-capped-bound}.
\end{proof}

By Proposition~\ref{prop:capped-race}\,(ii)--(iii) and
Proposition~\ref{prop:trial-limit},
$E_{q,\lambda}\le C^{\rm trial}_{q,\lambda}\le\mathcal C(r)$ for every
$\lambda>0$.

\subsection{Proof of the uniform comparison and expansion}\label{sec:norm-proof}
\begin{proof}[Proof of Theorem~\ref{thm:cube}]
Take $d$ sufficiently large and $1\le p\le d/2-1$, $r=p/d$, and choose $L=d^4$, $\lambda=L^r$. By Lemma~\ref{lem:uniform-saturation},
\[
 m_d=\rho_\lambda+\sqrt{\varsigma_d}
 \le e^{-d^{4/3}}+d^6e^{-c_\chi d/2}
 \le 2d^6e^{-c_\chi d/2}.
\]
Since $E_{q,\lambda}\le C^{\rm trial}_{q,\lambda}\le\mathcal C(r)$ by Propositions~\ref{prop:capped-race} and~\ref{prop:trial-limit}, Proposition~\ref{prop:norm-cube-capped} gives the upper error
\begin{align*}
 2\cdot24^p[8^d(1+d^4)]^r m_d^{1-2r}
 &\le 2\cdot192^p(1+d^4)^{1/2}(2d^6)^{1-2r}
       e^{-(c_\chi/2)(1-2r)d}\\
 &\le8d^8\exp\bigl[-(c_\chi/2)d+(\log192+c_\chi)p\bigr].
\end{align*}
The samplewise comparison of the periodic norm with the ordinary norm transfers this upper bound to the torus. Proposition~\ref{prop:norm-cube-lower} gives the lower bound. If $p\le a_*d$ with $a_*<\alpha_{\rm net}$, the exponent is at most $-\kappa d$ for $\kappa=c_\chi/2-(\log192+c_\chi)a_*>0$; the polynomial prefactor is absorbed by reducing $\kappa$. This proves~\eqref{eq:cube-zero} and the fixed-ratio assertion, with no restriction on the sequence of norms.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:zeroalpha}]
Fix $k$ and take $r_k$ small enough for~\eqref{eq:pwit-expansion} and with $r_k<\alpha_{\rm net}$. Theorem~\ref{thm:cube} bounds the difference between any of the four accumulation values and $\mathcal C(r)$ by $O(e^{-c d})$, uniformly over $1\le p\le r_kd$ and the norms. As $r=p/d\ge1/d$, this difference is $O_k(r^{k+1})$. Combining with~\eqref{eq:pwit-expansion} proves~\eqref{eq:main-vanishing}.
\end{proof}

\subsection{Almost-sure costs}\label{sec:norm-talagrand}

The paper \cite{Talagrand1992} studies the matching problem on the ordinary
cube $[0,1]^d$ for an arbitrary norm $N$ on $\R^d$, normalizes the cost by
$\varrho_N=|\{N\le1\}|^{-1/d}$, and proves a norm-uniform high-dimensional upper bound for $p=1$. Our corollary below concerns the signed normalized asymptotic error and its higher-order expansion. Write
$M^N_{n,p}=\min_\sigma\sum_{i=1}^nN(X_i-Y_{\sigma(i)})^p$ for two independent
uniform $n$-samples of $[0,1]^d$; then
$M^N_{n,p}/(n^{1-r}\varrho_N^p)=(nv_d)^rW_{p,N;[0,1]^d}^p(\mu_n,\nu_n)$, so the
normalization \eqref{eq:normalized-cost} is that of \cite{Talagrand1992}.

\begin{corollary}\label{cor:norm-talagrand}
Let $N_d$ be a norm on $\R^d$ and $1\le p<d/2$. For each fixed $d,N_d,p$, realize the samples for all $n$ on a common probability space (for example by two infinite independent i.i.d. sequences). Let $\mathcal A^{\rm as,\pm}_{d,N_d,p}$ denote the almost-sure liminf and limsup of $M^{N_d}_{n,p}/(n^{1-r}\varrho_{N_d}^p)$ as $n\to\infty$. They are deterministic and equal to the corresponding accumulation values of $\mathcal A_{n,d,p,N_d}$. In particular, for every sequence of norms $N_d$ and $1\le p_d=o(d)$, and each fixed $k\ge0$,
\[
 \mathcal A^{\rm as,\pm}_{d,N_d,p_d}=\sum_{j=0}^k c_j(p_d/d)^j+O_k((p_d/d)^{k+1}).
\]
For $p=1$ this gives in particular
$\lim_{d\to\infty}d(\mathcal A^{\rm as,\pm}_{d,N_d,1}-1)=1-2\gammaEuler$, hence the absolute-value limit is $2\gammaEuler-1$.
The error is uniform over norm sequences; the convergence in $n$ is not. If the fixed-dimensional limit $a_d(N_d)=\lim_{n\to\infty}n^{-1+1/d}M^{N_d}_{n,1}$ exists almost surely, the same expansion applies to $a_d(N_d)/\varrho_{N_d}$.
\end{corollary}

\begin{proof}
Changing one of the $2n$ sample points changes $M^{N_d}_{n,p}$ by at most
$D=\operatorname{diam}_{N_d}([0,1]^d)^p$. At fixed $(d,N_d,p)$ the bounded
differences inequality~\cite{McDiarmid1989} gives, for every $\varepsilon>0$,
\[
 \PP\Bigl(\bigl|M^{N_d}_{n,p}-\E M^{N_d}_{n,p}\bigr|>\varepsilon n^{1-r}\varrho_{N_d}^p\Bigr)
 \le2\exp\bigl(-c_{d,N_d,p,\varepsilon}\,n^{1-2r}\bigr).
\]
This is summable in $n$ because $r<1/2$, and the Borel--Cantelli lemma
identifies the almost-sure $\liminf$ and $\limsup$ with those of the expected
normalized cost. Apply Theorem~\ref{thm:zeroalpha} for the all-orders assertion. Since $c_1=1-2\gammaEuler<0$, the first-order formula at $p=1$ gives the asserted absolute-value limit.
\end{proof}

\section{Cavity cells, fractional cores and initial concentration}\label{sec:cells}

Sections~\ref{sec:cells}--\ref{sec:proof-main} prove the upper bound in Theorem~\ref{thm:main}. The obstruction is that the direct signed-residual pairing of Section~\ref{sec:norm-net} loses summability once $p\ge d/2$. We use instead high Poisson moments: a normalized load on volume $v$ has a centred $2s$-moment of order $v^{-s}$, and $2s>2\alpha$ makes rare overloads affordable. The construction proceeds in five steps; Table~\ref{tab:mass} in Section~\ref{sec:lift} records the masses involved.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \emph{Initial allocation} (this section). The capped dual potential partitions the torus into cavity cells; each cell keeps the fraction of its volume allowed by the mark of its site. The residual consists of an exceptional source $\mu_0$ and an exceptional target $\zeta_0$, whose mean densities are exponentially small and which have Poisson-type concentration at every dyadic moment order (Proposition~\ref{prop:initial-moments}).
\item \emph{Local rescue} (Section~\ref{sec:rescue}). Two capped allocation maps serve exceptional targets from Lebesgue measure and exceptional sources by core sites, on geometrically increasing radii. Their monotonicity, insertion stability and finite range are deterministic.
\item \emph{Stage induction} (Section~\ref{sec:induction}). Moments of the stage residuals decrease along the stages: the preparatory stages use domination by the initial fields, and the remaining stages pay a locality factor. The parameter choice makes the total rescue cost exponentially small (Proposition~\ref{prop:rescue-cost}).
\item \emph{Finite-volume completion} (Section~\ref{sec:terminal}). The mass left after the last stage, and the whole configuration on a failure event, are transported across the torus; high moments make this cost vanish as $V\to\infty$.
\item \emph{Density correction and lift} (Sections~\ref{sec:lift}--\ref{sec:proof-main}). The resulting reference plan serves every target exactly but has a source density $\rho$ close to, not equal to, $\theta$. A periodic current (Theorem~\ref{thm:flux}) moves $\theta\,dx$ to $\rho\,dx$, and a single typed lift to the atomic targets keeps the core and exceptional parts separate, so that no factor $2^p$ is charged to the whole matching.
\end{enumerate}
In Sections~\ref{sec:cells}--\ref{sec:induction}, $r_k$ denotes a radius (not the ratio), $v_k$ its ball volume and $\ell_0,\ell_1$ the initial and growth exponents of the radii; $\mu_0,\zeta_0$ are spatial measures, not message laws.

Throughout Sections~\ref{sec:cells}--\ref{sec:induction}, $\alpha>0$ is fixed,
$q=1/\alpha$, and $L=\Theta_\alpha d$, $\lambda=L^\alpha$ and $R$
with $\omega_dR^d=L$ are the cutoff scales. The half-penalty is written $\lambda/2$ explicitly, since $A$ denotes Borel sets below. The capped valuation $X$, its
survival function $F$, $G=-\log F$, the mark cutoff $\bar e_\lambda=G(\lambda/2)$ and
the price map $h(e)$ are those of Section~\ref{sec:capped}; in particular $F$
and $G$ satisfy \eqref{eq:capped-rde} and $h(E)$ has the law of $X$ when
$E\sim\mathrm{Exp}(1)$. Since $X\le \lambda/2$, we have
$\bar e_\lambda=\E(\lambda/2+X)_+^q\le\lambda^q=L$. The marked Poisson process
$\eta=\sum_i\delta_{(Y_i,E_i)}$ on $\Omega_T\times(0,\infty)$ has intensity
$\mathbf m(dz,de)=dz\,e^{-e}de$, and $c_{d,\alpha}(x,y)=\omega_d^\alpha\dist(x,y)^p$.
A radius $r$ is called nonwrapping if $2r<T$; balls of nonwrapping
radius are isometric to Euclidean balls. We assume throughout that $3R$ is
nonwrapping. The conventions of Section~\ref{sec:conventions} (order of limits,
annealed moments, physical labels) are in force.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\begin{scope}
 \draw[thick] (0,0) rectangle (4.8,2.4);
 \fill[inkblue!12] (0,0)--(2.6,0)--(3.1,2.4)--(0,2.4)--cycle;
 \fill[inkred!12] (2.6,0)--(4.8,0)--(4.8,2.4)--(3.1,2.4)--cycle;
 \draw[thick] (2.6,0)--(3.1,2.4);
 \fill[inkblue] (1.3,1.1) circle(3pt) node[above]{$Y_1$};
 \fill[inkred] (3.9,1.1) circle(3pt) node[above]{$Y_2$};
 \node at (1.25,.36) {$m_1>e_1$};\node at (3.85,.36) {$m_2<e_2$};
 \node at (2.4,2.8) {Cavity cells};
\end{scope}
\begin{scope}[xshift=6cm]
 \draw[thick] (0,0) rectangle (4.8,2.4);
 \fill[inkblue!35] (0,0)--(2.6,0)--(3.1,2.4)--(0,2.4)--cycle;
 \begin{scope}\clip (0,0)--(2.6,0)--(3.1,2.4)--(0,2.4)--cycle;\fill[pattern=north east lines,pattern color=inkblue!70] (0,0) rectangle (3.2,2.4);\end{scope}
 \fill[inkred!25] (2.6,0)--(4.8,0)--(4.8,2.4)--(3.1,2.4)--cycle;
 \draw (2.6,0)--(3.1,2.4);
 \fill[inkblue] (1.3,1.1) circle(3pt); \fill[inkred] (3.9,1.1) circle(3pt);
 \draw[inkred,thick,dashed] (3.9,1.1) circle(.43);
 \node[fill=white,inner sep=2pt] at (1.4,.36) {$\nu_1=e_1$};
 \node[fill=white,inner sep=2pt] at (3.85,.36) {$\nu_2=m_2$};
 \node at (2.4,2.8) {Fractional retention};
 \node[align=center] at (1.4,-.54) {excess source\\$m_1-e_1$};
 \node[align=center] at (3.85,-.54) {unserved target\\$e_2-m_2$};
\end{scope}
\end{tikzpicture}
\caption{Appetites $e_i$ need not equal winning volumes $m_i$. Fractional retention keeps density $\min(1,e_i/m_i)$ on the whole cell, so hatching represents a fractional source defect, not a deleted spatial subcell. The dashed circle denotes remaining target demand, not its spatial support. The norm-cube proof instead uses radial clipping.}\label{fig:appetites}
\end{figure}

\subsection{Cavity cells}

Let $h_i=h(E_i)$. The capped dual potential and the cavity cells are
\begin{equation}\label{eq:cells}
\begin{gathered}
 \phi(x)=\min\Bigl\{\lambda/2,\ \min_i\bigl(c_{d,\alpha}(x,Y_i)-h_i\bigr)\Bigr\},\\
 C_i=\{x:\ c_{d,\alpha}(x,Y_i)-h_i=\phi(x)<\lambda/2\},\qquad m_i=|C_i|.
\end{gathered}
\end{equation}
All prices lie in $[-\lambda/2,\lambda/2]$. If $x\in C_i$, then
$c_{d,\alpha}(x,Y_i)<\lambda$, that is $\omega_d\dist(x,Y_i)^d<L$; hence
$C_i\subset B_R(Y_i)$ and $m_i\le L$. A site $Y_j$ can win a point of
$B_R(Y_i)$ against $Y_i$ only if it lies in $B_{2R}(Y_i)$, so $C_i$ is
determined by the marked sites in $B_{2R}(Y_i)$. The cells are disjoint up to
null sets: for $Y_i\ne Y_j$ the difference of the two reduced costs is almost everywhere
differentiable with nonvanishing gradient, so its level sets are Lebesgue-null. The price of a site depends only on its own mark; adding a new site
therefore leaves all old prices unchanged and can only shrink the old cells.

We compute the law of a cell by the void formula. For $t<\lambda/2$, the set
$\{y:\ c_{d,\alpha}(x,y)\le t+h(e)\}$ is a ball of volume $(t+h(e))_+^q$, of
radius less than $R$. Since $h(E)$ has the law of $X$,
\begin{equation}\label{eq:void}
 \PP\Bigl(\min_j\bigl(c_{d,\alpha}(x,Y_j)-h_j\bigr)>t\Bigr)
 =\exp\Bigl(-\int_0^\infty(t+h(e))_+^q\,e^{-e}de\Bigr)
 =\exp\bigl(-\E(t+X)_+^q\bigr)=F(t).
\end{equation}
By the Mecke formula~\cite{LastPenrose2018}, statements about a typical site
with mark $e$ refer to a site planted at the origin with mark $e$, added to
$\eta$; we write $C^{(e)}$ for its cell, $z=h(e)$ for its price, and
$m^{(e)}=|C^{(e)}|$. Conditional expectations given $E_i=e$ are understood in
this Palm sense. With the radial volume $v=\omega_d|x|^d$, a point $x$ lies in
$C^{(e)}$ if and only if $v^\alpha-z<\lambda/2$ and no other site has
$c_{d,\alpha}(x,Y_j)-h_j\le v^\alpha-z$. By~\eqref{eq:void},
\[
 \PP(x\in C^{(e)})=\one_{\{v^\alpha-z<\lambda/2\}}F(v^\alpha-z).
\]
Extending the eligible-probe integral to the cap endpoint changes only the single radial value $v^\alpha-z=\lambda/2$, a Lebesgue-null set even if $F$ has an atom there. Integrating in the volume coordinate and substituting $v=(t+z)^q$ gives
$\E m^{(e)}=\int_{-\lambda/2}^{\lambda/2} k_q(z+t)F(t)\dd t=G(z)$ by~\eqref{eq:capped-rde}.
Since $z=h(e)=G^{-1}(e\wedge\bar e_\lambda)$,
\begin{equation}\label{eq:cell-mean}
 \E[m_i\mid E_i=e]=e\wedge\bar e_\lambda .
\end{equation}

The variance of a cell is exponentially small relative to $L^2$, uniformly in
the mark and in $\alpha$:
\begin{equation}\label{eq:cell-variance}
 \Var(m_i\mid E_i=e)\le\chi^dL^3,\qquad
 \chi=\frac4{3\sqrt3},\qquad c_\chi=\log\frac1\chi>0 .
\end{equation}
This is the Euclidean specialization of Proposition~\ref{prop:norm-capped-variance}, with volume-normalized norm $\|x\|_d=\omega_d^{1/d}|x|$ and cutoff volume $L$. The same covariance proof is valid on the torus: all candidate sets for probes in $B_R(Y_i)$ lie inside $B_{2R}(Y_i)$, which lifts without identifications by the nonwrapping assumption. Thus the overlap integral is the same full-space integral and Lemma~\ref{lem:norm-young} gives the stated constant.

\subsection{Exact cores and the initial exceptional mass}

Let $b>0$ be the exponent fixed in~\eqref{eq:params} and put
$\delta=e^{-2bd}$; this level is used from Section~\ref{sec:rescue} on. With
the convention $E_i/0=+\infty$, the core weights, the core source measures,
the core capacities and the two exceptional measures are
\begin{equation}\label{eq:clipping}
\begin{aligned}
 w_i&=\min\Bigl\{1,\frac{E_i}{m_i}\Bigr\},
 &\mu^{\rm c}_i&=w_i\one_{C_i}\,dx,
 &\nu_i&=w_im_i=\min\{E_i,m_i\},\\
 \nu&=\sum_i\nu_i\delta_{Y_i},
 &\mu_0&=\Bigl(1-\sum_iw_i\one_{C_i}\Bigr)dx,
 &\zeta_0&=\sum_i(E_i-m_i)_+\delta_{Y_i}.
\end{aligned}
\end{equation}
The measure $\mu_0$ is the exceptional source, absolutely continuous with
density in $[0,1]$; $\zeta_0$ is the exceptional target; and $\nu$ is the
capacity of the core targets, each core site $Y_i$ receiving the core source
$\mu^{\rm c}_i$ of mass $\nu_i\le L$. A site with $m_i=0$ has no core, and its
whole mark is exceptional. For every label
$(E_i-m_i)_++\nu_i=E_i$ and $(m_i-E_i)_++\nu_i=m_i$. Moreover
$\nu(\Omega_T)+\mu_0(\Omega_T)=V$.

We now show that the exceptional measures have exponentially small mean
density: for all sufficiently large $d$,
\begin{equation}\label{eq:initial-exceptional}
 M_0:=\frac1V\E\bigl[\mu_0(\Omega_T)+\zeta_0(\Omega_T)\bigr]
 \le P_\alpha(d)\,e^{-c_\chi d/2},\qquad
 \frac1V\E\nu(\Omega_T)=1-\frac1V\E\mu_0(\Omega_T).
\end{equation}
Here and below $P_\alpha(d)$ denotes a quantity bounded by a polynomial in $d$ (for instance
$L^{3/2}\le(\Theta_\alpha d)^2$) whose coefficients
depend only on the fixed parameters $\alpha,s,b,\ell_0,\ell_1,\Theta_\alpha,k_*$ (the
parameters $s,\ell_0,\ell_1,k_*$ are fixed in Section~\ref{sec:induction}). It may change
from line to line, but never depends on the stage index $k$ or on $V$.

The second identity in~\eqref{eq:initial-exceptional} is the expectation of
$\nu(\Omega_T)+\mu_0(\Omega_T)=V$. For the first, the source not covered by
the cores consists of $\{\phi=\lambda/2\}$ and of the parts $(1-w_i)\one_{C_i}\,dx$,
of mass $m_i-\nu_i=(m_i-E_i)_+$. Hence
\[
 \mu_0(\Omega_T)+\zeta_0(\Omega_T)=|\{\phi=\lambda/2\}|+\sum_i|m_i-E_i| .
\]
By~\eqref{eq:void} at $t=\lambda/2$, $\PP(\phi(x)=\lambda/2)=F(\lambda/2)=e^{-\bar e_\lambda}$. By the
Mecke formula, the sum has mean $V\int_0^\infty e^{-e}\,\E|m^{(e)}-e|\,de$.
By~\eqref{eq:cell-mean} and~\eqref{eq:cell-variance},
\[
 \E|m^{(e)}-e|\le\bigl|\E m^{(e)}-e\bigr|+\bigl(\Var m^{(e)}\bigr)^{1/2}
 \le(e-\bar e_\lambda)_++\chi^{d/2}L^{3/2},
\]
and $\int_0^\infty(e-\bar e_\lambda)_+e^{-e}de=e^{-\bar e_\lambda}$. Altogether
\[
 M_0\le2e^{-\bar e_\lambda}+L^{3/2}e^{-c_\chi d/2}.
\]
For the first term we use Lemma~\ref{lem:saturation}, valid for every $q>0$:
for $d$ large, $\bar e_\lambda\ge c_q\lambda^q=c_q\Theta_\alpha d$. We choose
$\Theta_\alpha$ so large that $c_q\Theta_\alpha\ge c_\chi/2+1$. Then
$2e^{-\bar e_\lambda}\le2e^{-(c_\chi/2+1)d}$, which
proves~\eqref{eq:initial-exceptional}. The rate is $c_\chi/2$ rather than
$c_\chi$ because the exceptional mass is a first absolute moment of the cell
fluctuations.

The parameters are chosen in the following order: first $\alpha$; then the
moment parameter $s$ and the exponents $\ell_0,\ell_1,b$ in~\eqref{eq:params}; then
$\Theta_\alpha$ with $c_q\Theta_\alpha\ge c_\chi/2+1$, so that the saturated marks are
dominated by the cell fluctuations in~\eqref{eq:initial-exceptional}; then the
preparatory length $k_*$ by~\eqref{eq:kprep}; then the dimension $d$ large; and
finally the volume $V$ large. The polynomial factors in $L$ and $\lambda$ are absorbed at large fixed $d$.

\subsection{Concentration of the initial fields}

For a functional $\Phi$ of the marked configuration and $(z,e)\in\Omega_T\times(0,\infty)$,
the add-one derivative is $D_{z,e}\Phi=\Phi(\eta+\delta_{(z,e)})-\Phi(\eta)$.
The inserted site carries a new physical label and the old labels are kept, so
labelled measures are compared on the union of the old and new labels. For a
functional $\Phi$ and $t\ge2$ put
\[
 S_2(\Phi)=\int|D_{z,e}\Phi|^2\,\mathbf m(dz,de),\qquad
 \mathcal T_t(\Phi)=\int|D_{z,e}\Phi|^t\,\mathbf m(dz,de).
\]
For a signed measure $\sigma$, $|\sigma|$ is its total variation measure and
$\|\sigma\|_{TV}=|\sigma|(\Omega_T)$; for labelled atomic measures this is
$\sum_i|\sigma_i|$ over the union of labels.

\begin{proposition}[High moments of the initial fields]\label{prop:initial-moments}
Let $B=3L$ be the envelope of Lemma~\ref{lem:add-one}. Let $A\subset\Omega_T$ be a
deterministic Borel set of volume $v=|A|\ge1$, and let
$\xi\in\{\mu_0,\nu,\zeta_0\}$. Then for every $s\in\{1,2,4,8,\dots\}$
\begin{align}
 \E\Bigl|\frac{\xi(A)-\E\xi(A)}v\Bigr|^{2s}
 &\le C_s(1+L)^sB^{2s}v^{-s},\label{eq:initial-moment}\\
 \E\,\mathcal T_t\bigl(\xi(A)/v\bigr)&\le C_tB^tv^{1-t},\qquad t\ge2.
 \label{eq:initial-jump}
\end{align}
The constants $C_s,C_t$ depend only on $s$ and $t$.
\end{proposition}

The proof combines configurationwise add-one bounds with a recursion over
dyadic moment orders. We first estimate the effect of an insertion. Let a new
site be planted at $(z,e)$, and let the old cell $C_i$ lose the volume
$\ell_i(z,e)=|C_i\setminus C_i'|$, where primes denote quantities after the
insertion. The lost points belong to the new cell, which lies in $B_R(z)$ and
has volume at most $L$. Hence
\begin{equation}\label{eq:cell-loss}
 \ell_i(z,e)\le|C_i\cap B_R(z)|,\qquad
 \sum_i\ell_i(z,e)\le L,\qquad
 \int_{\Omega_T}\ell_i(z,e)\,dz\le Lm_i .
\end{equation}

\begin{lemma}[Integrated add-one envelope]\label{lem:add-one}
Let $B=3L$. For each distinct-site configuration, intensity-a.e. insertion $(z,e)$ and every Borel set $A$ of
volume $v$:
\begin{gather}
 \|D_{z,e}\mu_0\|_{TV}\le B,\qquad
 \|D_{z,e}\nu\|_{TV}\le B,\qquad
 \|D_{z,e}\zeta_0\|_{TV}\le B+e,\label{eq:add-one-initial}\\
 \begin{aligned}
 &\int dz\,|D_{z,e}\mu_0|(A)\le3Lv,\\
 &\int dz\,|D_{z,e}\nu|(A)\le Lv+L\sum_{Y_i\in A}m_i,\qquad
 \int dz\,|D_{z,e}\zeta_0|(A)\le ev+L\sum_{Y_i\in A}m_i .
 \end{aligned}
 \label{eq:add-one-integrated}
\end{gather}
\end{lemma}

\begin{proof}
Fix an old label $i$ with $m_i>0$; labels with $m_i=0$ do not change. Write
$\ell_i=\ell_i(z,e)$ and $m_i'=m_i-\ell_i$, and let primes denote the
quantities after the insertion. The mark $E_i$ does not change. Since
$m\mapsto\min\{E_i,m\}$ and $m\mapsto(E_i-m)_+$ are $1$-Lipschitz,
\begin{equation}\label{eq:core-change}
 |\nu_i'-\nu_i|\le\ell_i,\qquad
 \bigl|(E_i-m_i')_+-(E_i-m_i)_+\bigr|\le\ell_i .
\end{equation}
The weight can only increase, and
\begin{equation}\label{eq:weight-change}
 0\le w_i'-w_i\le\frac{\ell_i}{m_i},\qquad (w_i'-w_i)\,m_i'\le\ell_i .
\end{equation}
Indeed, if $m_i\le E_i$, then $w_i'=w_i=1$. If $m_i'\ge E_i$, then
$w_i'-w_i=E_i\ell_i/(m_im_i')$, and $E_i\le m_i'$ gives both bounds. If
$m_i'<E_i<m_i$, then $w_i'-w_i=(m_i-E_i)/m_i<\ell_i/m_i$, and $m_i'\le m_i$
gives the second bound. Since $C_i'\subset C_i$ and
$|C_i\setminus C_i'|=\ell_i$,
\[
 \|\mu^{\rm c\,\prime}_i-\mu^{\rm c}_i\|_{TV}
 =(w_i'-w_i)\,m_i'+w_i\ell_i\le2\ell_i .
\]
The new site contributes a core atom $\nu_{\rm new}\le L$, a core source of the
same mass, and an exceptional atom $(e-m_{\rm new})_+\le e$. Summing over the
old labels with $\sum_i\ell_i\le L$ gives $\|D_{z,e}\mu_0\|_{TV}\le3L$,
$\|D_{z,e}\nu\|_{TV}\le2L$ and $\|D_{z,e}\zeta_0\|_{TV}\le L+e$, which
is~\eqref{eq:add-one-initial}.

For~\eqref{eq:add-one-integrated}, decompose $-D_{z,e}\mu_0$ into the new core
source, the portions $w_i\one_{C_i\setminus C_i'}\,dx$ lost by the old cores,
and the weight increments $(w_i'-w_i)\one_{C_i'}\,dx$. The first two are
carried by the new cell, which lies in $B_R(z)$, so each has
$\int dz\,|\cdot|(A)\le\iint\one_A(x)\one_{B_R(z)}(x)\,dx\,dz=Lv$.
By~\eqref{eq:weight-change} and~\eqref{eq:cell-loss}, the third has
$\int dz\sum_i(w_i'-w_i)|A\cap C_i|\le L\sum_i|A\cap C_i|\le Lv$, because the
cells are disjoint. For the atomic measures only the old roots in $A$ and the
new atom at $z\in A$ contribute to $|D_{z,e}\xi|(A)$. Integrating
\eqref{eq:core-change} in $z$ with~\eqref{eq:cell-loss} bounds the old core
atoms and the old exceptional atoms by $L\sum_{Y_i\in A}m_i$ each, the new core
atom by $Lv$, and the new exceptional atom by $ev$.
\end{proof}

The bounds~\eqref{eq:add-one-integrated} are uniform in $e$ except for the
term $ev$, which is the actual fresh exceptional atom. For a Borel set $A$ and
$t\ge2$ we combine them in the weighted integrals
\[
 I_A^{(t)}(\xi)=\int dz\int_0^\infty e^{-e}\,b_\xi(e)^{t-1}\,|D_{z,e}\xi|(A)\,de,
 \qquad b_\xi(e)=\begin{cases}B,&\xi\in\{\mu_0,\nu\},\\ B+e,&\xi=\zeta_0.\end{cases}
\]
Since $m_i\le L$, $L\le B$ and $\int_0^\infty(B+e)\,e\,e^{-e}de=B+2$,
Lemma~\ref{lem:add-one} gives, before any expectation,
\begin{equation}\label{eq:IA-bound}
 I_A^{(2)}(\mu_0)\le CB^2v,\qquad
 I_A^{(2)}(\nu)+I_A^{(2)}(\zeta_0)\le CB^2(v+LN_A),\qquad
 N_A=\#\{i:\ Y_i\in A\}.
\end{equation}
Since $N_A\sim\Pois(v)$, every fixed moment of $v+LN_A$ is
$O_m\bigl((1+L)^mv^m\bigr)$ when $v\ge1$.

The second tool is a moment recursion for Poisson functionals.

\begin{lemma}[Dyadic Poisson moment recursion]\label{lem:dyadic-poincare}
Let $\eta$ be a Poisson process on a measurable space with $\sigma$-finite
intensity $\mathbf m$, let $\Phi$ be a functional of $\eta$ with
$\E\Phi^2<\infty$, write $D_w\Phi=\Phi(\eta+\delta_w)-\Phi(\eta)$, define
$S_2$ and $\mathcal T_t$ as above with this intensity, and let
$Z=\Phi-\E\Phi$. Then $\E Z^2\le\E S_2(\Phi)$. If $m\ge2$ is an integer and
$\E|\Phi|^{2m}<\infty$, then
\begin{equation}\label{eq:dyadic-poincare}
 \E|Z|^{2m}\le C_m\Bigl[\bigl(\E|Z|^m\bigr)^2+\E S_2(\Phi)^m+\E\,\mathcal T_{2m}(\Phi)\Bigr],
\end{equation}
where $C_m$ depends only on $m$.
\end{lemma}

\begin{proof}
The first claim is the Poisson Poincar\'e inequality~\cite{LastPenrose2018}.
The second is the standard iteration of that inequality: apply it to
$Z^m\in L^2$. Since
$D_w(Z^m)=(Z+D_w\Phi)^m-Z^m$,
\[
 \E|Z|^{2m}-\bigl(\E Z^m\bigr)^2
 \le\E\int\bigl|(Z+D_w\Phi)^m-Z^m\bigr|^2\,\mathbf m(dw).
\]
The elementary inequality $|(x+y)^m-x^m|^2\le C_m(|x|^{2m-2}|y|^2+|y|^{2m})$,
valid for real $x,y$ of either sign, bounds the right side by
$C_m[\E(|Z|^{2m-2}S_2(\Phi))+\E\,\mathcal T_{2m}(\Phi)]$. H\"older's inequality
with exponents $m/(m-1)$ and $m$ gives
\[
 \E\bigl(|Z|^{2m-2}S_2(\Phi)\bigr)
 \le\bigl(\E|Z|^{2m}\bigr)^{(m-1)/m}\bigl(\E S_2(\Phi)^m\bigr)^{1/m}.
\]
By Young's inequality, $C_mx^{(m-1)/m}y^{1/m}\le x/2+C_m'y$. Since
$\E|Z|^{2m}<\infty$, the term $\frac12\E|Z|^{2m}$ can be absorbed into the left
side, and $(\E Z^m)^2\le(\E|Z|^m)^2$. This gives~\eqref{eq:dyadic-poincare}.
\end{proof}

For $s\in\{1,2,4,\dots\}$ one starts from the Poincar\'e inequality at order
$2$ and applies~\eqref{eq:dyadic-poincare} successively with $m=2,4,\dots,s$; each application passes from order $m$ to order $2m$ for the moments of $Z$,
so that every intermediate dyadic order is used. In all applications below,
$\eta$ is the marked Poisson process on $\Omega_T\times(0,\infty)$ and
$|\Phi|\le C(V+N+\sum_iE_i)$, where $N=\eta(\Omega_T\times(0,\infty))\sim\Pois(V)$.
These variables have moments of all orders, so the integrability hypothesis
holds on the finite torus. (Alternatively, one may apply the lemma with marks
truncated at a level $M$, where all functionals are bounded by $C_M(V+N)$, and
let $M\to\infty$ by Fatou's lemma, using that the derivative bounds below are
uniform in $M$.) The constants depend on $m$ only, and not on $d$, $V$ or the
stage index.

\begin{proof}[Proof of Proposition~\ref{prop:initial-moments}]
Let $Z=(\xi(A)-\E\xi(A))/v$. Since
$|D_{z,e}\xi(A)|\le|D_{z,e}\xi|(A)\le\|D_{z,e}\xi\|_{TV}\le b_\xi(e)$ by
\eqref{eq:add-one-initial}, we have $|D_{z,e}Z|^t\le v^{-t}b_\xi(e)^{t-1}|D_{z,e}\xi|(A)$,
hence
\[
 S_2(Z)\le v^{-2}I^{(2)}_A(\xi),\qquad \mathcal T_t(Z)\le v^{-t}I_A^{(t)}(\xi).
\]
By~\eqref{eq:IA-bound} and the moments of $N_A$, for every integer $m\ge1$,
\begin{equation}\label{eq:initial-S2}
 \E S_2(Z)^m\le C_m(1+L)^mB^{2m}v^{-m}.
\end{equation}

For $\mathcal T_t$ we bound the expectation of $I_A^{(t)}$, which is smaller
than the configurationwise bound~\eqref{eq:IA-bound} suggests. For $\mu_0$, the first bound
in~\eqref{eq:add-one-integrated} is uniform in $e$, so
$I^{(t)}_A(\mu_0)\le3B^{t-1}Lv=B^tv$. For $\nu$ we use the
Mecke formula and~\eqref{eq:cell-mean}:
\begin{equation}\label{eq:palm-mean}
 \E\sum_{Y_i\in A}m_i=v\,\E_{E\sim\mathrm{Exp}(1)}(E\wedge\bar e_\lambda)\le v .
\end{equation}
Together with~\eqref{eq:add-one-integrated}, the old atoms contribute at most
$B^{t-1}Lv\le B^tv$ to $\E I^{(t)}_A(\nu)$, and the new core
atom at most $B^{t-1}Lv\le B^tv$. For $\zeta_0$ the fresh mark is integrated
against its density:
\begin{equation}\label{eq:zeta-jump}
 \E I^{(t)}_A(\zeta_0)
 \le L\,\E\sum_{Y_i\in A}m_i\int_0^\infty e^{-e}(B+e)^{t-1}de
 +v\int_0^\infty e^{-e}\,e\,(B+e)^{t-1}de
 \le C_tB^tv ,
\end{equation}
since $B\ge1$ and $t$ is fixed. Thus $\E\,\mathcal T_t(Z)\le C_tB^tv^{1-t}$ for
all three measures, which is~\eqref{eq:initial-jump}. This bound is annealed:
its configurationwise input is~\eqref{eq:add-one-integrated}, the Palm identity
\eqref{eq:palm-mean} removes the factor $L$ carried by the old roots in
\eqref{eq:IA-bound}, and the fresh mark is integrated against $e^{-e}de$.

We now prove~\eqref{eq:initial-moment} by induction over dyadic $s$. For
$s=1$, $\E Z^2\le\E S_2(Z)\le C(1+L)B^2v^{-1}$. If~\eqref{eq:initial-moment}
holds for $s$, then Lemma~\ref{lem:dyadic-poincare} with $m=2s$ (the functional
satisfies $|\xi(A)|\le C(V+N+\sum_iE_i)$), \eqref{eq:initial-S2} and
\eqref{eq:initial-jump} give
\[
 \E|Z|^{4s}\le C_s\bigl[(1+L)^{2s}B^{4s}v^{-2s}+(1+L)^{2s}B^{4s}v^{-2s}
 +B^{4s}v^{1-4s}\bigr]\le C_s(1+L)^{2s}B^{4s}v^{-2s},
\]
because $v^{1-4s}\le v^{-2s}$ for $v\ge1$. The constants are independent of
$d$, $V$, $A$ and $\alpha$.
\end{proof}

\section{Rescue maps and finite propagation}\label{sec:rescue}

\begin{figure}[htbp]\centering
\begin{tikzpicture}[font=\small,x=1cm,y=1cm]
 \node at (2.15,3.55) {Serve exceptional targets};
 \draw[inkblue!80,fill=inkblue!8] (1.65,1.65) circle(1.3);
 \draw[inkblue!80,fill=inkblue!8,fill opacity=.5] (2.9,1.65) circle(1.3);
 \fill[inkblue] (1.65,1.65) circle(3pt) node[below]{$Y_i$};
 \fill[inkblue] (2.9,1.65) circle(3pt) node[below]{$Y_j$};
 \foreach \x/\y in {.7/1.1,1.1/2.4,2.3/2.45}{\draw[link] (\x,\y)--(1.65,1.65);}
 \foreach \x/\y in {3.8/1.2,3.55/2.5,2.4/.75}{\draw[link] (\x,\y)--(2.9,1.65);}
 \node[align=center] at (2.2,-.18) {$Q=K_{r_k}*\zeta_{k-1}$\\density capped at $\delta_k$};
 \begin{scope}[xshift=6cm]
 \node at (2.15,3.55) {Serve exceptional sources};
 \fill[inkred!25] (2,1.65) circle(.47);
 \draw[inkred,dashed] (2,1.65) circle(1.35);
 \node at (2,1.65) {$x$};
 \foreach \x/\y in {.9/1.45,2.6/2.6,2.9/.8}{\fill[inkblue] (\x,\y) circle(3pt);\draw[link] (2,1.65)--(\x,\y);}
 \node[inkred] at (2.15,3.02) {$r_k$};
 \node[align=center] at (2.15,-.18) {weights $P_{i,k}(x)$\\per-label cap $\delta_k\nu_i$};
 \end{scope}
 \draw[thick,gray] (5.35,-.65)--(5.35,3.65);
 \node[align=center,text width=10.4cm] at (5.1,-1.35) {Increase $r_k=R e^{\ell_0+(k-1)\ell_1}$, decrease $\delta_k$.\\First $k_*$ stages use initial-field moments; the current-field penalty $\Lambda^{sd}$ enters at $k_*+1$.};
\end{tikzpicture}
\caption{The two capped allocations (schematic planar sections). Left: each remaining target spreads its demand on a ball; where demands overlap, only the fraction allowed by the source budget is served. Right: an exceptional source distributes mass among nearby core labels by normalized capacities, then each label caps its received mass. Unserved mass stays at its original location for the next stage. The two residuals need not balance at intermediate stages.}\label{fig:rescue}
\end{figure}

The core plan of Section~\ref{sec:cells} leaves an exceptional source $\mu_0$
and an exceptional target $\zeta_0$ of mean density at most
$P_\alpha(d)e^{-c_\chi d/2}$. We transport them in stages $k=1,2,\dots$ on
geometrically growing radii $r_k$, with two different partial plans. The
target rescue $\mathcal F$ serves exceptional target atoms from Lebesgue
measure, with source density at most a small level $\delta_k$. The source
rescue $\mathcal H$ sends exceptional source mass to the core sites, at most
$\delta_k\nu_i$ to the site $Y_i$. This section proves the deterministic
properties of these maps that the moment estimates of
Section~\ref{sec:induction} require: monotonicity, stability in total
variation under the insertion of a site, and finite range of dependence. Only
the geometry of the normalized ball kernel enters; the exponent $p$ plays no
role.

Let $K_r=|B_r|^{-1}\one_{B_r}$ be the averaging kernel of a nonwrapping radius
$r$.

\subsection{The target rescue}

For a finite positive atomic measure $\zeta$ on $\Omega_T$, a radius $r$ and a
level $\delta_\star\in[0,1]$, let $Q=K_r*\zeta$ and
\[
 \mathcal F_{r,\delta_\star}(dx,dy)
 =K_r(x-y)\min\Bigl\{1,\frac{\delta_\star}{Q(x)}\Bigr\}\,dx\,\zeta(dy),
\]
with the multiplier equal to $1$ where $Q(x)=0$. Let
$\mathcal R_{r,\delta_\star}\zeta$ be the part of $\zeta$ that is not served,
that is, $\zeta$ minus the target marginal of $\mathcal F_{r,\delta_\star}$.

\begin{lemma}\label{lem:target-rescue}
The plan $\mathcal F_{r,\delta_\star}$ moves mass over distances less than $r$
and has source marginal $\min(Q,\delta_\star)\,dx\le\delta_\star dx$. The
unserved target is
\[
 \mathcal R_{r,\delta_\star}\zeta(dy)
 =\zeta(dy)\int K_r(x-y)\Bigl(1-\frac{\delta_\star}{Q(x)}\Bigr)_+dx,
\]
so that $0\le\mathcal R_{r,\delta_\star}\zeta\le\zeta$ and
\begin{equation}\label{eq:target-residual}
 \mathcal R_{r,\delta_\star}\zeta(\Omega_T)=\int_{\Omega_T}(Q-\delta_\star)_+\,dx .
\end{equation}
The map $\mathcal R=\mathcal R_{r,\delta_\star}$ is order preserving, and
$\|\mathcal R\zeta-\mathcal R\zeta'\|_{TV}\le\|\zeta-\zeta'\|_{TV}$ for all
finite positive atomic measures $\zeta,\zeta'$.
\end{lemma}

\begin{proof}
The formula for $\mathcal R\zeta$ follows from $\int K_r(x-y)\,dx=1$ and
$1-\min\{1,\delta_\star/Q\}=(1-\delta_\star/Q)_+$. By Fubini,
$\mathcal R\zeta(\Omega_T)=\int Q(1-\delta_\star/Q)_+dx=\int(Q-\delta_\star)_+dx$.
If $\zeta\le\zeta'$, then $Q\le Q'$, and the unserved multiplier
$(1-\delta_\star/Q)_+$ is nondecreasing in $Q$, so $\mathcal R\zeta\le\mathcal R\zeta'$.
Since $Q\mapsto(Q-\delta_\star)_+$ is $1$-Lipschitz and nondecreasing,
\[
 \|\mathcal R\zeta'-\mathcal R\zeta\|_{TV}
 =\int\bigl[(Q'-\delta_\star)_+-(Q-\delta_\star)_+\bigr]dx
 \le\int(Q'-Q)\,dx=\|\zeta'-\zeta\|_{TV}
\]
for ordered inputs. For general $\zeta,\zeta'$, compare both with their common
part $\zeta\wedge\zeta'$ and add the two ordered bounds.
\end{proof}

All these statements are configurationwise; in particular they apply to the
measures obtained after the insertion of a site.

\subsection{The source rescue}

The source rescue caps the mass sent to each core site. We use the cap map,
defined for a finite positive measure $\pi$ and $c\ge0$ by
$\mathscr C_c(\pi)=\pi\min\{1,c/\pi(\Omega_T)\}$ if $\pi(\Omega_T)>0$ and
$\mathscr C_c(0)=0$.

\begin{lemma}\label{lem:cap}
For finite positive measures $\pi,\pi'$ and $c,c'\ge0$,
\begin{equation}\label{eq:cap}
 \|\mathscr C_c(\pi)-\mathscr C_{c'}(\pi')\|_{TV}\le2\|\pi-\pi'\|_{TV}+|c-c'| .
\end{equation}
\end{lemma}

\begin{proof}
At fixed $\pi$ the difference has total variation
$|\min(c,\pi(\Omega_T))-\min(c',\pi(\Omega_T))|\le|c-c'|$. At fixed $c$, let
$m=\pi(\Omega_T)$, $m'=\pi'(\Omega_T)$, $w=\min(1,c/m)$ and $w'=\min(1,c/m')$, with multiplier $1$ when its denominator is zero.
Adding and subtracting $w\pi'$ gives
$\|w\pi-w'\pi'\|_{TV}\le\|\pi-\pi'\|_{TV}+m'|w-w'|$. The scalar bound
$m'|w-w'|\le|m-m'|$ follows by checking the four positions of $m,m'$ relative
to $c$: it is trivial if $m,m'\le c$; if $m,m'\ge c$, then
$m'|c/m-c/m'|=c|m-m'|/m\le|m-m'|$; if $m\le c\le m'$, then $m'(1-c/m')=m'-c\le m'-m$;
and if $m'\le c\le m$, then $m'(1-c/m)\le m-c\le m-m'$. Since
$|m-m'|\le\|\pi-\pi'\|_{TV}$, this proves~\eqref{eq:cap}; the case of a zero
measure follows by continuity.
\end{proof}

Labels are physical labels: we take a common index set containing all sites
of both configurations under comparison and give zero capacity to missing
labels. Let $\nu=\sum_i\nu_i\delta_{Y_i}$ be a capacity measure, let
$\mu=u\,dx$ be a source with $0\le u\le1$, and let $\tau\in(0,1]$. Put
\[
 t_\nu=K_r*\nu,\qquad
 P_i^\nu(x)=\frac{\nu_iK_r(x-Y_i)}{\max(t_\nu(x),\tau)},\qquad
 \pi_i^\nu(dx)=u(x)P_i^\nu(x)\,dx .
\]
Then $\sum_iP_i^\nu\le1$, and $\sum_iP_i^\nu(x)=1$ wherever $t_\nu(x)\ge\tau$.
For $\delta_\star\in[0,1]$ the source rescue and its residual are
\begin{equation}\label{eq:source-rescue}
 \mathcal H_i=\mathscr C_{\delta_\star\nu_i}(\pi_i^\nu)
 =u\,P_i^\nu\min\Bigl\{1,\frac{\delta_\star\nu_i}{\pi_i^\nu(\Omega_T)}\Bigr\}dx,
 \qquad
 \mathcal S_{r,\delta_\star}(\mu;\nu)=\mu-\sum_i\mathcal H_i .
\end{equation}
Every cap multiplier is defined to be $1$ at zero provisional mass, including when the capacity is zero. At positive provisional mass and zero capacity it is $0$. Thus the capped measure is zero at zero provisional mass, and the multiplier is nonincreasing in provisional mass at fixed capacity. The plan $\mathcal H_i$ sends the source mass $\mathcal H_i$ to the site $Y_i$
over distances less than $r$. We have $\sum_i\mathcal H_i\le\mu$ and
$\mathcal H_i(\Omega_T)\le\delta_\star\nu_i$. The residual mass splits into a
normalization defect and a cap rejection:
\begin{equation}\label{eq:source-residual}
\begin{aligned}
 \mathcal S_{r,\delta_\star}(\mu;\nu)(\Omega_T)
 &=\int u\Bigl(1-\sum_iP_i^\nu\Bigr)dx
 +\sum_i\bigl(\pi_i^\nu(\Omega_T)-\delta_\star\nu_i\bigr)_+\\
 &\le|\{t_\nu<\tau\}|+\sum_i\bigl(\pi_i^\nu(\Omega_T)-\delta_\star\nu_i\bigr)_+ .
\end{aligned}
\end{equation}

\begin{lemma}\label{lem:source-rescue}
Let $\tau\in(0,1]$ and $\delta_\star\in[0,1]$. At fixed $\nu$, the map
$\mu\mapsto\mathcal S_{r,\delta_\star}(\mu;\nu)$ is order preserving on sources
with density in $[0,1]$, and
\begin{equation}\label{eq:source-contraction}
 \|\mathcal S_{r,\delta_\star}(\mu;\nu)-\mathcal S_{r,\delta_\star}(\mu';\nu)\|_{TV}
 \le\|\mu-\mu'\|_{TV}.
\end{equation}
At fixed $\mu$,
\begin{equation}\label{eq:source-lipschitz}
 \|\mathcal S_{r,\delta_\star}(\mu;\nu)-\mathcal S_{r,\delta_\star}(\mu;\nu')\|_{TV}
 \le\sum_i\|\mathcal H_i^\nu-\mathcal H_i^{\nu'}\|_{TV}
 \le\Bigl(\frac4\tau+\delta_\star\Bigr)\|\nu-\nu'\|_{TV},
\end{equation}
where $\mathcal H_i^\nu$ denotes the plan~\eqref{eq:source-rescue} built with
the capacities $\nu$.
In particular, for $\tau=1/2$ the Lipschitz constant in $\nu$ is at most $9$.
\end{lemma}

\begin{proof}
Fix $\nu$ and let $\mu\le\mu'$. The provisional masses
$\pi_i(\mu)(\Omega_T)=\int P_i^\nu\,d\mu$ increase, so the multipliers
$w_i(\mu)=\min\{1,\delta_\star\nu_i/\pi_i(\mu)(\Omega_T)\}$ decrease. Since
$\mathcal S(\mu;\nu)=\mu(1-\sum_iw_i(\mu)P_i^\nu)$,
\[
 \mathcal S(\mu';\nu)-\mathcal S(\mu;\nu)
 =(\mu'-\mu)\Bigl(1-\sum_iw_i(\mu')P_i^\nu\Bigr)
 +\mu\sum_i\bigl[w_i(\mu)-w_i(\mu')\bigr]P_i^\nu\ge0 .
\]
The served mass $\sum_i\min\{\pi_i(\mu)(\Omega_T),\delta_\star\nu_i\}$ is
nondecreasing in $\mu$, so the residual mass increases by at most
$(\mu'-\mu)(\Omega_T)$. Comparing general $\mu,\mu'$ with $\mu\wedge\mu'$ gives
\eqref{eq:source-contraction}.

For a change of capacities, the pointwise bound
\[
 \sum_i|P_i^\nu(x)-P_i^{\nu'}(x)|
 \le\tau^{-1}\sum_i|\nu_i-\nu_i'|K_r(x-Y_i)+\tau^{-1}|t_\nu(x)-t_{\nu'}(x)|
\]
follows from
$|P_i^\nu-P_i^{\nu'}|\le|\nu_i-\nu_i'|K_r(\cdot-Y_i)/\max(t_\nu,\tau)
+\nu_i'K_r(\cdot-Y_i)\,|\max(t_\nu,\tau)-\max(t_{\nu'},\tau)|/(\max(t_\nu,\tau)\max(t_{\nu'},\tau))$
and $\sum_i\nu_i'K_r(\cdot-Y_i)=t_{\nu'}\le\max(t_{\nu'},\tau)$. Integrating
against $u\,dx\le dx$ and using $\int K_r=1$ gives
$\sum_i\|\pi_i^\nu-\pi_i^{\nu'}\|_{TV}\le2\tau^{-1}\|\nu-\nu'\|_{TV}$.
Lemma~\ref{lem:cap} with caps $\delta_\star\nu_i$ and $\delta_\star\nu_i'$
gives the second inequality in~\eqref{eq:source-lipschitz}. The first holds
because $\mathcal S(\mu;\nu)-\mathcal S(\mu;\nu')=\sum_i(\mathcal H_i^{\nu'}-\mathcal H_i^\nu)$.
\end{proof}

\subsection{The stages and their add-one envelopes}

Fix $\tau=1/2$ and positive parameters $\ell_0,\ell_1$, chosen
in~\eqref{eq:params}. The stage radii, their volumes and the stage levels are
\begin{equation}\label{eq:stages}
 r_k=Re^{a_k},\quad a_k=\ell_0+(k-1)\ell_1,\qquad
 v_k=|B_{r_k}|=Le^{a_kd},\qquad
 \delta_k=\delta2^{-k-3},\qquad k\ge1 .
\end{equation}
Note that $\sum_{k\ge1}\delta_k=\delta/8$. Starting from $\zeta_0$ and
$\mu_0=u_0\,dx$ of~\eqref{eq:clipping}, stage $k$ applies the target rescue to
$\zeta_{k-1}$ and the source rescue to $\mu_{k-1}$, both at radius $r_k$ and
level $\delta_k$, with the fixed capacities $\nu$:
\[
 \mathcal F_k=\mathcal F_{r_k,\delta_k}(\zeta_{k-1}),\qquad
 \zeta_k=\mathcal R_{r_k,\delta_k}\zeta_{k-1},\qquad
 \mathcal H_{i,k}=\mathcal H_i,\qquad
 \mu_k=u_k\,dx=\mathcal S_{r_k,\delta_k}(\mu_{k-1};\nu),
\]
where $\mathcal H_i$ is defined by~\eqref{eq:source-rescue} with
$(u,\nu,r,\delta_\star)=(u_{k-1},\nu,r_k,\delta_k)$. We write $\zeta_k=\sum_i\zeta_{k,i}\delta_{Y_i}$,
$Q_k^\zeta=K_{r_k}*\zeta_{k-1}$ and $Q_k^\mu=K_{r_k}*\mu_{k-1}$ for the stage-$k$
ball loads, $t_k=K_{r_k}*\nu$, and $P_{i,k}$, $\pi_{i,k}$ and
$w_{i,k}=\min\{1,\delta_k\nu_i/\pi_{i,k}(\Omega_T)\}$ for the functions
$P_i^\nu$, the provisional measures and the cap multipliers of stage $k$, so
that $\mathcal H_{i,k}=w_{i,k}\pi_{i,k}$. In particular $w_{i,k}=1$ if $\pi_{i,k}(\Omega_T)=0$, even if $\nu_i=0$.
The cumulative served target density and the cumulative source rescue of the
label $i$ are
\[
 f_k=\sum_{j\le k}\min\bigl(Q_j^\zeta,\delta_j\bigr)\le\frac\delta8,\qquad
 \mathcal H_i^{[k]}=\sum_{j\le k}\mathcal H_{i,j},\qquad
 \mathcal H_i^{[k]}(\Omega_T)\le\frac\delta8\,\nu_i .
\]
Stage $k$ is called admissible if $4\Lambda r_k<T$, with $\Lambda$ defined in
\eqref{eq:locality-constant}; then all balls used up to stage $k$, including
those of Lemma~\ref{lem:locality}, have nonwrapping radii.

\begin{lemma}\label{lem:stage-envelopes}
For every admissible $k\ge0$, on the distinct-site configuration class of Section~\ref{sec:conventions} and for intensity-a.e. insertion $(z,e)$,
\begin{equation}\label{eq:add-one-stages}
 \|D_{z,e}\zeta_k\|_{TV}\le B+e,\qquad
 \|D_{z,e}\mu_k\|_{TV}\le(1+9k)B,\qquad
 0\le\zeta_k\le\zeta_0,\qquad
 0\le\mu_k\le\mu_0\le dx .
\end{equation}
\end{lemma}

\begin{proof}
The order relations follow from $\mathcal R\zeta\le\zeta$ and
$\mathcal S(\mu;\nu)\le\mu$; in particular $u_k\le1$ at every stage. For
$k=0$ the envelopes are~\eqref{eq:add-one-initial}. The maps $\mathcal R$ and
$\mathcal S$ are applied in the same way to the configuration with and without
the inserted site. By Lemma~\ref{lem:target-rescue},
$\|D_{z,e}\zeta_k\|_{TV}\le\|D_{z,e}\zeta_{k-1}\|_{TV}$. Writing $\mu^+,\nu^+$ for
the measures after insertion, Lemma~\ref{lem:source-rescue} gives
\[
\begin{aligned}
 \|D_{z,e}\mu_k\|_{TV}
 &\le\|\mathcal S(\mu_{k-1}^+;\nu^+)-\mathcal S(\mu_{k-1}^+;\nu)\|_{TV}
 +\|\mathcal S(\mu_{k-1}^+;\nu)-\mathcal S(\mu_{k-1};\nu)\|_{TV}\\
 &\le9\|D_{z,e}\nu\|_{TV}+\|D_{z,e}\mu_{k-1}\|_{TV},
\end{aligned}
\]
and $\|D_{z,e}\nu\|_{TV}\le B$. Induction on $k$ concludes.
\end{proof}

The source envelope grows linearly in $k$. Consequently the late stages of
Section~\ref{sec:induction} use the insertion shift $(1+9(k-1))B/v_k$ of the
ball load $Q_k^\mu$, whereas the preparatory stages compare $\mu_{k-1}$ with the
initial field $\mu_0$ and use the shift $B/v_k$.

\subsection{Finite propagation}

The density that the flux argument of Section~\ref{sec:lift} transports is
built from the following auxiliary objects. For labels with $\nu_i>0$ let
\[
 \mathcal D_{i,k}=(1-f_k)\bigl(\mu^{\rm c}_i+\mathcal H_i^{[k]}\bigr),\qquad
 d_{i,k}=\mathcal D_{i,k}(\Omega_T),\qquad
 \beta_{i,k}=\frac{\nu_i}{d_{i,k}},
\]
and define the auxiliary source density
\begin{equation}\label{eq:rho-k}
 \rho_k=1+\sum_{i:\,\nu_i>0}(\beta_{i,k}-1)\frac{d\mathcal D_{i,k}}{dx} .
\end{equation}
Since $f_k\le\delta/8<1$ and $\mu^{\rm c}_i(\Omega_T)=\nu_i>0$, the
normalizers $d_{i,k}$ are positive. At $k=0$ we have $f_0=0$ and
$\mathcal H_i^{[0]}=0$, hence $d_{i,0}=\nu_i$, $\beta_{i,0}=1$ and
$\rho_0\equiv1$.

An observable attached to a site $Y_i$ is rooted-local within $r$ if it
depends only on the marked configuration in $B_r(Y_i)$. A field $\Phi(x)$ is
point-local within $r$ if $\Phi(x)$ depends only on the marked configuration
in $B_r(x)$. These are deterministic statements about all
configurations, including those with an inserted site. Let
$\bar r_k=\sum_{j\le k}r_j$, with $\bar r_0=0$.

\begin{lemma}[Rooted and spatial locality]\label{lem:locality}
Let $k\ge0$ and assume that the stages $1,\dots,k$ are admissible. Then:
\begin{enumerate}[label=\rm(\roman*)]
\item the residual target coefficient $\zeta_{k,i}$ of each label is
rooted-local within $2R+2\bar r_k$, and $f_k$ is point-local within
$2R+2\bar r_k$;
\item $u_k$ is point-local within $3R+3\bar r_k$;
\item $d_{i,k}$ and $\beta_{i,k}$ are rooted-local within $3R+3\bar r_k$;
\item $\rho_k$ is point-local within $\ell_k=3R+4\bar r_k$.
\end{enumerate}
For $k\ge1$, the ball loads $Q_k^\zeta(x)$ and $Q_k^\mu(x)$ depend only on the
marked configuration in $B_{\Lambda r_k}(x)$, where
\begin{equation}\label{eq:locality-constant}
 \Lambda=4+\frac3{e^{\ell_1}-1},
\end{equation}
and $\ell_k\le2\Lambda r_k$.
\end{lemma}

\begin{proof}
At $k=0$, the quantities $m_i,w_i,\nu_i$ and $\zeta_{0,i}=(E_i-m_i)_+$ are
rooted-local within $2R$ by Section~\ref{sec:cells}, and
$u_0(x)=1-\sum_iw_i\one_{C_i}(x)$ involves only roots within $R$ of $x$, so it
is point-local within $3R$. Assume (i) and (ii) at stage $k-1$.

Target rescue. A site contributing to $Q_k^\zeta(x)$ lies within $r_k$ of
$x$ and brings its rooted radius, so $Q_k^\zeta$ is point-local within
$2R+2\bar r_{k-1}+r_k$. The new coefficient
$\zeta_{k,i}=\zeta_{k-1,i}\int_{B_{r_k}(Y_i)}K_{r_k}(x-Y_i)(1-\delta_k/Q_k^\zeta(x))_+dx$
integrates over $B_{r_k}(Y_i)$, which adds a further $r_k$; it is therefore
rooted-local within $2R+2\bar r_k$. The increment $\min(Q_k^\zeta,\delta_k)$ of
$f_k$ is point-local within $2R+2\bar r_{k-1}+r_k$, which proves (i).

Source rescue. The field $t_k$ is point-local within $2R+r_k$. The
provisional mass
\[
 \pi_{i,k}(\Omega_T)=\int_{B_{r_k}(Y_i)}u_{k-1}(x)\,
 \frac{\nu_iK_{r_k}(x-Y_i)}{\max(t_k(x),\tau)}\,dx
\]
and the cap multiplier of the label $i$ are rooted-local within
$\max\{3R+3\bar r_{k-1}+r_k,\,2R+2r_k\}$. The new density
$u_k(x)=u_{k-1}(x)\bigl(1-\sum_iw_{i,k}P_{i,k}(x)\bigr)$ involves the roots
within $r_k$ of $x$, which adds a last $r_k$:
$u_k$ is point-local within $\max\{3R+3\bar r_{k-1}+2r_k,\,2R+3r_k\}\le3R+3\bar r_k$.
The density of $\mathcal H_{i,j}$ at $x$ is
$u_{j-1}(x)P_{i,j}(x)w_{i,j}$, and these components keep the radii just
established. This proves (ii).

Normalizers. The measures $\mu^{\rm c}_i$ and $\mathcal H_i^{[k]}$ are
supported in $B_{r_k}(Y_i)$, since $R\le r_j\le r_k$ for $j\le k$. Hence
$d_{i,k}$ involves $f_k$ on $B_{r_k}(Y_i)$, which is rooted-local within
$2R+2\bar r_k+r_k\le3R+3\bar r_k$, and the components of $\mathcal H_i^{[k]}$,
which are rooted-local within $3R+3\bar r_k$. The same holds for
$\beta_{i,k}$, proving (iii). In~\eqref{eq:rho-k}, only roots within $r_k$ of
$x$ contribute, each with rooted radius $3R+3\bar r_k$, and
$d\mathcal D_{i,k}/dx(x)$ has the same locality. Thus $\rho_k$ is point-local
within $3R+3\bar r_k+r_k\le3R+4\bar r_k$, which is (iv).

Finally let $k\ge1$. Since $r_j=r_ke^{-(k-j)\ell_1}$, we have
$\bar r_{k-1}\le r_k/(e^{\ell_1}-1)$, and $R\le r_k$. The load $Q_k^\mu(x)$ is
point-local within $3R+3\bar r_{k-1}+r_k\le(4+3/(e^{\ell_1}-1))r_k=\Lambda r_k$,
and $Q_k^\zeta(x)$ within the smaller radius $2R+2\bar r_{k-1}+r_k$. Moreover
$\ell_k=3R+4\bar r_{k-1}+4r_k\le(7+4/(e^{\ell_1}-1))r_k\le2\Lambda r_k$.
\end{proof}

The finite-range flux estimate of Section~\ref{sec:lift} is applied to the
auxiliary densities $\rho_k$; the density obtained after the completion of
Section~\ref{sec:terminal} is generally nonlocal.

\section{Stage induction and choice of parameters}\label{sec:induction}

We now show that the mean residual mass after stage $k$,
\[
 M_k=m_F(k)+m_H(k),\qquad
 m_F(k)=\frac1V\E\zeta_k(\Omega_T),\qquad
 m_H(k)=\frac1V\E\mu_k(\Omega_T),
\]
decays fast enough in $k$ and $d$ for the total cost of all stages to be
exponentially small in $d$ (Proposition~\ref{prop:rescue-cost}). For $k=0$
this is the quantity $M_0$ of~\eqref{eq:initial-exceptional}. The induction has two
phases. During a fixed number $k_*$ of preparatory stages the residuals are
dominated by the initial fields, whose moments are controlled by
Proposition~\ref{prop:initial-moments}. At later stages we use moment bounds for
the current residual fields; these pay the locality loss $\Lambda^{sd}$ once,
in the current stage. The parameters are fixed at the end of the section.

\subsection{Moments of the stage loads}

We first prove the moment bounds for the current residual fields. They rely
on the envelopes~\eqref{eq:add-one-stages} and the finite propagation of
Lemma~\ref{lem:locality}.

\begin{lemma}\label{lem:late-moments}
Let $s\in\{1,2,4,\dots\}$ and let $k\ge1$ be an admissible stage with
$v_k\ge1$. Let $Q_k$ denote either $Q_k^\zeta(x)$ or $Q_k^\mu(x)$ at a fixed
point $x$. Then
\begin{equation}\label{eq:late-moment}
 \E|Q_k-\E Q_k|^{2s}\le C_s(k+1)^{2s}B^{2s}\frac{\Lambda^{sd}}{v_k^s}.
\end{equation}
Let $\Xi$ be a functional of the marked configuration with
$|\Xi|\le C(V+N+\sum_iE_i)$ and $|D_{z,e}\Xi|\le C(1+k)B+e$ for all $(z,e)$,
for instance the total mass of $\nu$, of $\mu_j$ or of $\zeta_j$ with
$j\le k$. Then, for $V\ge1$,
\begin{equation}\label{eq:global-moment}
 \E|\Xi-\E\Xi|^{2s}\le C_s(1+k)^{2s}B^{2s}\bigl(V^s+V\bigr).
\end{equation}
The constants $C_s$ depend only on $s$ and on the constant $C$ in the
hypotheses.
\end{lemma}

\begin{proof}
By~\eqref{eq:add-one-stages}, $\|D_{z,e}\mu_{k-1}\|_{TV}\le(1+9(k-1))B\le(1+9k)B$ and
$\|D_{z,e}\zeta_{k-1}\|_{TV}\le B+e$, and $\|K_{r_k}\|_\infty=v_k^{-1}$. By
Lemma~\ref{lem:locality}, an insertion outside $B_{\Lambda r_k}(x)$ does not
change $Q_k$. Hence
\[
 |D_{z,e}Q_k|\le\bigl[(1+9k)B+e\bigr]v_k^{-1}\one_{B_{\Lambda r_k}(x)}(z).
\]
The influence region has volume $\Lambda^dv_k$, so, deterministically,
\[
 S_2(Q_k)\le C(k+1)^2B^2\Lambda^d/v_k,\qquad
 \mathcal T_{2m}(Q_k)\le C_m(k+1)^{2m}B^{2m}\Lambda^dv_k^{1-2m}.
\]
We apply Lemma~\ref{lem:dyadic-poincare} along the orders $2,4,\dots,2s$; the
functional satisfies $|Q_k|\le(V+\sum_iE_i)/v_k$. At order $2$ the bound is
$C(k+1)^2B^2\Lambda^dv_k^{-1}$. If~\eqref{eq:late-moment} holds at order $2m$,
the three terms of~\eqref{eq:dyadic-poincare} at order $4m$ are at most
$C_m(k+1)^{4m}B^{4m}\Lambda^{2md}v_k^{-2m}$: for the jump term this uses
$\Lambda^dv_k^{1-4m}\le\Lambda^{2md}v_k^{-2m}$, valid since $\Lambda,v_k\ge1$.
This proves~\eqref{eq:late-moment}.

For $\Xi$ the influence region is all of $\Omega_T$, so
$S_2(\Xi)\le CV(1+k)^2B^2$ and $\mathcal T_{2m}(\Xi)\le C_mV(1+k)^{2m}B^{2m}$.
The same recursion gives~\eqref{eq:global-moment}. At order $2$ it gives
$\E|\Xi-\E\Xi|^2\le CV(1+k)^2B^2$. If $\E|\Xi-\E\Xi|^{2m}\le C_m(1+k)^{2m}B^{2m}(V^m+V)$, then at order $4m$
the three terms of~\eqref{eq:dyadic-poincare} are at most
$C_m(1+k)^{4m}B^{4m}(V^m+V)^2\le4C_m(1+k)^{4m}B^{4m}V^{2m}$,
$C_m(1+k)^{4m}B^{4m}V^{2m}$ and $C_m(1+k)^{4m}B^{4m}V$, using
$(V^m+V)^2\le4V^{2m}$ for $m\ge1$ and $V\ge1$. This gives the bound at order $4m$ with $V^{2m}+V$.
\end{proof}

The locality loss $\Lambda^{sd}$ in~\eqref{eq:late-moment} comes from the
volume $\Lambda^dv_k$ of the influence region of the current stage only. The
term $V$ in~\eqref{eq:global-moment} is dominated by $V^s$ for $s\ge1$; it records the contribution of the Poisson
jumps.

\subsection{Overloads and the Palm estimate}

The residual masses are controlled through positive overloads. If a random
variable $Q$ has mean $m$, then for every $s\ge1$
\begin{equation}\label{eq:overload}
 \E(Q-t)_+\le\frac{\E|Q-m|^{2s}}{(t-m)^{2s-1}}\quad(t>m),\qquad
 \PP(Q\le t)\le\frac{\E|Q-m|^{2s}}{(m-t)^{2s}}\quad(t<m).
\end{equation}
The first inequality holds because $0<Q-t\le|Q-m|\le|Q-m|^{2s}/(t-m)^{2s-1}$
on $\{Q>t\}$; the second is Markov's inequality.

By~\eqref{eq:target-residual} and stationarity,
$m_F(k)=\E\bigl(Q_k^\zeta(0)-\delta_k\bigr)_+$. For the source rescue we use
\eqref{eq:source-residual}. Its first term is the normalization defect
$\PP(K_{r_k}*\nu(0)<\tau)$ per unit volume. The mean of $K_{r_k}*\nu(0)$ is
$\E\nu(\Omega_T)/V$, which tends to $1$ exponentially fast
by~\eqref{eq:initial-exceptional}, so the defect has a fixed positive mean gap.
For the cap rejection, $K_{r_k}$ is symmetric and $\max(t_k,\tau)\ge\tau$, so
$\pi_{i,k}(\Omega_T)\le\tau^{-1}\nu_iQ_k^\mu(Y_i)$. Hence, configurationwise,
\begin{equation}\label{eq:cap-rejection}
 \sum_i\bigl(\pi_{i,k}(\Omega_T)-\delta_k\nu_i\bigr)_+
 \le\tau^{-1}\sum_i\nu_i\bigl(Q_k^\mu(Y_i)-\tau\delta_k\bigr)_+ .
\end{equation}

\begin{lemma}[Planted-source overload bound]\label{lem:palm-overload}
Let $k\ge1$ be admissible, and let $\mu'$ be a source field, defined for
every configuration, such that $\mu_{k-1}\le\mu'$ in every configuration and
$\|D_{z,e}\mu'\|_{TV}\le\Delta$ for all $(z,e)$. Let $Q=K_{r_k}*\mu'$ and
assume
\[
 \E Q(0)\le\tau\delta_k/4,\qquad \Delta/v_k\le\tau\delta_k/4 .
\]
Then
\begin{equation}\label{eq:palm-overload}
 \frac1V\E\sum_i\bigl(\pi_{i,k}(\Omega_T)-\delta_k\nu_i\bigr)_+
 \le\frac1\tau\,\E\Bigl(Q(0)+\frac\Delta{v_k}-\tau\delta_k\Bigr)_+
 \le C_s\,\delta_k^{1-2s}\,\E|Q(0)-\E Q(0)|^{2s}
\end{equation}
for every $s\ge1$, with $C_s=\tau^{-1}(2/\tau)^{2s-1}$.
\end{lemma}

We apply the lemma in two ways. In the preparatory stages $\mu'=\mu_0$ and
$\Delta=B$, which is admissible by~\eqref{eq:add-one-stages} and
\eqref{eq:add-one-initial}. In the late stages $\mu'=\mu_{k-1}$ and
$\Delta=\Delta_k$, where
\begin{equation}\label{eq:late-shift}
 \Delta_k=(1+9(k-1))B .
\end{equation}

\begin{proof}
By~\eqref{eq:cap-rejection} and $\mu_{k-1}\le\mu'$, the sum on the left is
bounded, before expectation, by $\tau^{-1}\sum_i\nu_i(K_{r_k}*\mu'(Y_i)-\tau\delta_k)_+$.
The Mecke formula evaluates this sum in the configuration
$\eta+\delta_{(y,e)}$ with a planted site:
\[
 \frac1V\E\sum_i\nu_i\bigl(K_{r_k}*\mu'(Y_i)-\tau\delta_k\bigr)_+
 =\frac1V\int_{\Omega_T}dy\int_0^\infty e^{-e}de\,
 \E\Bigl[\nu^{\eta+\delta_{(y,e)}}_{y}\,
 \bigl(K_{r_k}*\mu'^{\,\eta+\delta_{(y,e)}}(y)-\tau\delta_k\bigr)_+\Bigr].
\]
Here $\nu_y^{\eta+\delta_{(y,e)}}$ is the core capacity of the planted site;
by~\eqref{eq:clipping} it equals $\min\{e,m\}\le e$, where $m$ is the volume of the planted cell. The planted field differs from the unplanted
one by at most $\Delta$ in total variation, so its ball load at $y$ is at most
$K_{r_k}*\mu'^{\,\eta}(y)+\Delta/v_k$. The resulting expression no longer
depends on the fresh mark, and $\int_0^\infty e\,e^{-e}de=1$. Stationarity in
$y$ gives the first inequality in~\eqref{eq:palm-overload}. By the two
assumptions, $\tau\delta_k-\Delta/v_k-\E Q(0)\ge\tau\delta_k/2$, and the first
inequality of~\eqref{eq:overload} gives the second, with
$C_s=\tau^{-1}(2/\tau)^{2s-1}$.
\end{proof}

\subsection{The two-phase induction}

A late-type estimate already at stage $1$ would require the mean condition
$\ell_0>\log\Lambda\ge\log4$ (see~\eqref{eq:stage-conditions}), whereas the cost of
the first stage requires $\alpha \ell_0<c_\chi/2\approx0.13$ (see
\eqref{eq:margins}). These are incompatible once $\alpha\ge c_\chi/(2\log4)$.
This is why the first $k_*$ stages are treated by domination by the initial
fields, which costs no locality factor.

The induction uses the following hypotheses at stage $k$:
\begin{equation}\label{eq:stage-hyp}
\begin{gathered}
 m_F(0)\le\delta_k/2,\quad m_H(0)\le\tau\delta_k/4,\quad B/v_k\le\tau\delta_k/4
 \qquad(1\le k\le k_*),\\
 m_F(k-1)\le\delta_k/2,\quad m_H(k-1)\le\tau\delta_k/4,\quad \Delta_k/v_k\le\tau\delta_k/4
 \qquad(k>k_*),
\end{gathered}
\end{equation}
together with $\E\nu(\Omega_T)/V\ge3/4$. They follow from the exponent
conditions
\begin{equation}\label{eq:stage-conditions}
 \frac{c_\chi}2-2b>0,\qquad \ell_0-2b>0,\qquad s\ell_0-4sb>0,\qquad
 s(\ell_0+k_*\ell_1)-s\log\Lambda-4sb>0,
\end{equation}
and the dimension conditions~\eqref{eq:dim-conditions} below.

\begin{proposition}[Two-phase residual estimate]\label{prop:two-phase}
Fix $\alpha>0$, $s\in\{1,2,4,\dots\}$ with $s>\alpha$, parameters
$b,\ell_0,\ell_1>0$ and an integer $k_*\ge1$ satisfying~\eqref{eq:stage-conditions},
and let $\Theta_\alpha$ be chosen as in Section~\ref{sec:cells}. There is $d_0$
such that for every $d\ge d_0$ satisfying~\eqref{eq:dim-conditions}, every
torus with $3R$ nonwrapping and every admissible stage $k\ge1$, the hypotheses~\eqref{eq:stage-hyp}
hold and
\begin{equation}\label{eq:Mk-bound}
 M_k\le P_\alpha(d)\,(k+1)^{2s}\,2^{(2s-1)k}
 \exp\Bigl\{-d\bigl[s a_k-(4s-2)b-s\log\Lambda\,\one_{\{k>k_*\}}\bigr]\Bigr\}.
\end{equation}
\end{proposition}

\begin{proof}
We first derive a bound on $M_k$ from the hypotheses at stage $k$, separately
in the two phases, and then show that the hypotheses propagate.

Preparatory stages, $1\le k\le k_*$. By~\eqref{eq:add-one-stages},
$\zeta_{k-1}\le\zeta_0$, so the positive overload is ordered:
\[
 m_F(k)=\E\bigl(K_{r_k}*\zeta_{k-1}(0)-\delta_k\bigr)_+
 \le\E\bigl(K_{r_k}*\zeta_0(0)-\delta_k\bigr)_+ .
\]
The mean of $K_{r_k}*\zeta_0(0)$ is $m_F(0)\le\delta_k/2$, so
\eqref{eq:overload} and Proposition~\ref{prop:initial-moments} with
$A=B_{r_k}$ bound this by $C_s(1+L)^sB^{2s}\delta_k^{1-2s}v_k^{-s}$. The
normalization defect satisfies, by~\eqref{eq:overload} with the mean gap
$1/4$ and Proposition~\ref{prop:initial-moments},
\begin{equation}\label{eq:normalization-defect}
 \PP\bigl(K_{r_k}*\nu(0)<\tau\bigr)\le C_s(1+L)^sB^{2s}v_k^{-s}.
\end{equation}
The cap rejection is bounded by Lemma~\ref{lem:palm-overload} with $\mu'=\mu_0$,
$\Delta=B$, and Proposition~\ref{prop:initial-moments}. By~\eqref{eq:source-residual}
and $\delta_k\le1$,
\begin{equation}\label{eq:prefix-bound}
 M_k\le C_s\frac{(1+L)^sB^{2s}}{\delta_k^{2s-1}v_k^s},\qquad1\le k\le k_* .
\end{equation}
Only positive overloads are compared here: the domination $\zeta_{k-1}\le\zeta_0$,
$\mu_{k-1}\le\mu_0$ transfers the moment bounds of the initial fields to the
overloads of the current residuals.

Late stages, $k>k_*$. The normalization defect is still bounded
by~\eqref{eq:normalization-defect}, and $(1+L)^s\le\Lambda^{sd}$ for large
$d$. The target overload follows from~\eqref{eq:target-residual},
\eqref{eq:overload} with $m_F(k-1)\le\delta_k/2$, and~\eqref{eq:late-moment}
for the current residual. The cap rejection follows from
Lemma~\ref{lem:palm-overload} with $\mu'=\mu_{k-1}$, the shift
\eqref{eq:late-shift}, and~\eqref{eq:late-moment}. Hence
\begin{equation}\label{eq:late-bound}
 M_k\le C_s\frac{(k+1)^{2s}B^{2s}\Lambda^{sd}}{\delta_k^{2s-1}v_k^s},\qquad k>k_* .
\end{equation}
Since $B=3L$, $\delta_k^{1-2s}=2^{(k+3)(2s-1)}e^{2(2s-1)bd}$ and
$v_k^{-s}=L^{-s}e^{-sa_kd}$, the bounds~\eqref{eq:prefix-bound} and
\eqref{eq:late-bound} give~\eqref{eq:Mk-bound}, after absorbing the powers of
$L$ into $P_\alpha(d)$. The exponent $(4s-2)b$ comes from $\delta_k^{1-2s}$; the envelope $B^{2s}$
is polynomial in $d$. Each late estimate contains
the factor $\Lambda^{sd}$ exactly once, through~\eqref{eq:late-moment} at the
current stage.

Propagation of the hypotheses. By~\eqref{eq:initial-exceptional},
\[
 \frac{M_0}{\delta_{k_*}}\le C_{k_*}P_\alpha(d)e^{-(c_\chi/2-2b)d}\longrightarrow0,
\]
so the mean hypotheses of the preparatory stages hold for large $d$, as does
$\E\nu(\Omega_T)/V=1-m_H(0)\ge3/4$. The insertion shifts satisfy
\begin{equation}\label{eq:shift-ratio}
 \frac{B}{v_k\delta_k}\le\frac{\Delta_k}{v_k\delta_k}
 \le P_\alpha(d)(k+1)2^k\exp\bigl[-(a_k-2b)d\bigr]
 \le P_\alpha(d)e^{-(\ell_0-2b)d}\,2(k+1)\bigl(2e^{-\ell_1d}\bigr)^{k-1}.
\end{equation}
By~\eqref{eq:dim-conditions}, $2e^{-\ell_1d}<1/2$, so the right side is bounded
uniformly in $k$ by $C\,P_\alpha(d)e^{-(\ell_0-2b)d}$, which tends to $0$. For the
late mean hypotheses it suffices that $M_{k-1}/\delta_k\le\tau/4$ for $k>k_*$.
Dividing~\eqref{eq:Mk-bound} by $\delta_{k+1}$ gives
\begin{equation}\label{eq:mean-ratio}
 \frac{M_k}{\delta_{k+1}}\le P_\alpha(d)(k+1)^{2s}2^{2sk}
 \exp\Bigl\{-d\bigl[sa_k-4sb-s\log\Lambda\,\one_{\{k>k_*\}}\bigr]\Bigr\}.
\end{equation}
For $k\le k_*$ the exponent is at least $s\ell_0-4sb$. At $k=k_*+1$ it equals
$s(\ell_0+k_*\ell_1)-4sb-s\log\Lambda$, and each further stage increases it by
$s\ell_1$. Since $2^{2s}e^{-s\ell_1d}<1/2$ by~\eqref{eq:dim-conditions},
\[
 \sup_{k>k_*}(k+1)^{2s}2^{2sk}e^{-s\ell_1(k-k_*-1)d}
 \le2^{2s(k_*+1)}\sup_{k>k_*}(k+1)^{2s}2^{-(k-k_*-1)}\le C_{s,k_*}.
\]
By~\eqref{eq:stage-conditions}, the ratio~\eqref{eq:mean-ratio} therefore
tends to $0$ as $d\to\infty$, uniformly in $k$ and $V$. Hence, for $d$ large,
the hypotheses~\eqref{eq:stage-hyp} hold at every admissible stage, by
induction on $k$. Only the sum $M_k$ enters these hypotheses.
\end{proof}

\subsection{Choice of parameters}
The higher moments are needed because a normalized $2s$-moment at volume $v$ gives an overload bound proportional to $v^{-s}$, whereas a repair at that volume costs $v^\alpha$. Taking $s>\alpha$ creates summability. The early stages avoid the locality penalty by domination by the initial fields; the later stages absorb it using the larger radius already reached. Table~\ref{tab:parameters} records the choices and their roles.
\begin{table}[htbp]\centering\small\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}p{.28\linewidth}p{.31\linewidth}p{.32\linewidth}@{}}\toprule
 & Preparatory stages & Late stages\\\midrule
Overload control & Initial-field domination & Current-field moments\\
Moment penalty & Polynomial in $d$ & Polynomial times $\Lambda^{sd}$\\
Residual exponent & $sa_k-(4s-2)b$ & $sa_k-(4s-2)b-g$\\
Next cost exponent & $(s-\alpha)a_k-\alpha\ell_1-(4s-2)b$ & Same minus $g$\\
First affected stage & $1$ & Residual $k_*+1$; cost $k_*+2$\\\bottomrule
\end{tabular}
\caption{Two-phase induction ledger, with $g=s\log\Lambda$. The exponents describe the exponential parts of the residual and next-stage cost bounds; polynomial and stage factors remain in the proofs.}\label{tab:two-phase}
\end{table}

\begin{table}[htbp]\centering\small
\begin{tabular}{@{}p{.19\linewidth}p{.38\linewidth}p{.33\linewidth}@{}}\toprule
Parameter & Choice or condition & Purpose \\\midrule
$s$ & dyadic, $s>\alpha$, $s\ge2$ & Summable $2s$-moment bounds \\
$\ell_0,\ell_1$ & positive; $\alpha \ell_0\le c_\chi/4$, $\alpha \ell_1\le(s-\alpha)\ell_0/4$ & Initial radius and growth \\
$b$ & $(s-\alpha)\ell_0/(200s)$ & Density budgets and flux error \\
$k_*$ & both inequalities in~\eqref{eq:kprep} & Absorb the one-time locality penalty \\
$\gamma$ & $(1+\alpha/s)/2$ & Terminal exponent exceeds $\alpha$ \\\bottomrule
\end{tabular}
\caption{Parameter ledger for fixed $\alpha$. The precise formulas are in~\eqref{eq:params}; the cost and stage-mean margins are in~\eqref{eq:margins} and~\eqref{eq:stage-conditions}.}\label{tab:parameters}
\end{table}

We now fix the parameters for every $\alpha>0$ by one formula, and
verify~\eqref{eq:stage-conditions} together with the cost margins. Let
$\bar\alpha=\max\{1,\alpha\}$ and let $s\in\{2,4,8,\dots\}$ be the smallest dyadic
integer with $s>\alpha$, so that the moment order is $2s\ge4$. Put
\begin{equation}\label{eq:params}
 \ell_0=\frac{c_\chi}{4\bar\alpha},\qquad
 \ell_1=\frac{(s-\alpha)\ell_0}{4\bar\alpha},\qquad
 b=\frac{(s-\alpha)\ell_0}{200s},\qquad
 g=s\log\Lambda,
\end{equation}
with $\Lambda=4+3/(e^{\ell_1}-1)$ as in~\eqref{eq:locality-constant}. Since
$0<s-\alpha<s$, we have $b<\ell_0/200\le c_\chi/800$, $\alpha \ell_0\le c_\chi/4$,
$\alpha \ell_1\le(s-\alpha)\ell_0/4$ (because $\alpha/\bar\alpha\le1$) and
$4sb=0.02(s-\alpha)\ell_0$. Hence the first-stage margin $\kappa_1$, the basic
late margin $\kappa_2$ and the conditions~\eqref{eq:stage-conditions} not
involving $k_*$ satisfy
\begin{equation}\label{eq:margins}
\begin{aligned}
 \kappa_1&=\frac{c_\chi}2-\alpha \ell_0\ge\frac{c_\chi}4>0,\\
 \kappa_2&=(s-\alpha)\ell_0-\alpha \ell_1-(4s-2)b
 \ge(s-\alpha)\ell_0\Bigl(1-\frac14-\frac2{100}\Bigr)=0.73(s-\alpha)\ell_0>0,\\
 \ell_0-2b&>0.99\,\ell_0,\qquad
 s\ell_0-4sb=\bigl(s-0.02(s-\alpha)\bigr)\ell_0>0,\qquad
 \frac{c_\chi}2-2b\ge0.495\,c_\chi .
\end{aligned}
\end{equation}
Next choose a fixed integer $k_*$ such that
\begin{equation}\label{eq:kprep}
 (s-\alpha)k_*\ell_1>g+1,\qquad s(\ell_0+k_*\ell_1)>g+4sb+1 .
\end{equation}
It exists because $(s-\alpha)\ell_1>0$ and $s\ell_1>0$, and it is independent of $d$
and $V$. The second condition is the last one in~\eqref{eq:stage-conditions}.
The integer $k_*$ may be very large when $s-\alpha$ is small, and the dimension
threshold below depends on it; the argument therefore gives existence of the
limits with an exponential asymptotic error at fixed $\alpha$; the constants and starting dimension may be very large. After $k_*$ we take $d$ so large that
\begin{equation}\label{eq:dim-conditions}
 2e^{-\ell_1d}<\frac12,\qquad
 2^{2s}e^{-s\ell_1d}<\frac12,\qquad
 2^{4s}e^{-(s-\alpha)\ell_1d}<\frac12,\qquad
 p=\alpha d\ge2 .
\end{equation}

\begin{proposition}[Cost of the local completion]\label{prop:rescue-cost}
Let the parameters be chosen by~\eqref{eq:params}, \eqref{eq:kprep}
and~\eqref{eq:dim-conditions}, and let $\kappa_\alpha=\min\{\kappa_1,\kappa_2\}>0$.
For every sufficiently large $d$ and every admissible final stage $k'$,
\begin{equation}\label{eq:rescue-cost}
 \frac1V\E\operatorname{Cost}\Bigl(\sum_{k\le k'}\mathcal F_k
 +\sum_{k\le k'}\sum_i\mathcal H_{i,k}\Bigr)
 \le P_\alpha(d)e^{-\kappa_\alpha d},
\end{equation}
where $\mathcal H_{i,k}$ is transported to the site $Y_i$.
\end{proposition}

\begin{proof}
Each rescue plan moves mass directly from a source point to its target atom,
so the left side of~\eqref{eq:rescue-cost} is the sum of the stage costs. A
stage-$k$ rescue moves mass over distances less than $r_k$, at power cost at
most $\omega_d^\alpha r_k^p=v_k^\alpha=\lambda e^{\alpha a_kd}$. It moves at
most the residual mass left after stage $k-1$, so its expected cost per unit
volume is at most $\lambda e^{\alpha a_kd}M_{k-1}$. For $k=1$,
\eqref{eq:initial-exceptional} bounds this by $\lambda P_\alpha(d)e^{-\kappa_1d}$.
For $k\ge2$, inserting~\eqref{eq:Mk-bound} at $k-1$ and using
$sa_{k-1}-\alpha a_k=(s-\alpha)\ell_0+(s-\alpha)(k-2)\ell_1-\alpha \ell_1$ gives
\begin{equation}\label{eq:stage-cost}
 \text{stage-$k$ cost}\le P_\alpha(d)\,\lambda\,k^{2s}2^{(2s-1)(k-1)}
 \exp\Bigl\{-d\bigl[\kappa_2+(s-\alpha)(k-2)\ell_1-g\,\one_{\{k\ge k_*+2\}}\bigr]\Bigr\}.
\end{equation}
Stage $k_*+1$ is the first stage whose mean bound~\eqref{eq:Mk-bound} contains
$\Lambda^{sd}$, and stage $k_*+2$ is the first whose cost uses such a bound.
At $k=k_*+2$ the exponent in~\eqref{eq:stage-cost} equals
$\kappa_2+(s-\alpha)k_*\ell_1-g>\kappa_2+1$ by~\eqref{eq:kprep}. Apart from this
one switch, consecutive bounds in~\eqref{eq:stage-cost} differ by a factor at
most $2^{2s}\cdot2^{2s-1}e^{-(s-\alpha)\ell_1d}<1/2$ by~\eqref{eq:dim-conditions},
where $2^{2s}$ bounds $((k+1)/k)^{2s}$. Summing the two geometric series (stages
$2,\dots,k_*+1$ and stages $k\ge k_*+2$) bounds the total by
$\lambda P_\alpha(d)(e^{-\kappa_1d}+e^{-\kappa_2d}+e^{-(\kappa_2+1)d})$, and
$\lambda=L^\alpha$ is polynomial in $d$.
\end{proof}

\section{Finite-volume completion}\label{sec:terminal}

Proposition~\ref{prop:two-phase} bounds the mean residual mass $M_k$ at
every locally admissible stage, but the local rescues never exhaust the
exceptional mass. We stop them at a stage $k_V$ of order $\log V$ and send
what remains across the torus by explicit product plans. An edge of the
torus costs at most $C_{d,\alpha}V^\alpha$, so the residual mass per unit
volume has to decay faster than $V^{-\alpha}$; this is where the moment
order $2s>2\alpha$ enters. The same moment order controls the probability
of the event on which this completion fails.

Fix
\[
 \gamma=\frac12\Bigl(1+\frac\alpha s\Bigr)\in\Bigl(\frac\alpha s,1\Bigr).
\]
For each sufficiently large fixed $d$, let $k_V$ be the largest stage with
$r_{k_V}\le RV^{\gamma/d}$. At fixed $d$ we have $k_V=O_d(\log V)$, and
$k_V>k_*$ once $V$ is large. By~\eqref{eq:locality-constant} the
dependence balls of the stages $k\le k_V$ have radius at most
$\Lambda r_{k_V}$, and $\Lambda r_{k_V}/T\le\Lambda RV^{-(1-\gamma)/d}\to0$;
hence all these stages are locally admissible for $V$ large. The
maximality of $k_V$ gives $a_{k_V}\ge(\gamma/d)\log V-\ell_1$, while
$a_{k_V}\le(\gamma/d)\log V$ and $\ell_0>0$ give
$2^{(2s-1)k_V}\le 2^{2s-1}V^{\gamma(2s-1)\log2/(\ell_1d)}$. Inserting these
bounds in~\eqref{eq:Mk-bound} yields
\begin{equation}\label{eq:MJ}
 M_{k_V}\le C_{d,\alpha,s}(1+\log V)^{2s}V^{-\beta_{d,s}},\qquad
 \beta_{d,s}=\gamma\Bigl(s-\frac{(2s-1)\log2}{\ell_1d}\Bigr),
\end{equation}
and $\beta_{d,s}>\alpha$ for all sufficiently large fixed $d$. Indeed
$\gamma s-\alpha=(s-\alpha)/2$, so $\beta_{d,s}>\alpha$ is equivalent to
$(s-\alpha)\ell_1d>2\gamma(2s-1)\log2$, and this holds because $\gamma<1$ and the third
condition of~\eqref{eq:dim-conditions} gives $(s-\alpha)\ell_1d>(4s+1)\log2$.

\subsection{Terminal plans on the good event}

Define the good event
\[
 \mathcal G_V=\Bigl\{\nu(\Omega_T)\ge\frac V2,\
 \zeta_{k_V}(\Omega_T)\le\frac{\delta V}4,\
 \mu_{k_V}(\Omega_T)\le\frac{\delta\,\nu(\Omega_T)}4\Bigr\}.
\]
Since $\nu(\Omega_T)\ge V/2$ implies $\delta\nu(\Omega_T)/4\ge\delta V/8$,
\[
 \mathcal G_V^c\subset\bigl\{\nu(\Omega_T)<V/2\bigr\}\cup\bigl\{\zeta_{k_V}(\Omega_T)>\delta V/4\bigr\}
 \cup\bigl\{\mu_{k_V}(\Omega_T)>\delta V/8\bigr\},
\]
and the failure bound below is applied to these three events, each of which is a deviation of a single global mass.
On $\mathcal G_V$ we complete the two rescues by the far plans
\begin{equation}\label{eq:far-plans}
 \mathcal F^{\rm far}(dx,dy)=V^{-1}dx\,\zeta_{k_V}(dy),\qquad
 \mathcal H_i^{\rm far}(dx)=\frac{\nu_i}{\nu(\Omega_T)}\,\mu_{k_V}(dx).
\end{equation}
The first has target marginal $\zeta_{k_V}$ and constant source density
$\zeta_{k_V}(\Omega_T)/V\le\delta/4$, while the local target rescues have
total source density at most $\sum_k\delta_k=\delta/8$. The second
exhausts the exceptional source $\mu_{k_V}$ and assigns to the core label
$i$ the mass $\nu_i\mu_{k_V}(\Omega_T)/\nu(\Omega_T)\le\delta\nu_i/4$,
while the local source rescues assign at most $\delta\nu_i/8$ to it.
Write $f$ for the total source density of all target rescues, local and
far, and $\mathcal H_i$ for the total source-rescue flow to the label $i$.
Then, for every configuration in $\mathcal G_V$,
\begin{equation}\label{eq:hard-caps}
 f\le\frac{3\delta}8\le\delta,\qquad
 \mathcal H_i(\Omega_T)\le\frac{3\delta}8\,\nu_i\le\delta\nu_i .
\end{equation}
Each far edge costs at most $C_{d,\alpha}V^\alpha$, with
$C_{d,\alpha}=(\omega_d(\sqrt d/2)^d)^\alpha$, and this bound is pathwise. By~\eqref{eq:MJ}, the
expected cost of the two far plans, divided by $V$, is at most
$C_{d,\alpha}V^\alpha M_{k_V}\le C_{d,\alpha,s}(1+\log V)^{2s}
V^{\alpha-\beta_{d,s}}$, which tends to zero as $V\to\infty$.

\subsection{The failure event}

The three masses $\nu(\Omega_T)$, $\zeta_{k_V}(\Omega_T)$ and
$\mu_{k_V}(\Omega_T)$ are global mass functionals with add-one envelope
$O((1+k_V)B+e)$. Their means are separated from the thresholds defining
$\mathcal G_V$ by gaps of order $V$ (at fixed $d$): indeed
$\E\nu(\Omega_T)\ge3V/4$ by~\eqref{eq:initial-exceptional}, and
$\E[\zeta_{k_V}(\Omega_T)+\mu_{k_V}(\Omega_T)]=VM_{k_V}=o(\delta V)$
by~\eqref{eq:MJ}, so that $VM_{k_V}\le\delta V/16$ for $V$ large and the gaps are at least
$\delta V/16$. Markov's inequality at order $2s$
and~\eqref{eq:global-moment} therefore give
\begin{equation}\label{eq:fail}
 \PP(\mathcal G_V^c)\le C_{d,\alpha,s}(1+k_V)^{2s}V^{-s}
 \le C_{d,\alpha,s}(1+\log V)^{2s}V^{-s}.
\end{equation}

The total-mass ratio $\theta=S/V$ is correlated with $\mathcal G_V$. The
total mark $S$ is a compound Poisson variable with $\E\theta=1$, and
Lemma~\ref{lem:dyadic-poincare} gives $\E|\theta-1|^{2s}\le C_sV^{-s}$: the add-one derivative of $S$ at $(z,e)$ is $e$, so
$S_2(S)=2V$ and $\mathcal T_t(S)=t!\,V$, whence $\E|S-V|^{2s}\le C_s(V^s+V)$.
By H\"older's inequality,
\begin{equation}\label{eq:theta-fail}
 \E[\theta\one_{\mathcal G_V^c}]
 \le\PP(\mathcal G_V^c)+\|\theta-1\|_{2s}\,\PP(\mathcal G_V^c)^{1-1/(2s)}
 \le C_{d,\alpha,s}(1+\log V)^{2s}V^{-s}.
\end{equation}
On $\mathcal G_V^c$ we use the product plan
\[
 \Pi_V^{\rm prod}=V^{-1}dx\otimes\sum_iE_i\delta_{Y_i},
\]
which has source $\theta\,dx$ and target $\sum_iE_i\delta_{Y_i}$. Its
expected cost on $\mathcal G_V^c$, divided by $V$, is at most
$C_{d,\alpha}V^\alpha\E[\theta\one_{\mathcal G_V^c}]$, and this tends to
zero as $V\to\infty$ by~\eqref{eq:theta-fail}, because $s>\alpha$.

The far plans~\eqref{eq:far-plans} are not local, and neither is the
completed source density built from them in Section~\ref{sec:lift}. We
therefore build the transport current from the local auxiliary densities
$\rho_k$ of~\eqref{eq:rho-k}, and treat only the small difference between
the completed density and $\rho_{k_V}$ by a deterministic primitive on the
torus.

\section{Density correction, flux and the atomic lift}\label{sec:lift}

On $\mathcal G_V$ the rescues and the far plans form a reference plan that
serves each target $Y_i$ exactly, with a source density $\rho$ uniformly
close to $1$ but different from $\theta$. We move $\theta\,dx$ to
$\rho\,dx$ by a current of small $L^p$ norm, built stage by stage from a
periodic flux estimate, turn this current into a static coupling
$\Gamma_V$, and compose $\Gamma_V$ once with the labels of the reference
plan. The outcome is the reduced-cost estimate~\eqref{eq:reduced-cost},
which compares the cost of the resulting plan with the dual value
$\Psi_V$. Throughout, $p=\alpha d\ge2$, and the identities of this section
hold pathwise on $\mathcal G_V$, while moments and costs are annealed, as
in Section~\ref{sec:conventions}.

\begin{table}[htbp]\centering\small
\begin{tabular}{@{}p{.24\linewidth}p{.31\linewidth}p{.35\linewidth}@{}}\toprule
Plan or residual & Source & Target label mass \\\midrule
Fractionally retained core & $\mu_i^{\rm c}=w_i\one_{C_i}dx$ & $\nu_i=\min(E_i,m_i)$ \\
Exceptional target completion & $\sum_i\mathcal F_i=f\,dx$, $f\le\delta$ & $(E_i-m_i)_+$ \\
Exceptional source completion & $\sum_i\mathcal H_i=\mu_0$ & $\mathcal H_i(\Omega_T)\le\delta\nu_i$ \\
Reweighted reference & $\rho\,dx$, $|\rho-1|\le2\delta$ & $E_i$ exactly \\
Continuous correction & $\theta\,dx\to\rho\,dy$ & No atomic change \\
Final lifted plan & $\theta\,dx$ exactly & $E_i$ exactly \\\bottomrule
\end{tabular}
\caption{Mass ledger on the good event after the two local and terminal completions. The core and exceptional parts are distinguished throughout the final lift.}\label{tab:mass}
\end{table}
\subsection{The reference plan}

Work on $\mathcal G_V$. Let $\mathcal F_i$ be the completed target-rescue
flow into $Y_i$, local and far; it serves the exceptional target demand
$(E_i-m_i)_+$, and the source densities of all $\mathcal F_i$ add up to
$f\le\delta$. Let $\mathcal H_i$ be the completed source-rescue flow to the
label $i$, so that $\sum_i\mathcal H_i=\mu_0$ and
$\mathcal H_i(\Omega_T)\le\delta\nu_i$ by~\eqref{eq:hard-caps}. Recall that
the core source measure $\mu^{\rm c}_i=w_i\one_{C_i}dx$ has mass $\nu_i$.
For $\nu_i>0$ set
\[
 \mathcal D_i=(1-f)(\mu^{\rm c}_i+\mathcal H_i),\qquad
 d_i=\mathcal D_i(\Omega_T),\qquad
 \beta_i=\frac{\nu_i}{d_i},\qquad
 \Pi_i^{\rm ref}=\mathcal F_i+\beta_i\mathcal D_i .
\]
For $\nu_i=0$ we have $\mu^{\rm c}_i=0$ and $\mathcal H_i=0$; we set
$\Pi_i^{\rm ref}=\mathcal F_i$ and omit these labels from all sums over
$\mathcal D_i$. Since $f\le\delta$ and $\mathcal H_i(\Omega_T)\le\delta\nu_i$,
\[
 (1-\delta)\nu_i\le d_i\le(1+\delta)\nu_i,\qquad
 |\beta_i-1|\le2\delta .
\]
By~\eqref{eq:clipping}, each target receives exactly
$(E_i-m_i)_++\beta_id_i=(E_i-m_i)_++\min\{E_i,m_i\}=E_i$. Before the
reweighting by $\beta_i$, the source density of the plan is
\[
 f+(1-f)\Bigl(\sum_iw_i\one_{C_i}+\frac{d\mu_0}{dx}\Bigr)=1 .
\]
Hence the reference plan $\sum_i\Pi_i^{\rm ref}$ has source density
\begin{equation}\label{eq:rho}
 \rho=1+\sum_i(\beta_i-1)\frac{d\mathcal D_i}{dx},\qquad
 \|\rho-1\|_\infty\le2\delta,\qquad
 \fint_{\Omega_T}\rho=\theta,
\end{equation}
where the last identity expresses that the total source mass equals
$\sum_iE_i=\theta V$. The target marginal of the reference plan is exactly
$\sum_iE_i\delta_{Y_i}$, but its source is $\rho\,dx$ rather than
$\theta\,dx$.

The completed density $\rho$ depends on the far plans and is not a local
field. For the flux construction we use instead the auxiliary densities
$\rho_k$ of~\eqref{eq:rho-k}. They are built from the cumulative local
flows $\mathcal F^{[k]}$ and $\mathcal H_i^{[k]}$, with $f_k$ the source
density of $\mathcal F^{[k]}$, through $\mathcal D_{i,k}$, $d_{i,k}$ and
$\beta_{i,k}$, exactly as $\rho$ is built from the completed flows. In
general $\rho_k$ is not the source density of the unfinished plan at stage
$k$. What matters is that $\|\rho_k-1\|_\infty\le2\delta$, by the
argument just given, and that, by Lemma~\ref{lem:locality}, $\rho_k$ is a
translation-covariant field which is point-local within a radius $\ell_k$,
with $\ell_k\le C_{\ell_1}r_k$ for $k\ge1$, while $\rho_0\equiv1$.

\subsection{Labelled increments}

For $j<k$ let $\Delta\mathcal F=\mathcal F^{[k]}-\mathcal F^{[j]}\ge0$ and
$\Delta\mathcal H_i=\mathcal H_i^{[k]}-\mathcal H_i^{[j]}\ge0$. Directly
from the definitions,
\begin{equation}\label{eq:labelwise-increment}
 \mathcal D_{i,k}-\mathcal D_{i,j}
 =(1-f_k)\Delta\mathcal H_i-(f_k-f_j)(\mu^{\rm c}_i+\mathcal H_i^{[j]}).
\end{equation}
Since $\sum_i(d\mu^{\rm c}_i/dx+d\mathcal H_i^{[j]}/dx)\le1$, summing total
variations over the labels gives
\[
 \sum_i\|\mathcal D_{i,k}-\mathcal D_{i,j}\|_{TV}
 \le\sum_i\Delta\mathcal H_i(\Omega_T)+\Delta\mathcal F(\Omega_T\times\Omega_T)
 \le\mu_j(\Omega_T)+\zeta_j(\Omega_T),
\]
the last inequality because the stages after $j$ only serve the residual
mass left at stage $j$. The normalizers satisfy
$\beta_{i,k}d_{i,k}=\nu_i=\beta_{i,j}d_{i,j}$, hence
\[
 d_{i,k}|\beta_{i,k}-\beta_{i,j}|=\beta_{i,j}|d_{i,k}-d_{i,j}|
 \le C\|\mathcal D_{i,k}-\mathcal D_{i,j}\|_{TV}.
\]
Writing
\[
 \rho_k-\rho_j=\sum_i(\beta_{i,k}-\beta_{i,j})\frac{d\mathcal D_{i,k}}{dx}
 +\sum_i(\beta_{i,j}-1)\frac{d(\mathcal D_{i,k}-\mathcal D_{i,j})}{dx}
\]
and using $|\beta_{i,j}-1|\le2\delta$, we obtain
$\int_{\Omega_T}|\rho_k-\rho_j|\le C\sum_i\|\mathcal D_{i,k}-\mathcal D_{i,j}\|_{TV}$.
We take expectations, and for consecutive stages we interpolate with the
pointwise bound $|\rho_k-\rho_{k-1}|\le4\delta$:
\begin{equation}\label{eq:rho-increments}
 \E\fint_{\Omega_T}|\rho_k-\rho_j|\le CM_j,\qquad
 \|\rho_k-\rho_{k-1}\|_{L^p(\PP\otimes dx/V)}
 \le C\delta^{1-1/p}M_{k-1}^{1/p}.
\end{equation}
The identity~\eqref{eq:labelwise-increment}, applied with the far plans as
increments, compares the completed density with $\rho_{k_V}$:
\begin{equation}\label{eq:rho-far}
 \E\Bigl[\one_{\mathcal G_V}\fint_{\Omega_T}|\rho-\rho_{k_V}|\Bigr]\le CM_{k_V},
 \qquad \one_{\mathcal G_V}|\rho-\rho_{k_V}|\le4\delta .
\end{equation}

\subsection{A periodic flux estimate}

The local currents come from the following estimate, proved in
Appendix~\ref{app:flux}. Currents of the form $-\int_0^\infty\nabla P_t\,\cdot\,dt$,
estimated through heat-kernel bounds and moment inequalities for sums of
independent variables, are standard in the matching
problem~\cite{AmbrosioStraTrevisan2019,Ledoux2017}; the point of
Theorem~\ref{thm:flux} is the explicit dependence $Cp\sqrt d$ of the
leading constant on $p$ and $d$. We write $P_t=e^{t\Delta}$ for the heat semigroup
on $\Omega_T$.

\begin{theorem}[Polynomial-in-d periodic flux]\label{thm:flux}
Let $d\ge3$, $p\ge2$, $\ell>0$, and let $\Omega_T=(\R/T\mathbb Z)^d$, $V=T^d$,
with $T\ge640\ell$. Let $u=(u(x))_{x\in\Omega_T}$ be a jointly measurable,
translation-covariant field of the marked Poisson process such that $u(x)$
depends only on the marked points in $B_\ell(x)$. Put $v=u-\E u(0)$ and
$A=\|v(0)\|_{L^p(\PP)}<\infty$. Then the periodic current
\[
 \mathbf j=-\int_0^\infty\nabla P_tv\,dt
\]
converges in $L^p(\PP\otimes dx/V;\R^d)$, satisfies
$\operatorname{div}\mathbf j=u-\fint_{\Omega_T}u$ in the sense of
distributions, and
\begin{equation}\label{eq:flux}
 \|\mathbf j\|_{L^p(\PP\otimes dx/V)}
 \le Cp\sqrt d\,\ell A+C_{d,p}T(\ell/T)^{d/2}A .
\end{equation}
Here $C$ is a numerical constant, independent of $d,p,T,\ell$, and
$C_{d,p}$ depends only on $d$ and $p$.
\end{theorem}

The current removes the random spatial average $\fint_{\Omega_T}u$, which
differs from the ensemble mean $\E u(0)$. Only the second term
of~\eqref{eq:flux}, which vanishes as $T/\ell\to\infty$ at fixed $d$, has a
constant depending on $(d,p)$.

\subsection{Summation of the local currents}

Since $\rho_0\equiv1$, no current is needed at stage $0$. We apply
Theorem~\ref{thm:flux} with $p=\alpha d$, for $1\le k\le k_V$, to
$u=\rho_k-\rho_{k-1}$, with locality radius $\ell_k\le C_{\ell_1}r_k$ and, by
stationarity and~\eqref{eq:rho-increments},
$A=\|u-\E u(0)\|_p\le2\|u\|_p\le C\delta^{1-1/p}M_{k-1}^{1/p}$. Since
$\ell_k\le\ell_{k_V}\le C_{\ell_1}RV^{\gamma/d}$, the condition $T\ge640\ell_k$
holds for $V$ large at fixed $d$. Let $\mathbf j_{\rm loc}$ be the sum of
these $k_V$ currents, so that
$\operatorname{div}\mathbf j_{\rm loc}=\rho_{k_V}-\fint_{\Omega_T}\rho_{k_V}$.
Since $r_k=Re^{a_k}$, the leading terms of~\eqref{eq:flux}, divided by $R$,
add up to at most
\begin{equation}\label{eq:flux-sum}
 C_{\ell_1}p\sqrt d\,\delta^{1-1/p}\sum_{k=1}^{k_V}e^{a_k}M_{k-1}^{1/p}.
\end{equation}

We show that the series in~\eqref{eq:flux-sum} is bounded by a constant
depending only on $\alpha$, uniformly in $V$. Bound each $M_{k-1}$
by~\eqref{eq:Mk-bound}. For late stages, the ratio of the resulting
consecutive terms is at most
\begin{equation}\label{eq:flux-ratio}
 \Bigl(\frac{k+1}k\Bigr)^{2s/p}2^{(2s-1)/p}\exp\Bigl[-\Bigl(\frac s\alpha-1\Bigr)\ell_1\Bigr],
\end{equation}
and hence at most $2^{(4s-1)/p}\exp[-(s/\alpha-1)\ell_1]$. Because $s>\alpha$,
this is bounded by a constant smaller than one for all sufficiently large
fixed $d$. At the passage from the preparatory to
the late regime, the bound~\eqref{eq:Mk-bound} acquires the factor
$\Lambda^{sd}$ once; after the $p$th root this is the factor
$\Lambda^{s/\alpha}$, which does not depend on $d$. The finitely many terms
with $k\le k_*+1$ are bounded by constants depending only on $\alpha$,
since $k_*$ is fixed by~\eqref{eq:kprep} before $d$ is chosen. Hence the
series is bounded by $C_\alpha$ (here $P_\alpha(d)^{1/p}\le C_\alpha$ because $p=\alpha d$),
and~\eqref{eq:flux-sum} is at most
$P_\alpha(d)\delta^{1-1/p}\le P_\alpha(d)e^{-bd}$, since $\delta^{-1/p}=e^{2b/\alpha}$ is a constant.

The periodic remainders are negligible. For $k\le k_V$,
\[
 T(\ell_k/T)^{d/2}\le C_{d,\alpha,s}V^{1/d-(1-\gamma)/2},
\]
which tends to zero when $d>2/(1-\gamma)$. Multiplied by the corresponding
$A\le C\delta$ and summed over the $k_V=O_d(\log V)$ stages, these
terms vanish as $V\to\infty$ at fixed $d$. Their $(d,p)$-dependent
constants therefore do not enter the leading estimate.

\subsection{The nonlocal remainder and the static coupling}

Put $e_V=\rho-\rho_{k_V}$ on $\mathcal G_V$ and $e_V=0$ on
$\mathcal G_V^c$. By~\eqref{eq:rho-far} and interpolation,
$\|e_V\|_p\le C\delta^{1-1/p}M_{k_V}^{1/p}$. Integrating coordinate by
coordinate on the torus gives a periodic current $\mathbf j_{\rm far}$, a deterministic
linear function of $e_V$, as follows. Put $g=e_V-\fint_{\Omega_T}e_V$, let $g_0=g$ and let
$g_i$ be the average of $g_{i-1}$ over the $i$th coordinate. Set
$\mathbf j_{\rm far}=(F_1,\dots,F_d)$ with
$F_i(x)=\int_0^{x_i}(g_{i-1}-g_i)\,dx_i'$, which is periodic because $g_{i-1}-g_i$
has zero mean in $x_i$. Then
$\operatorname{div}\mathbf j_{\rm far}=g_0-g_d=g$ since $g_d=\fint g=0$, and
$\mathbf j_{\rm far}$ satisfies
\[
 \operatorname{div}\mathbf j_{\rm far}=e_V-\fint_{\Omega_T}e_V,\qquad
 \|\mathbf j_{\rm far}\|_p\le2dT\Bigl\|e_V-\fint_{\Omega_T}e_V\Bigr\|_p .
\]
By~\eqref{eq:MJ}, with $T=V^{1/d}$ and $p=\alpha d$,
\begin{equation}\label{eq:far-current}
 \frac{\|\mathbf j_{\rm far}\|_p}R
 \le C_{d,\alpha,s}V^{(\alpha-\beta_{d,s})/(\alpha d)}(1+\log V)^{2s/p}
 \longrightarrow0\qquad(V\to\infty),
\end{equation}
since $\beta_{d,s}>\alpha$. On $\mathcal G_V$, the current
$\mathbf j_{\rm loc}+\mathbf j_{\rm far}$ has divergence $\rho-\fint\rho=\rho-\theta$
by~\eqref{eq:rho}. Let $\mathbf j_V=-(\mathbf j_{\rm loc}+\mathbf j_{\rm far})$, so that
$\operatorname{div}\mathbf j_V=\theta-\rho$ on $\mathcal G_V$.
Combining~\eqref{eq:flux-sum}, the vanishing periodic remainders
and~\eqref{eq:far-current}, we obtain
\begin{equation}\label{eq:Ud}
 U_d:=\limsup_{V\to\infty}\frac{\|\one_{\mathcal G_V}\mathbf j_V\|_{L^p(\PP\otimes dx/V)}}R
 \le P_\alpha(d)e^{-bd}.
\end{equation}
The divergence identity holds pathwise on $\mathcal G_V$; the bound on
$U_d$ is annealed.

On $\mathcal G_V$ the densities $\theta$ and $\rho$ take values in
$[1-C\delta,1+C\delta]$ and have the same total mass. The
interpolation $\bar\rho_t=(1-t)\theta+t\rho$, $t\in[0,1]$, together with the
time-independent current $\mathbf j_V$, solves
$\partial_t\bar\rho_t+\operatorname{div}\mathbf j_V=(\rho-\theta)+(\theta-\rho)=0$,
and $\bar\rho_t\ge1-C\delta$. The velocity $\mathbf v_t=\mathbf j_V/\bar\rho_t$
satisfies $\int_0^1\!\int|\mathbf v_t|^p\bar\rho_t\,dx\,dt<\infty$. For $p>1$,
the characterization of absolutely continuous curves in the Wasserstein
space~\cite[Theorem~8.3.1]{AGS2008} (stated on $\R^d$; its proof applies
verbatim on the flat torus), applied after normalizing the common mass,
gives the finite-mass bound $\OT_{\dist^p}(\theta\,dx,\rho\,dx)^{1/p}\le\int_0^1\|\mathbf v_t\|_{L^p(\bar\rho_t dx)}dt$ (the common mass cancels after normalization).
This is the Benamou--Brenier bound (see also~\cite[Chapter~5]{Santambrogio2015}),
and Jensen's inequality in $t$ gives
\begin{equation}\label{eq:BB}
 \OT_{\dist^p}(\theta\,dx,\rho\,dx)
 \le\int_0^1\!\!\int_{\Omega_T}|\mathbf j_V|^p\bar\rho_t^{1-p}\,dx\,dt
 \le(1-C\delta)^{1-p}\int_{\Omega_T}|\mathbf j_V|^p\,dx .
\end{equation}
We take for $\Gamma_V$ an optimal coupling for
$\OT_{\dist^p}(\theta\,dx,\rho\,dx)$, chosen measurably in the
configuration: on the compact torus the cost $\dist^p$ is continuous, so
by~\cite[Corollary~5.22]{Villani2009}, applied after normalizing the
common mass, there is a Borel map from pairs of marginals to optimal
couplings, which we compose with the jointly Borel marginals
$(\theta\,dx,\rho\,dx)$ on $\mathcal G_V$. By~\eqref{eq:BB}, the $p$th root of the annealed
normalized cost of $\Gamma_V$, divided by $R$, is at most
$(1-C\delta)^{(1-p)/p}\|\one_{\mathcal G_V}\mathbf j_V\|_p/R$, and
$(1-C\delta)^{(1-p)/p}\to1$ as $d\to\infty$.

\subsection{The typed lift}

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1cm,y=1cm]
 \node[flow,text width=2.7cm] (x) at (0,0) {Uniform source\\$\theta\,dx$};
 \node[flow,text width=3cm] (y) at (4.3,0) {Reference source\\$\rho\,dy$};
 \node[flow,text width=2.5cm] (z) at (8.6,0) {Target atoms\\$\sum E_i\delta_{Y_i}$};
 \draw[link] (x)--node[above,font=\small]{$t=|x-y|/R$}(y);
 \draw[link] (y.10)--node[above,font=\small]{$\xi\le1$}(z.170);
 \draw[-{Latex},thick,inkred,dashed] (y.-10)--node[below,font=\small]{exceptional}(z.190);
 \draw[-{Latex},thick] (x.south) to[bend right=22] node[below,font=\small]{final direct assignment $x\to Y_i$} (z.south);
\end{tikzpicture}
\caption{Density correction and one atomic lift. The reference edges have exact target masses; the continuous coupling fixes the source density. Core edges have zero dual slack and length at most $R$, while the exceptional submeasure carries a small $p$th cost moment.}\label{fig:lift}
\end{figure}

On $\mathcal G_V$ the reference plan has two types of edges into each
label $i$: core edges $\beta_i(1-f)\mu^{\rm c}_i$, and exceptional edges
$\mathcal F_i+\beta_i(1-f)\mathcal H_i$. Write $w_{i,\star}(y)$,
$\star\in\{\mathrm{core},\mathrm{exc}\}$, for their source densities, so
that $\sum_{i,\star}w_{i,\star}=\rho$. Labels are physical labels,
enumerated as in Section~\ref{sec:conventions}, and all coefficients and
densities are jointly Borel. Since $\rho\ge1-2\delta$, the conditional
weights
\[
 P_y(i,\star)=\frac{w_{i,\star}(y)}{\rho(y)}
\]
are well defined. We compose them once with $\Gamma_V$:
\[
 \Pi_V(dx,dy,i,\star)=\Gamma_V(dx,dy)\,P_y(i,\star).
\]
The $x$-marginal of $\Pi_V$ is $\theta\,dx$ and its $y$-marginal is
$\rho\,dy$, so its $(y,i,\star)$-marginal is the typed reference plan
$w_{i,\star}(y)\,dy$, and its label marginal is $\sum_iE_i\delta_{Y_i}$. In
particular the lift preserves the mass and the $p$th moment of the
exceptional reference edges. On $\mathcal G_V^c$ we use
$\Pi_V^{\rm prod}$.

We compare the cost of $\Pi_V$ with the dual value
\[
 \Psi_V=\theta\int_{\Omega_T}\phi\,dx+\sum_iE_ih_i .
\]
Define the slack $\sigma_i(x)=c_{d,\alpha}(x,Y_i)-h_i-\phi(x)$, which is
nonnegative by the definition of $\phi$. Since the $(x,i)$-marginal of
$\Pi_V$ couples $\theta\,dx$ with $\sum_iE_i\delta_{Y_i}$,
\[
 \operatorname{Cost}(\Pi_V)-\Psi_V=\int\sigma_i(x)\,d\Pi_V(x,y,i,\star).
\]
Recall that $c_{d,\alpha}(x,Y_i)=\lambda(\dist(x,Y_i)/R)^p$. The function
$c_{d,\alpha}(\cdot,Y_i)-h_i$ is smaller than $a$ only where
$\dist(\cdot,Y_i)<R$, and there its gradient is at most $p\lambda/R$; hence
$\operatorname{Lip}\phi\le p\lambda/R$. More precisely, if $\phi(y)<a$ is attained
at $j$ and $g_j=c_{d,\alpha}(\cdot,Y_j)-h_j$, then
$\phi(x)-\phi(y)\le\min\{a,g_j(x)\}-g_j(y)$, and $\min\{a,g_j\}$ is a nondecreasing
function of $\dist(\cdot,Y_j)$ with slope at most $p\lambda/R$; if $\phi(y)=a$
there is nothing to prove. For a lifted triple $(x,y,i)$ let
$\xi=\dist(y,Y_i)/R$ and $t=\dist(x,y)/R$. The triangle inequality gives
\begin{equation}\label{eq:slack-lift}
 \sigma_i(x)\le\sigma_i(y)+\lambda\bigl[(\xi+t)^p-\xi^p+pt\bigr].
\end{equation}
On core edges $\sigma_i(y)=0$ and $\xi\le1$, so the right-hand side is at
most $\lambda[(1+t)^p-1+pt]$, since $p\ge1$. On exceptional edges
$\sigma_i(y)\le\lambda(\xi^p+1)$, because $|h_i|\le \lambda/2$ and $|\phi|\le \lambda/2$,
and the term $-\xi^p$ cancels; the right-hand side is at most
$\lambda[(\xi+t)^p+1+pt]$.

Let $\mathcal L_V$ be the annealed, volume-normalized lifted measure on
successful configurations: for Borel $g\ge0$,
\[
 \int g\,d\mathcal L_V=\frac1V\E\Bigl[\one_{\mathcal G_V}\sum_{i,\star}
 \int g(x,y,i,\star)\,\Gamma_V(dx,dy)P_y(i,\star)\Bigr].
\]
Its total mass is $\E[\theta\one_{\mathcal G_V}]\le1$. Define the
deterministic quantities
\[
 U_V^p=\int t^p\,d\mathcal L_V,\qquad
 Y_V^p=\int_{\{\star=\mathrm{exc}\}}\xi^p\,d\mathcal L_V,\qquad
 Z_V=\mathcal L_V(\{\star=\mathrm{exc}\}).
\]
We integrate~\eqref{eq:slack-lift} against $\mathcal L_V$. On the core
submeasure, extended to mass one by a dummy mass at $t=0$ (where
$(1+t)^p-1$ vanishes), Minkowski's inequality bounds the integral of
$(1+t)^p-1$ by $(1+U_V)^p-1$. On the exceptional submeasure, Minkowski's
inequality bounds the integral of $(\xi+t)^p$ by $(Y_V+U_V)^p$. The term
$pt$ is integrated once over $\mathcal L_V$ and contributes at most $pU_V$.
This proves
\begin{equation}\label{eq:reduced-cost}
 \frac1V\E\bigl[\one_{\mathcal G_V}(\operatorname{Cost}(\Pi_V)-\Psi_V)\bigr]
 \le\lambda\bigl[(1+U_V)^p-1+pU_V+(Y_V+U_V)^p+Z_V\bigr].
\end{equation}
Applying the triangle inequality to the full lifted measure, instead of
separating the two types, would cost a factor $2^p$ on a mass of order
one.

It remains to bound the right-hand side. By~\eqref{eq:BB}
and~\eqref{eq:Ud}, $\limsup_{V\to\infty}U_V\le(1-C\delta)^{(1-p)/p}U_d$.
The lift preserves the exceptional mass and moment of the \emph{reweighted} reference plan, rather than those of the raw rescue plans. Indeed, $0\le1-f\le1$ and $|\beta_i-1|\le2\delta$ imply, on $\mathcal G_V$,
\begin{equation}\label{eq:exceptional-reweight}
 \begin{aligned}
 \sum_i\Pi_i^{\rm exc}(\Omega_T)&\le (1+2\delta)\bigl(\zeta_0(\Omega_T)+\mu_0(\Omega_T)\bigr),\\
 \sum_i\int c(y,Y_i)\dd\Pi_i^{\rm exc}(y)&\le (1+2\delta)\sum_i\left(\int c(y,Y_i)\dd\mathcal F_i(y)+\int c(y,Y_i)\dd\mathcal H_i(y)\right),
 \end{aligned}
\end{equation}
where $c=c_{d,\alpha}$ and $\Pi_i^{\rm exc}=\mathcal F_i+\beta_i(1-f)\mathcal H_i$.
The normalized exceptional moment $Y_V^p$ is the expected exceptional reference cost on success divided by $\lambda V$. By~\eqref{eq:initial-exceptional}, \eqref{eq:rescue-cost}, and the vanishing far cost, we obtain
\[
 Z_d:=\limsup_V Z_V\le P_\alpha(d)e^{-c_\chi d/2},\qquad
 Y_d^p:=\limsup_V Y_V^p\le P_\alpha(d)e^{-\kappa_\alpha d}.
\]
Here and below $V\to\infty$ at fixed $d$. Absorb the dynamic factor into $\widehat U_d=(1-C\delta)^{(1-p)/p}U_d\le P_\alpha(d)e^{-bd}$. Thus for sufficiently large $d$, $Y_d\le e^{-\kappa_\alpha/(2\alpha)}$ and $Y_d+\widehat U_d\le e^{-\kappa_\alpha/(4\alpha)}$. Moreover $(1+\widehat U_d)^p-1\le p\widehat U_d\exp(p\widehat U_d)$. Since $\lambda=(\Theta_\alpha d)^\alpha$ is polynomial in $d$ at fixed $\alpha$, substitution in~\eqref{eq:reduced-cost} and absorption of polynomial factors give constants $C_\alpha,c_\alpha>0$ with
\begin{equation}\label{eq:reduced-limit}
 0\le\limsup_{V\to\infty}\frac1V\E\bigl[\one_{\mathcal G_V}(\operatorname{Cost}(\Pi_V)-\Psi_V)\bigr]
 \le C_\alpha e^{-c_\alpha d}.
\end{equation}
No uniformity in $\alpha$ is required or asserted.

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof-main}

We first prove the lower bound for the Poissonized cost
$\mathcal P_{d,\alpha}(V)$ of Section~\ref{sec:poissonization}; it uses
only weak duality and the trial prices of Section~\ref{sec:capped}. The
upper bound combines~\eqref{eq:reduced-limit} with the failure
bound~\eqref{eq:theta-fail}. Lemmas~\ref{lem:monotone}
and~\ref{lem:depoisson} then return to deterministic sample sizes.
Throughout, $q=1/\alpha$, $p=\alpha d$ and $\lambda=\lambda(d)=(\Theta_\alpha d)^\alpha$.

\emph{Exact lower bound.} First use an arbitrary fixed cutoff $\ell>0$, independent of the upper-bound construction. Weak duality and the calculation of~\eqref{eq:common-dual-mean} give $\liminf_{V\to\infty}\mathcal P_{d,\alpha}(V)\ge C^{\rm trial}_{q,\ell}$. Let $\ell\to\infty$ at fixed $d$ and use Proposition~\ref{prop:trial-limit}:
\begin{equation}\label{eq:lower-poisson}
 \liminf_{V\to\infty}\mathcal P_{d,\alpha}(V)\ge\mathcal C(\alpha).
\end{equation}
No rate of cutoff convergence is involved. For the upper construction alone, use the cutoff $\lambda(d)$ and denote its dual by $\Psi_V$. By~\eqref{eq:common-dual-mean},
\begin{equation}\label{eq:dual-mean}
 \lim_{V\to\infty}\frac1V\E\Psi_V=C^{\rm trial}_{q,\lambda(d)}.
\end{equation}

\emph{Upper bound.} For sufficiently large fixed $d$ we use $\Pi_V$ on
$\mathcal G_V$ and $\Pi_V^{\rm prod}$ on $\mathcal G_V^c$. Then
\begin{equation}\label{eq:primal-dual}
 0\le\OT_{c_{d,\alpha}}-\Psi_V
 \le\one_{\mathcal G_V}\bigl(\operatorname{Cost}(\Pi_V)-\Psi_V\bigr)
 +\one_{\mathcal G_V^c}\bigl(\operatorname{Cost}(\Pi_V^{\rm prod})-\Psi_V\bigr).
\end{equation}
Since $\operatorname{Cost}(\Pi_V^{\rm prod})\le C_{d,\alpha}V^\alpha S$ and
$|\Psi_V|\le\lambda S$, the expectation of the second term, divided by $V$,
is at most $(C_{d,\alpha}V^\alpha+\lambda)\E[\theta\one_{\mathcal G_V^c}]$,
which tends to zero by~\eqref{eq:theta-fail} because $s>\alpha$. Taking
expectations in~\eqref{eq:primal-dual}, dividing by $V$ and
using~\eqref{eq:dual-mean}, we get
\[
 \limsup_{V\to\infty}\mathcal P_{d,\alpha}(V)\le C^{\rm trial}_{q,\lambda(d)}
 +\limsup_{V\to\infty}\frac1V\E\bigl[\one_{\mathcal G_V}(\operatorname{Cost}(\Pi_V)-\Psi_V)\bigr].
\]
By~\eqref{eq:reduced-limit}, the last term is at most $C_\alpha e^{-c_\alpha d}$. Proposition~\ref{prop:trial-limit} gives $C^{\rm trial}_{q,\lambda(d)}\le\mathcal C(\alpha)$. Combining with the independent lower bound~\eqref{eq:lower-poisson} gives
\begin{equation}\label{eq:poisson-limit}
 0\le\liminf_V\mathcal P_{d,\alpha}(V)-\mathcal C(\alpha)
 \le\limsup_V\mathcal P_{d,\alpha}(V)-\mathcal C(\alpha)
 \le C_\alpha e^{-c_\alpha d}.
\end{equation}

\emph{De-Poissonization.} By~\eqref{eq:depoisson-torus}, the fixed-dimensional sample-size limsup is at most the volume limsup and the sample-size liminf is at least the volume liminf. Inserting~\eqref{eq:poisson-limit} proves~\eqref{eq:main-positive}.

\appendix

\section{Proof of Xu's identity}\label{app:xu}

Theorem~\ref{thm:xu} is due to Xu~\cite[Theorem~2 and Section~2.1]{Xu};
we include a self-contained proof for completeness, including the
combinatorial lemma of~\cite[Appendix~A.1]{Xu}.  Under a genericity
assumption on the costs, removing one source reduces the expected
matching cost to $m\,\E\,\mathcal T_c(\mu,A)$ for a random mass vector $A$
(Lemma~\ref{lem:xu-app-leaveout}).  A finite combinatorial bijection
(Lemma~\ref{lem:xu-app-bijection}) shows that $A$ has the law
$\Dir(1,\ldots,1)$, whatever the costs.  A small random perturbation
then removes the genericity assumption.  The appendix ends with the
proof of Corollary~\ref{cor:poisson}.

Throughout, $(\mathsf X,\mathcal A,\mu)$ is a probability space, $m\ge1$,
and $c_1,\ldots,c_m\in L^1(\mu)$ are real-valued.  For $w$ in the simplex
$\Delta_{m-1}=\{w\in[0,\infty)^m:\sum_jw_j=1\}$, an \emph{allocation with
masses $w$} is a family of measurable functions $a_j:\mathsf X\to[0,1]$
with $\sum_ja_j=1$ $\mu$-a.e.\ and $\int a_j\dd\mu=w_j$ for every $j$.
Thus $\mathcal T_c(\mu,w)$ is the infimum of $\int\sum_jc_ja_j\dd\mu$ over all
allocations with masses $w$.  We write
$\Delta_{m-1}^\circ=\{w\in\Delta_{m-1}:w_j>0\text{ for all }j\}$ for the
relative interior of the simplex; it has full $\Dir(1,\ldots,1)$ measure.

\subsection{Convexity of the semidiscrete value}

\begin{lemma}\label{lem:xu-app-convex}
The function $w\mapsto \mathcal T_c(\mu,w)$ is convex on $\Delta_{m-1}$ and
satisfies
\begin{equation}\label{eq:xu-app-finite}
 |\mathcal T_c(\mu,w)|\le \int\max_{1\le j\le m}|c_j|\dd\mu<\infty
 \qquad(w\in\Delta_{m-1}).
\end{equation}
It is continuous on $\Delta_{m-1}^\circ$ and Borel measurable on
$\Delta_{m-1}$.
\end{lemma}

\begin{proof}
The constant allocation $a_j\equiv w_j$ has masses $w$, even when $\mu$
has atoms, so the infimum is taken over a nonempty family.  The cost of
every allocation lies between $-\int\max_j|c_j|\dd\mu$ and
$\int\max_j|c_j|\dd\mu$, which gives~\eqref{eq:xu-app-finite}.

If $(a_j)$ and $(a'_j)$ are allocations with masses $w$ and $w'$ and
$t\in[0,1]$, then $(ta_j+(1-t)a'_j)$ is an allocation with masses
$tw+(1-t)w'$, and its cost is the same convex combination of the two
costs.  Taking $(a_j)$ and $(a'_j)$ arbitrarily close to optimal gives
\[
 \mathcal T_c(\mu,tw+(1-t)w')\le t\mathcal T_c(\mu,w)+(1-t)\mathcal T_c(\mu,w').
\]
A convex function that is finite on a relatively open convex subset of
$\R^m$ is continuous there.  The simplex is the disjoint union of the
$2^m-1$ sets
$\{w\in\Delta_{m-1}:w_j>0\text{ exactly for }j\in Z\}$,
$\emptyset\ne Z\subset\{1,\ldots,m\}$, the relative interiors of its
faces.  Each of them is a Borel, relatively open convex set, and
$\Delta_{m-1}^\circ$ is the one with $Z=\{1,\ldots,m\}$.  By convexity
and~\eqref{eq:xu-app-finite}, $\mathcal T_c(\mu,\cdot)$ is continuous on each of
them; hence it is continuous on $\Delta_{m-1}^\circ$ and Borel on
$\Delta_{m-1}$.
\end{proof}

\subsection{The leave-one-source-out allocation}

In this subsection and the next we assume $m\ge2$ and the genericity
condition
\begin{equation}\label{eq:xu-app-generic}
 \mu\bigl\{x:c_j(x)-c_l(x)=t\bigr\}=0
 \qquad\text{for all }j\ne l\text{ and }t\in\R .
\end{equation}
Let $X_1,\ldots,X_m$ be i.i.d.\ with law $\mu$, and call the first $m-1$
sources the \emph{base}.  For $j\in\{1,\ldots,m\}$ define the deletion
cost
\begin{equation}\label{eq:xu-app-delete}
 D_j=\min_{\pi:\{1,\ldots,m-1\}\to\{1,\ldots,m\}\setminus\{j\}
              \text{ bijective}}
        \ \sum_{i=1}^{m-1}c_{\pi(i)}(X_i).
\end{equation}
An additional source at $x$ has optimal assignment cost
$\min_j\{c_j(x)+D_j\}$.  Let
\begin{equation}\label{eq:xu-app-owner}
 \iota(x)=\text{the smallest index }j\text{ minimizing }c_j(x)+D_j,
 \qquad A_j=\mu\{x:\iota(x)=j\}.
\end{equation}
Conditional on the base, a tie between $j\ne l$ at $x$ means
$c_j(x)-c_l(x)=D_l-D_j$, so by~\eqref{eq:xu-app-generic} the minimizer is
unique for $\mu$-a.e.\ $x$ and the tie-breaking convention is immaterial.
Each $D_j$ is a minimum of finitely many measurable functions of the
base, so $(X_1,\ldots,X_{m-1},x)\mapsto\iota(x)$ is jointly measurable.
By Fubini's theorem, $A=(A_1,\ldots,A_m)$ is a measurable function of
the base with values in $\Delta_{m-1}$, and $\mathcal T_c(\mu,A)$ is a bounded
random variable by Lemma~\ref{lem:xu-app-convex}.

\begin{lemma}\label{lem:xu-app-leaveout}
For almost every base, the allocation $a_j=\one_{\{\iota=j\}}$ attains
$\mathcal T_c(\mu,A)$, and
\begin{equation}\label{eq:xu-app-reduce}
 \E_X\min_{\sigma\in S_m}\sum_{i=1}^m c_{\sigma(i)}(X_i)
 =m\,\E\,\mathcal T_c(\mu,A).
\end{equation}
\end{lemma}

\begin{proof}
Fix the base and let $(a_j)$ be any allocation with masses $A$.  Since
$\sum_ja_j=1$ a.e., the minimizing property of $\iota$ gives
\begin{align*}
 \int c_{\iota(x)}(x)\dd\mu(x)
 &=\int\min_j\bigl(c_j(x)+D_j\bigr)\dd\mu(x)-\sum_jD_jA_j\\
 &\le\int\sum_j\bigl(c_j(x)+D_j\bigr)a_j(x)\dd\mu(x)-\sum_jD_jA_j
 =\int\sum_jc_j(x)a_j(x)\dd\mu(x).
\end{align*}
The indicator allocation has masses $A$, hence it attains $\mathcal T_c(\mu,A)$
and $\int c_{\iota(x)}(x)\dd\mu(x)=\mathcal T_c(\mu,A)$.

The optimal full assignment is almost surely unique.  Indeed, if
$\sigma\ne\sigma'$, pick $i_0$ with $\sigma(i_0)\ne\sigma'(i_0)$; after
conditioning on all sources except $X_{i_0}$, the difference of the two
assignment costs equals $c_{\sigma(i_0)}(X_{i_0})-c_{\sigma'(i_0)}(X_{i_0})$
plus a constant, and it vanishes with probability zero
by~\eqref{eq:xu-app-generic}.  Let $\sigma^*$ be the optimal assignment.
Optimizing first over the target of $X_m$ shows that the optimal cost is
$c_{\iota(X_m)}(X_m)+D_{\iota(X_m)}$.  It is therefore attained by
sending $X_m$ to $\iota(X_m)$ and the base optimally to the other
labels, and by uniqueness $\sigma^*(m)=\iota(X_m)$ almost surely.  Since $X_m$ is independent of the base, Fubini's theorem gives
\[
 \E\bigl[c_{\sigma^*(m)}(X_m)\bigm|X_1,\ldots,X_{m-1}\bigr]
 =\int c_{\iota(x)}(x)\dd\mu(x)=\mathcal T_c(\mu,A).
\]
All these quantities are integrable, as $|c_{\sigma^*(i)}(X_i)|\le
\max_j|c_j(X_i)|$.  The identity $\sigma^*(m)=\iota(X_m)$ holds for any optimal assignment; uniqueness is used only to make $\sigma^*$ a well-defined function of the sources.
The sources are exchangeable and $\sigma^*$ is a
permutation-equivariant function of them, so the expected cost
$\E\,c_{\sigma^*(i)}(X_i)$ contributed by source $i$ does not depend on
$i$.  Summing the $m$ contributions proves~\eqref{eq:xu-app-reduce}.
\end{proof}

\subsection{The combinatorial bijection}

The law of $A$ does not depend on the costs.  This rests on the
following finite-dimensional statement, Xu's combinatorial
lemma~\cite[Appendix~A.1]{Xu}.  Fix $k\ge0$, set $N=m-1+k$, and consider
an $N\times m$ real matrix $C=(c_{ij})$, viewed as a cost on the edges of
the complete bipartite graph between sources $\{1,\ldots,N\}$ and labels
$\{1,\ldots,m\}$.  We call $C$ \emph{cycle-generic} if no alternating sum
of its entries along a simple cycle of this graph vanishes.  For
$I\subset\{1,\ldots,N\}$ with $|I|=m-1$, define $D_j(I)$ as
in~\eqref{eq:xu-app-delete}, using the rows indexed by $I$.  Each
$i\notin I$ chooses the minimizing label
\[
 \iota_I(i)=\operatorname*{argmin}_j\{c_{ij}+D_j(I)\},
 \qquad K_j(I)=\#\{i\notin I:\iota_I(i)=j\},
\]
with the smallest-index convention in case of ties.  The label of
$i\notin I$ depends only on row $i$ and on the rows in $I$, not on the
other sources outside $I$.  The counts satisfy $\sum_jK_j(I)=k$.

\begin{lemma}\label{lem:xu-app-bijection}
Let $C$ be cycle-generic.  Then every minimizer $\iota_I(i)$ is unique,
and
\begin{equation}\label{eq:xu-app-bijection}
 I\longmapsto\bigl(K_1(I),\ldots,K_m(I)\bigr)
\end{equation}
is a bijection from the $(m-1)$-element subsets of $\{1,\ldots,N\}$
onto the weak compositions $n=(n_1,\ldots,n_m)\in\mathbb N_0^m$ of $k$,
that is, $\sum_jn_j=k$.
\end{lemma}

\begin{proof}
Fix a weak composition $n$ of $k$ and put $\eta=(m-1)/m\in(0,1)$.
Consider the finite transportation problem with one unit of supply at
each of the $N$ sources and demand $n_j+\eta$ at label $j$.  It is
balanced, because $\sum_j(n_j+\eta)=k+m-1=N$.  By finite-dimensional
linear programming duality there are an optimal plan $P=(P_{ij})$ and
dual numbers $(u_i,\xi_j)$ such that
\begin{equation}\label{eq:xu-app-lpdual}
 u_i\le c_{ij}+\xi_j\quad\text{for all }i,j,\qquad
 P_{ij}>0\ \Longrightarrow\ u_i=c_{ij}+\xi_j .
\end{equation}
We fix the gauge $\xi_m=0$.  The \emph{support graph} has the edges
$(i,j)$ with $P_{ij}>0$, and the \emph{equality graph} has the edges with
$u_i=c_{ij}+\xi_j$; by~\eqref{eq:xu-app-lpdual} the first is contained
in the second.

We first show that the support graph is a spanning tree equal to the
equality graph.  Every source has an incident support edge, since its
supply is one, and so does every label, since $n_j+\eta>0$.  Mass is
conserved within each connected component of the support graph.  If a
component contains $m'$ labels, its sources carry an integer amount of
mass equal to $\sum_jn_j+m'\eta$, the sum running over the labels of the
component.  Hence $m'\eta=m'(m-1)/m$ is an integer.  As
$\gcd(m,m-1)=1$, $m'$ is a positive multiple of $m$, so $m'=m$ and the
support graph is connected and spans all $N+m$ vertices.  Along a cycle
of the equality graph the alternating sum of the $c_{ij}=u_i-\xi_j$
telescopes to zero, which cycle-genericity forbids.  So the equality
graph is acyclic.  It contains the connected spanning support graph,
and an acyclic graph containing a spanning tree coincides with it.
Hence both graphs are the same spanning tree, with $N+m-1$ edges.

Next we show that exactly $m-1$ sources are split between two labels.
Call a source \emph{split} if its degree is at least two, and let $I$ be
the set of split sources.  The source degrees sum to $N+m-1$, so the
total excess $\sum_i(\deg i-1)$ equals $m-1$; in particular
$|I|\le m-1$.  Let $\ell_j$ be the number of unsplit sources attached to
label $j$.  The remaining demand $n_j+\eta-\ell_j$ at label $j$ is
nonnegative and differs from an integer by $\eta\in(0,1)$, so it is at
least $\eta$.  This remaining demand is supplied by the split sources,
whose total mass is $|I|$.  Hence $|I|\ge m\eta=m-1$.  Thus $|I|=m-1$,
and since the total excess is $m-1$, every split source has degree
exactly two.  Moreover $n_j-\ell_j\ge0$ for every $j$, while
$\sum_j\ell_j=N-|I|=k=\sum_jn_j$; therefore $\ell_j=n_j$ for every $j$.

We now show that $K(I)=n$.  Deleting the $k$ unsplit sources, which are
leaves, leaves a tree in which every split source has degree two.
Contracting each split source to an edge between its two labels produces
a tree on the $m$ labels.  For a root label $j$, orient this tree away
from $j$ and match each split source to the label at the far end of its
edge.  This is a bijection from $I$ onto the labels other than $j$ that
uses only edges of the equality graph.  For any bijection $\pi$ from $I$
onto $\{1,\ldots,m\}\setminus\{j\}$, the inequality
in~\eqref{eq:xu-app-lpdual} gives
$\sum_{i\in I}c_{i\pi(i)}\ge\sum_{i\in I}u_i-\sum_{l\ne j}\xi_l$, with
equality for the bijection just constructed.  Therefore
\begin{equation}\label{eq:xu-app-delete-dual}
 D_j(I)=\sum_{i\in I}u_i-\sum_{l\ne j}\xi_l,
 \qquad D_j(I)-D_m(I)=\xi_j-\xi_m=\xi_j .
\end{equation}
Let $i\notin I$ be an unsplit source and $j$ its label in the tree.
By~\eqref{eq:xu-app-delete-dual},
\[
 c_{il}+D_l(I)=c_{il}+\xi_l+D_m(I)\ge u_i+D_m(I)
 \qquad(1\le l\le m),
\]
with equality exactly when $(i,l)$ is an edge of the equality graph.
That graph is the tree, in which $i$ has degree one, so equality holds
only for $l=j$.  Hence $\iota_I(i)=j$ is the unique minimizer, and
$K_j(I)=\ell_j=n_j$ for every $j$.

We have constructed, for each weak composition $n$, a subset $I_n$ with
$K(I_n)=n$ and unique minimizers.  Distinct $n$ give distinct $I_n$.
There are $\binom{k+m-1}{m-1}=\binom N{m-1}$ weak compositions and as
many $(m-1)$-element subsets, so $n\mapsto I_n$ is onto.  Every subset
$I$ is therefore some $I_n$; its minimizers are unique, and
\eqref{eq:xu-app-bijection} is the inverse bijection.
\end{proof}

\subsection{Mixed moments and the Dirichlet law}

We return to the i.i.d.\ setting under~\eqref{eq:xu-app-generic}.  Fix
$k\ge0$, set $N=m-1+k$, and let $X_1,\ldots,X_N$ be i.i.d.\ with law
$\mu$; the base is $X_1,\ldots,X_{m-1}$ and the $k$ additional sources
$X_m,\ldots,X_N$ are independent of it.  Each additional source receives
the label $\iota(X_i)$ given by the same map~\eqref{eq:xu-app-owner};
the additional sources do not compete with one another.  Conditional on
the base, the labels are i.i.d.\ with law $(A_1,\ldots,A_m)$, so the
count vector $K=(K_1,\ldots,K_m)$, $K_j=\#\{m\le i\le N:\iota(X_i)=j\}$,
is multinomial:
\begin{equation}\label{eq:xu-app-mult}
 \PP(K=n\mid X_1,\ldots,X_{m-1})
 =\frac{k!}{n_1!\cdots n_m!}\prod_{j=1}^mA_j^{n_j},
 \qquad\textstyle\sum_jn_j=k.
\end{equation}

The matrix $C=(c_j(X_i))_{i\le N,\,j\le m}$ is cycle-generic almost
surely.  Indeed, there are finitely many simple cycles.  For a fixed
one, pick a source $i_0$ on it, with neighbouring labels $j\ne l$ on the
cycle (a simple cycle visits $i_0$ exactly once), and condition on all sources except $X_{i_0}$: the alternating
sum becomes $c_j(X_{i_0})-c_l(X_{i_0})$ plus a constant, which vanishes
with probability zero by~\eqref{eq:xu-app-generic} and Fubini's theorem.  With the notation of
Lemma~\ref{lem:xu-app-bijection} applied to $C$, we have $K=K(I_0)$ for
$I_0=\{1,\ldots,m-1\}$ almost surely.  The law of $C$ is invariant under
permutations of its rows, so $\PP(K(I)=n)$ is the same for every
$(m-1)$-element subset $I$.  By Lemma~\ref{lem:xu-app-bijection}, almost
surely exactly one subset $I$ has $K(I)=n$.  Averaging over $I$,
\[
 \PP(K=n)=\binom N{m-1}^{-1}\sum_I\PP\bigl(K(I)=n\bigr)
 =\binom N{m-1}^{-1}\E\,\#\{I:K(I)=n\}
 =\frac{(m-1)!\,k!}{(m+k-1)!}.
\]
Taking expectations in~\eqref{eq:xu-app-mult} yields, for every
$n\in\mathbb N_0^m$,
\begin{equation}\label{eq:xu-app-moments}
 \E\prod_{j=1}^mA_j^{n_j}
 =\frac{(m-1)!\prod_{j=1}^mn_j!}{(m+k-1)!},
 \qquad k=\sum_jn_j .
\end{equation}
The right side is the mixed moment of the uniform law $\Dir(1,\ldots,1)$
on $\Delta_{m-1}$, whose density in the coordinates
$(w_1,\ldots,w_{m-1})$ is $(m-1)!$:
\[
 (m-1)!\int_{\Delta_{m-1}}\prod_jw_j^{n_j}\dd w_1\cdots\dd w_{m-1}
 =\frac{(m-1)!\prod_jn_j!}{(m+k-1)!}.
\]
By the Stone--Weierstrass theorem, polynomials are uniformly dense in
the continuous functions on the compact simplex, so mixed moments
determine a probability law on $\Delta_{m-1}$.  Hence
\begin{equation}\label{eq:xu-app-dirichlet}
 (A_1,\ldots,A_m)\ \stackrel{\mathrm{law}}{=}\ \Dir(1,\ldots,1).
\end{equation}
Since $\mathcal T_c(\mu,\cdot)$ is Borel on $\Delta_{m-1}$
(Lemma~\ref{lem:xu-app-convex}), \eqref{eq:xu-app-dirichlet} gives
$\E\,\mathcal T_c(\mu,A)=\E_W \mathcal T_c(\mu,W)$ for $W\sim\Dir(1,\ldots,1)$.
Together with~\eqref{eq:xu-app-reduce}, this proves
Theorem~\ref{thm:xu} when $m\ge2$ and~\eqref{eq:xu-app-generic} holds.

\subsection{Removing the genericity assumption}

If $m=1$, both sides of the identity in Theorem~\ref{thm:xu} equal
$\int c_1\dd\mu$, since $\mathcal T_c(\mu,(1))=\int c_1\dd\mu$.  Let $m\ge2$ and
$c_j\in L^1(\mu)$ be arbitrary.  We augment every source point $x$ by a
vector $z=(z_1,\ldots,z_m)$ of i.i.d.\ uniform $[0,1]$ variables, and
work on $\mathsf X\times[0,1]^m$ with
$\widetilde\mu=\mu\otimes\mathrm{Unif}([0,1]^m)$ and the costs
\begin{equation}\label{eq:xu-app-noise}
 \widetilde c_j^{\,\varepsilon}(x,z)=c_j(x)+\varepsilon z_j,
 \qquad\varepsilon>0.
\end{equation}
For $j\ne l$ and fixed $x$, the difference
$\widetilde c_j^{\,\varepsilon}-\widetilde c_l^{\,\varepsilon}$ has an
atomless law in $z$; hence $\widetilde\mu$ and $\widetilde c^{\,\varepsilon}$
satisfy~\eqref{eq:xu-app-generic}, even when $\mu$ is purely atomic or
$c_j=c_l$.  The theorem therefore holds for the perturbed costs.

Let $(X_i,Z_i)_{i\le m}$ be i.i.d.\ with law $\widetilde\mu$, and let
$M_0$ and $M_\varepsilon$ be the optimal assignment costs for $c$ at the
points $X_i$ and for $\widetilde c^{\,\varepsilon}$ at the points
$(X_i,Z_i)$.  Every assignment has its cost increased by a number in
$[0,m\varepsilon]$, so
\begin{equation}\label{eq:xu-app-noise-match}
 0\le M_\varepsilon-M_0\le m\varepsilon .
\end{equation}
For the semidiscrete problem, fix $w\in\Delta_{m-1}$.  If
$(\widetilde a_j)$ is an allocation on $\mathsf X\times[0,1]^m$ with
masses $w$, then $\bar a_j(x)=\int\widetilde a_j(x,z)\dd z$ is, by
Fubini's theorem, an allocation on $\mathsf X$ with masses $w$, and the
unperturbed part of the cost of $(\widetilde a_j)$ equals
$\int\sum_jc_j\bar a_j\dd\mu\ge \mathcal T_c(\mu,w)$; the perturbation is
nonnegative.  Conversely, every allocation $(a_j)$ on $\mathsf X$ lifts
to $\widetilde a_j(x,z)=a_j(x)$, with an additional cost of at most
$\varepsilon$.  Taking infima gives the deterministic bound
\begin{equation}\label{eq:xu-app-noise-transport}
 0\le \mathcal T_{\widetilde c^{\,\varepsilon}}(\widetilde\mu,w)-\mathcal T_c(\mu,w)
 \le\varepsilon\qquad(w\in\Delta_{m-1}).
\end{equation}
By~\eqref{eq:xu-app-noise-match} and~\eqref{eq:xu-app-noise-transport},
replacing $c$ by $\widetilde c^{\,\varepsilon}$ changes each side of the
identity in Theorem~\ref{thm:xu} by at most $m\varepsilon$.  Letting
$\varepsilon\downarrow0$ proves Theorem~\ref{thm:xu} for general costs
$c_j\in L^1(\mu)$, without continuity, atomlessness or uniqueness of
optimizers.

\subsection{Proof of Corollary~\ref{cor:poisson}}

The corollary records the normalization used in~\eqref{eq:poissonization}.
For $y=(y_1,\ldots,y_m)$ and $w\in\Delta_{m-1}$, write
$\nu_{w,y}=\sum_jw_j\delta_{y_j}$ and $c^y_j=c(\cdot,y_j)$, and let
$G_m$ be the set of $y$ with $\int\max_j|c(x,y_j)|\dd\mu(x)<\infty$.  By
Tonelli's theorem $G_m$ is measurable. In part~(i) the hypothesis is $y\in G_m$; in part~(ii) the cost is bounded, so $G_m=\mathsf X^m$.

We first identify the two semidiscrete values: for $y\in G_m$ and
$w\in\Delta_{m-1}$,
\begin{equation}\label{eq:xu-app-OT-T}
 \OT_c(\mu,\nu_{w,y})=\mathcal T_{c^y}(\mu,w).
\end{equation}
This is~\eqref{eq:xu-Tc-OT}, applied with $c_j=c^y_j$; the integrals are finite since $y\in G_m$.

In part~(ii) we also need that $(w,y)\mapsto\OT_c(\mu,\nu_{w,y})$ is measurable on
$\Delta_{m-1}^\circ\times\mathsf X^m$. By~\eqref{eq:xu-app-OT-T} this map is $(w,y)\mapsto\mathcal T_{c^y}(\mu,w)$. For fixed $y$ it is continuous on $\Delta_{m-1}^\circ$ by Lemma~\ref{lem:xu-app-convex}. For fixed $w$ it is continuous in $y$: the admissible allocations do not depend on $y$, so
$|\mathcal T_{c^y}(\mu,w)-\mathcal T_{c^{y'}}(\mu,w)|\le\max_j\sup_x|c(x,y_j)-c(x,y'_j)|$, which tends to zero as $y'\to y$ by uniform continuity of $c$. A function on $\Delta_{m-1}^\circ\times\mathsf X^m$ that is continuous in $y$ for fixed $w$ and Borel in $w$ for fixed $y$ is measurable for $\mathcal B(\Delta_{m-1}^\circ)\otimes\mathcal B(\mathsf X^m)$, because $\mathsf X^m$ is a separable metric space (a Carath\'eodory function); this product $\sigma$-field is the Borel $\sigma$-field of $\Delta_{m-1}^\circ\times\mathsf X^m$. Since a $\Dir(1,\ldots,1)$ vector lies in $\Delta_{m-1}^\circ$ almost surely, $\OT_c(\mu,\nu_{W,Y})$ is a random variable.

We now prove part~(i) of the corollary.  Change variables
from the independent marks $E_1,\ldots,E_m$ to $(S,W)$, with
$W_j=E_j/S$ and $W_m=1-\sum_{j<m}W_j$.  The Jacobian is $S^{m-1}$, so
the joint density is
\[
 e^{-S}S^{m-1}\dd S\,\dd w_1\cdots\dd w_{m-1}
 =\Bigl(\frac{e^{-S}S^{m-1}}{(m-1)!}\dd S\Bigr)
  \bigl((m-1)!\dd w_1\cdots\dd w_{m-1}\bigr).
\]
Thus $S\sim\mathrm{Gamma}(m,1)$ is independent of
$W\sim\Dir(1,\ldots,1)$, and $\E S=m$.  Since $S>0$ a.s.\ and transport
cost is homogeneous in the common total mass,
\[
 \OT_c\Bigl(S\mu,\sum_jE_j\delta_{y_j}\Bigr)=S\,\OT_c(\mu,\nu_{W,y}),
\]
which is measurable by Lemma~\ref{lem:xu-app-convex} and~\eqref{eq:xu-app-OT-T}.  By the
independence of $S$ and $W$, \eqref{eq:xu-app-OT-T} and
Theorem~\ref{thm:xu} applied to $c_j=c^y_j\in L^1(\mu)$,
\[
 \E_E\,\OT_c\Bigl(S\mu,\sum_jE_j\delta_{y_j}\Bigr)
 =m\,\E_W \mathcal T_{c^y}(\mu,W)
 =\E_X\min_{\sigma\in S_m}\sum_{i=1}^mc(X_i,y_{\sigma(i)}).
\]
Both sides are bounded in absolute value by
$m\int\max_j|c(x,y_j)|\dd\mu(x)<\infty$, which proves part~(i).

For part~(ii), condition on $N=m\ge1$ and on the target locations $Y_1,\ldots,Y_m$. Given $N=m$, the sources $X_1,\ldots,X_m$ are i.i.d.\ with law $\mu$ and independent of the targets and of the marks, and $S=\sum_{j\le m}E_j$. Part~(i) applies. By the measurability established above, we may average over the locations and over $N$, since the left side is bounded by $N\sup|c|$ and the right side by $S\sup|c|$, both of which are integrable. On $\{N=0\}$ both sides vanish by convention.

\section{Proof of the periodic flux theorem}\label{app:flux}

We prove Theorem~\ref{thm:flux}. The current is the time integral of the
gradient of the heat flow applied to $v$. For short times it is controlled
by heat contraction. For intermediate times we need the decay of
$\|P_tv-\fint v\|_p$, which comes from the independence of distant blocks
of the field, through Rosenthal's inequality, combined with Gaussian
bounds. The long-time part is controlled by the spectral gap and vanishes
as $T/\ell\to\infty$. The proof uses only the stationarity of $u$, its
$\ell$-locality (through the independence of blocks), the joint
measurability of $(\omega,x)\mapsto u(x)$ (Section~\ref{sec:conventions})
and $v(0)\in L^p(\PP)$.

Throughout, $C$ denotes numerical constants, independent of $d,p,T,\ell$,
and $C_{d,p}$ constants depending only on $d$ and $p$. For random fields,
$\|\cdot\|_p$ is the norm of $L^p(\PP\otimes dx/V)$; for deterministic
kernels on $\Omega_T$, $\|\cdot\|_{L^r(\Omega_T)}$ is taken with respect to
$dx$. By stationarity, $\|w\|_p=\|w(0)\|_{L^p(\PP)}$ for every
translation-covariant field $w$. Since $p\ge2$, $\|v(0)\|_{L^2(\PP)}\le A$.

\subsection{Independent blocks}

Let $m=\lfloor T/\ell\rfloor\ge640$, so that the side $T/m$ lies in
$[\ell,2\ell]$, and partition $\Omega_T$ into $m^d$ cubes of side $T/m$.
On the cyclic index set $\mathbb Z/m\mathbb Z$, consider the square of the cycle, in
which two indices are adjacent when their cyclic distance is at most two.
Its maximal degree is four, so a greedy colouring uses at most five
colours. Give each cube the product of the colours of its $d$ coordinate
indices; there are at most $5^d$ colour classes. Two distinct cubes of the
same colour have indices at cyclic distance at least three in some
coordinate, hence are at distance at least $2T/m\ge2\ell$, and their
$\ell$-neighbourhoods are disjoint up to boundaries. The values of $v$ on
cubes of the same colour are therefore determined by the Poisson process on
disjoint sets, and are independent.

Let $K$ be a deterministic periodic kernel. By stationarity,
$\|K*v\|_p=\|K*v(0)\|_{L^p(\PP)}$, and
\[
 K*v(0)=\sum_Q\xi_Q,\qquad \xi_Q=\int_QK(-x)v(x)\,dx .
\]
Each $\xi_Q$ is centred and depends only on the Poisson points within
distance $\ell$ of $Q$. Minkowski's inequality and stationarity give
$\|\xi_Q\|_{L^r(\PP)}\le AI_Q$ for $r\in\{2,p\}$, where
$I_Q=\int_Q|K(-x)|\,dx$. Within a colour class $c$ the $\xi_Q$ are
independent, and Rosenthal's inequality, whose constant for independent
centred variables is at most $Cp$ \cite{JSZ1985}, gives
\[
 \Bigl\|\sum_{Q\in c}\xi_Q\Bigr\|_{L^p(\PP)}
 \le CpA\Bigl[\Bigl(\sum_{Q\in c}I_Q^2\Bigr)^{1/2}
 +\Bigl(\sum_{Q\in c}I_Q^p\Bigr)^{1/p}\Bigr].
\]
We sum over the at most $5^d$ classes, using the Cauchy--Schwarz inequality
for the first term and H\"older's inequality for the second:
\[
 \sum_c\Bigl(\sum_{Q\in c}I_Q^2\Bigr)^{1/2}\le5^{d/2}\Bigl(\sum_QI_Q^2\Bigr)^{1/2},
 \qquad
 \sum_c\Bigl(\sum_{Q\in c}I_Q^p\Bigr)^{1/p}\le5^{d(1-1/p)}\Bigl(\sum_QI_Q^p\Bigr)^{1/p}.
\]
Finally, H\"older's inequality on each cube, of volume at most $(2\ell)^d$,
gives $I_Q^2\le(2\ell)^d\int_{-Q}|K|^2$ and
$I_Q^p\le(2\ell)^{d(p-1)}\int_{-Q}|K|^p$. Hence
\begin{equation}\label{eq:flux-block}
 \|K*v\|_p\le CpA\Bigl[(10\ell)^{d/2}\|K\|_{L^2(\Omega_T)}
 +(10\ell)^{d(1-1/p)}\|K\|_{L^p(\Omega_T)}\Bigr].
\end{equation}
The factors $5^{d/2}$ and $5^{d(1-1/p)}$ from the colouring are the source
of the bases $10\ell$.

\subsection{Heat kernel bounds}

Let $k_t^{T,1}$ be the one-dimensional periodized heat kernel. Its Fourier
coefficients are nonnegative, so its maximum is attained at $0$. Since
\[
 \sum_{j\in\mathbb Z}e^{-j^2T^2/(4t)}\le1+2\int_0^\infty e^{-u^2T^2/(4t)}\,du
 =1+\frac{2\sqrt{\pi t}}T,
\]
we get
\[
 \|k_t^{T,1}\|_\infty\le(4\pi t)^{-1/2}+T^{-1}\le2t^{-1/2},
 \qquad 0<t\le T^2 .
\]
The $d$-dimensional kernel $k_t^T$ is the tensor product of these kernels
and has $\|k_t^T\|_{L^1(\Omega_T)}=1$. Interpolation gives, for $d\ge3$,
$p\ge2$ and $0<t\le T^2$,
\[
 \|k_t^T-V^{-1}\|_{L^p(\Omega_T)}\le2\|k_t^T\|_{L^p(\Omega_T)}
 \le(8/\sqrt t)^{d(1-1/p)},
\]
and the same bound with $p=2$.

Set $t_0=(160\ell)^2$. For $T\ge640\ell$ we have $2t_0\le T^2/2$. We apply
\eqref{eq:flux-block} with $K=k_t^T-V^{-1}$, for which
$K*v=P_tv-\fint v$. Both terms then have the base $80\ell/\sqrt t$, which
is at most $1/2$ for $t\ge t_0$; since $d(1-1/p)\ge d/2$, the second term is
bounded by the first. As $(80\ell/\sqrt t)^{d/2}\le(t_0/t)^{d/4}$, this
gives
\begin{equation}\label{eq:flux-heat-mid}
 \Bigl\|P_tv-\fint v\Bigr\|_p\le CpA\,(t_0/t)^{d/4},
 \qquad t_0\le t\le T^2 .
\end{equation}

The gradient of the periodized heat kernel satisfies
$\|\nabla k_t^T\|_{L^1(\Omega_T;\R^d)}\le\sqrt{d/(2t)}$, for the Euclidean
norm of the gradient. Indeed, on $\R^d$ the heat kernel
$g_t(x)=(4\pi t)^{-d/2}e^{-|x|^2/(4t)}$ satisfies
$|\nabla g_t(x)|=|x|g_t(x)/(2t)$, and the Cauchy--Schwarz inequality with
$\int|x|^2g_t\,dx=2dt$ yields $\int|\nabla g_t|\,dx\le\sqrt{d/(2t)}$;
periodization does not increase the $L^1$ norm.

For long times we use the spectral gap. Let $w$ be a field whose spatial mean $\fint_{\Omega_T}w$ vanishes for every configuration. For
$\tau\ge T^2$, write $P_\tau=P_{T^2}P_{\tau-T^2}$. For every configuration, the spectral gap $4\pi^2/T^2$
of $-\Delta$ on mean-zero functions gives
$\|P_{\tau-T^2}w\|_{L^2(dx/V)}\le e^{-4\pi^2(\tau-T^2)/T^2}\|w\|_{L^2(dx/V)}$, and by scaling to the unit torus the smoothing operator $P_{T^2}$ maps
$L^2(dx/V)$ to $L^\infty$ with a norm $C_d$ depending only on $d$. Taking the $L^p(\PP)$ norm of the resulting pathwise bound on $\|P_\tau w\|_{L^\infty}$, and using $\|\,\|w\|_{L^2(dx/V)}\|_{L^p(\PP)}\le\|w\|_p$ (Jensen in $x$, since $p\ge2$), we obtain
$\|P_\tau w\|_p\le C_de^{4\pi^2}e^{-4\pi^2\tau/T^2}\|w\|_p$ for $\tau\ge T^2$, and by
contraction the same bound holds for $0\le\tau<T^2$ (with $C_d\ge1$). We apply
it to $w=P_{T^2}v-\fint v$, whose norm is at most $CpA(160\ell/T)^{d/2}$
by~\eqref{eq:flux-heat-mid}, and obtain
\begin{equation}\label{eq:flux-heat-long}
 \Bigl\|P_tv-\fint v\Bigr\|_p\le C_{d,p}A\,(\ell/T)^{d/2}e^{-4\pi^2t/T^2},
 \qquad t\ge T^2 .
\end{equation}
The constant $C_{d,p}$ absorbs $C_d$, the factor $e^{8\pi^2}$ and
$Cp\,160^{d/2}$.

\subsection{Time integration}

We bound $\|\nabla P_tv\|_p$ on three ranges of $t$.

On $(0,2t_0)$, heat contraction and the gradient bound give
$\|\nabla P_tv\|_p\le\|\nabla k_t^T\|_{L^1(\Omega_T)}\|v\|_p\le\sqrt{d/(2t)}\,A$,
whose integral is $2\sqrt{dt_0}\,A$.

On $(2t_0,2T^2)$, we write $\nabla P_tv=\nabla P_{t/2}(P_{t/2}v-\fint v)$
and use~\eqref{eq:flux-heat-mid} at time $t/2\in[t_0,T^2]$:
\[
 \int_{2t_0}^{2T^2}\|\nabla P_tv\|_p\,dt
 \le Cp\sqrt d\,A\int_{2t_0}^\infty t^{-1/2}(2t_0/t)^{d/4}\,dt
 =Cp\sqrt d\,A\,\frac{4\sqrt{2t_0}}{d-2}\le Cp\sqrt{dt_0}\,A,
\]
where $d\ge3$ is used for the convergence of the time integral.

On $(2T^2,\infty)$, the same splitting and~\eqref{eq:flux-heat-long} at time
$t/2\ge T^2$ give
$\|\nabla P_tv\|_p\le\sqrt{d/t}\,C_{d,p}A(\ell/T)^{d/2}e^{-2\pi^2t/T^2}$, whose
integral is at most $C_{d,p}T(\ell/T)^{d/2}A$.

Since $\sqrt{t_0}=160\ell$ and $p\ge2$, the three bounds give the
convergence of $\mathbf j=-\int_0^\infty\nabla P_tv\,dt$ in
$L^p(\PP\otimes dx/V;\R^d)$ and the estimate~\eqref{eq:flux}.

For the divergence, $\partial_tP_tv=\Delta P_tv=\operatorname{div}\nabla P_tv$
gives, for $0<\tau<\tau'$,
\[
 \operatorname{div}\Bigl(-\int_\tau^{\tau'}\nabla P_tv\,dt\Bigr)=P_\tau v-P_{\tau'}v
\]
in the sense of distributions. As $\tau\to0$, $P_\tau v\to v$ in $L^p$; as
$\tau'\to\infty$, $P_{\tau'}v\to\fint v$ by~\eqref{eq:flux-heat-long}. Hence
$\operatorname{div}\mathbf j=v-\fint v=u-\fint u$, which proves
Theorem~\ref{thm:flux}.

\begin{remark}
The argument gives the leading coefficient more precisely. The first time
range contributes $C\sqrt d\,\ell A$, and the middle range, whose time
integral carries the factor $1/(d-2)$, contributes $Cp\,\ell A/\sqrt d$;
hence
$\|\mathbf j\|_p\le C(\sqrt d+p/\sqrt d)\ell A+C_{d,p}T(\ell/T)^{d/2}A$.
\end{remark}

\section*{Declaration on the use of artificial intelligence}
\addcontentsline{toc}{section}{Declaration on the use of artificial intelligence}
The authors used OpenAI's ChatGPT and, to a lesser extent, Anthropic's Claude to explore proof strategies, develop and check arguments, perform computational checks, examine references, and edit the exposition. AI-assisted mathematical critiques informed revisions. These procedures do not constitute formal verification.

\end{document}